\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,needspace}
\usepackage[expansion=false,nopatch=footnote]{microtype}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=1in,bottom=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}

\definecolor{accent}{HTML}{1B4DC2}
\definecolor{accentwash}{HTML}{D6E7FC}
\definecolor{crimson}{HTML}{B81E1A}
\definecolor{crimsonwash}{HTML}{FADCD9}
\definecolor{citeplum}{HTML}{4B39A0}
\definecolor{goldwash}{HTML}{FEF0B8}
\definecolor{cellgrey}{HTML}{EAEAEF}
\definecolor{ink}{HTML}{141416}
\definecolor{stone}{HTML}{6E6E76}

\usepackage[colorlinks=true,linkcolor=crimson,citecolor=citeplum,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={On Two Positivity Problems of Stanley},pdfauthor={Verity Nwabuisi}}

\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.1\baselineskip plus .3\baselineskip minus .2\baselineskip}%
  {.35\baselineskip}{\normalfont\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {.8\baselineskip plus .2\baselineskip minus .15\baselineskip}%
  {.2\baselineskip}{\normalfont\itshape}}
\makeatother

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\numberwithin{figure}{section}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\term}[1]{\textcolor{accent}{\emph{#1}}}
\newcommand{\T}{\operatorname{SYT}}
\newcommand{\SSYT}{\operatorname{SSYT}}
\newcommand{\PP}{\#\mathsf P}
\newcommand{\LR}{\operatorname{LR}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\dd}{\partial}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\rect}{\operatorname{rect}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\sh}{\operatorname{sh}}
\newcommand{\Des}{\operatorname{Des}}
\newcommand{\maj}{\operatorname{maj}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Sch}{\mathbb{S}}
\newcommand{\pairing}{\mathcal{L}}
\newcommand{\Trunc}{\operatorname{Trunc}_n}
\newcommand{\sat}{\models}
\newcommand{\RSK}{\operatorname{RSK}}
\newcommand{\Sc}{\mathcal{S}}

\tikzset{
  every picture/.append style={line cap=round,line join=round},
  arr/.style={-{Stealth[length=1.7mm,width=1.4mm]},line width=0.55pt},
  darr/.style={{Stealth[length=1.7mm,width=1.4mm]}-{Stealth[length=1.7mm,width=1.4mm]},line width=0.55pt},
  tab/.style={x=5.0mm,y=-5.0mm,font=\small,draw=ink,>={Stealth[length=4.3pt,width=3.5pt]}},
  lab/.style={font=\scriptsize,inner sep=1.5pt,text=ink}
}
\newcommand{\cell}[4]{\path[fill=#4,draw=ink,line width=.5pt]
  (#1,#2) rectangle +(1,1) node[pos=.5,inner sep=0pt] {$#3$};}
\newcommand{\yt}[3]{\begin{scope}[shift={(#1,#2)}]
  \foreach \entries [count=\rr from 0] in {#3}
  {\foreach \val [count=\cc from 0] in \entries
  {\ifnum\val>0\cell{\cc}{\rr}{\val}{white}\fi}}\end{scope}}
\newcommand{\hi}[3]{\cell{#1}{#2}{\color{accent}\boldsymbol{#3}}{accentwash}}
\newcommand{\hir}[3]{\cell{#1}{#2}{\color{crimson}\boldsymbol{#3}}{crimsonwash}}
\newcommand{\graybox}[3]{\cell{#1}{#2}{#3}{cellgrey}}

\title[On Two Positivity Problems of Stanley]{On Two Positivity Problems of Stanley}
\author{Verity Nwabuisi}
\email{verity.nwabuisi@usm.edu}
\date{December 2026}

\begin{document}

\begin{abstract}
Kronecker and plethysm coefficients count irreducible constituents in symmetric-group tensor products and compositions of general linear representations. Addressing two of Stanley's positivity problems within Pak's complexity framework ($\PP$), we give a unified combinatorial interpretation for almost all coefficients in both families using standard Young tableaux and Littlewood--Richardson chains, including plethysm with growing inner and outer degrees. For plethysm, restricting this rule yields an asymptotically optimal polynomial-time domain of positive coefficients: through total degree $X$, the omitted positive triples are negligible compared with the zeros. Beyond counting, the constructions realize the underlying symmetric-group branching on tableaux and lift general Schur-positivity inequalities to polynomial-time injections without computing Schur expansions. We also construct commuting crystals directly on lexicographic bitableaux.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Two positivity problems of Stanley}
We draw the Young diagram of a partition $\lambda=(\lambda_1,\lambda_2,\ldots)\vdash n$ in English notation, with $\ell(\lambda)$ rows of lengths $\lambda_1\ge\lambda_2\ge\cdots$ from top to bottom. Write $\lambda'$ for the conjugate partition, $c(u)=j-i$ for the \term{content} of the box $u=(i,j)$, and $H_\lambda=\lambda_1+\ell(\lambda)-1$ for the \term{largest hook length} of $\lambda$. A standard Young tableau of shape $\lambda$ fills the diagram with $1,\ldots,n$ increasing along rows and down columns. We denote the set of these tableaux by $\T(\lambda)$, write $S^\lambda$ for the corresponding complex Specht module of the symmetric group $S_n$, and set $f^\lambda=\dim S^\lambda=|\T(\lambda)|$.

Two fundamental representation-theoretic multiplicities appear as Schur-function coefficients. For partitions $\lambda,\mu,\theta\vdash n$, the internal product of symmetric functions expands as
\[
 s_\lambda * s_\mu = \sum_{\theta\vdash n} g(\lambda,\mu,\theta)\, s_\theta,
\]
defining the \term{Kronecker coefficients} $g(\lambda,\mu,\theta)=\dim\Hom_{S_n}(S^\theta,S^\lambda\otimes S^\mu)$. For partitions $\theta\vdash n$, $\beta\vdash d$, and $\Lambda\vdash nd$, the plethysm $s_\theta[s_\beta]$ is the character of the composed polynomial representation $\Sch^\theta(\Sch^\beta V)$ of $\GL(V)$ ($\dim V\ge nd$). Its Schur expansion
\[
 s_\theta[s_\beta] = \sum_{\Lambda\vdash nd} a^\Lambda_{\theta,\beta}\, s_\Lambda
\]
defines the \term{plethysm coefficients} $a^\Lambda_{\theta,\beta}=[s_\Lambda]s_\theta[s_\beta]$. We call $\theta$ the \term{outer shape}, $\beta$ the \term{inner shape}, and $\Lambda$ the \term{target}, with outer degree $n$, inner degree $d$, and total degree $N=nd$. For example, $s_{(2,1)}*s_{(2,1)}=s_{(3)}+s_{(2,1)}+s_{(1,1,1)}$ and $s_{(2)}[s_{(2)}]=s_{(4)}+s_{(2,2)}$, so $g((2,1),(2,1),(2,1))=1$ and $a^{(2,2)}_{(2),(2)}=1$, whereas $a^{(3,1)}_{(2),(2)}=0$.

Both multiplicities are controlled by $S_n$-modules with natural tableau bases. Writing $V_\xi=\Sch^\xi V$, the two modules are
\[
 M_{\lambda,\mu} = S^\lambda \otimes S^\mu = \bigoplus_{\theta\vdash n} g(\lambda,\mu,\theta)\,S^\theta,
 \qquad
 M_{\Lambda,\beta} = \Hom_{\GL}(V_\Lambda, V_\beta^{\otimes n}) = \bigoplus_{\theta\vdash n} a^\Lambda_{\theta,\beta}\,S^\theta,
\]
where $S_n$ acts diagonally on $S^\lambda\otimes S^\mu$ and permutes tensor factors on $M_{\Lambda,\beta}$. The second decomposition is Schur--Weyl duality. Pairs $(P,Q)\in\T(\lambda)\times\T(\mu)$ index a basis of $M_{\lambda,\mu}$. On the plethysm side, a \term{Littlewood--Richardson chain} (or \term{LR chain}) of inner shape $\beta$ and target $\Lambda$ is a nested sequence $\varnothing=\eta^0\subset\eta^1\subset\cdots\subset\eta^n=\Lambda$ equipped with a Littlewood--Richardson tableau of content $\beta$ on each skew difference $\eta^i/\eta^{i-1}$ (weak rows, strict columns, and lattice reading word from right to left along rows from top to bottom). Writing $\LR_\beta(\Lambda)$ for the set of such chains, the iterated Littlewood--Richardson rule gives $|\LR_\beta(\Lambda)|=\dim M_{\Lambda,\beta}$. When $\beta=(d)$, an element of $\LR_{(d)}(\Lambda)$ is simply a semistandard Young tableau of shape $\Lambda$ and content $(d^n)$.

Problems~9 and~10 of Stanley's survey~\cite{sta} ask for combinatorial interpretations of $a^\Lambda_{\theta,\beta}$ and $g(\lambda,\mu,\theta)$. Following Pak~\cite{pak} and Pak--Robichaux~\cite{pr}, a nonnegative integer function $f$ of partitions admits a \term{combinatorial interpretation} when it lies in the counting complexity class $\PP$: there exist a polynomial $q$ and a deterministic polynomial-time predicate $R(x,y)$ such that $f(x)$ is the number of witnesses $y$ of length at most $q(|x|)$ satisfying $R(x,y)$. Partitions are encoded in unary, so polynomial time means polynomial in the degree $n$ or $N=nd$. A \term{uniform $\PP$ rule} on a polynomial-time decidable domain $\mathcal D$ agrees with $f$ on $\mathcal D$ and evaluates to $0$ outside $\mathcal D$. Deciding positivity of both Kronecker and plethysm coefficients is $\mathsf{NP}$-hard (already at inner degree $3$ for plethysm)~\cite{fi,imw}. Thus no polynomial-time decidable \term{positive domain}---a domain on which the coefficient is strictly positive---can contain all positive instances unless $\mathsf{P}=\mathsf{NP}$. On the analytic side, Frobenius's character formulas express both coefficients as signed sums divided by $n!$. As Pak and Robichaux emphasize~\cite[\S1.4]{pr}, neither the signs nor the division by $n!$ can be absorbed naively into $\PP$.

\subsection{Main counting results}
We prove that almost all Kronecker and plethysm coefficients lie in $\PP$, counted by actual tableaux and LR chains from a single unified construction. All density statements count ordered triples uniformly. For Kronecker coefficients we fix $n$ and sample $(\lambda,\mu,\theta)\in\mathcal P_n^3$, where $\mathcal P_k$ is the set of partitions of $k$. For plethysm we let $T_X$ count all ordered triples $(\Lambda,\theta,\beta)$ with $n=|\theta|\ge 2$, $d=|\beta|\ge 2$, and $nd\le X$, and let $Z_X$ count the zeros among them. Recall that the \term{$2$-core} of a partition $\Lambda$ is the unique staircase partition remaining after repeatedly removing all dominoes ($2$-rim hooks). We write $T_X^\varnothing$ and $Z_X^\varnothing$ for the corresponding counts restricted to outer degree $n=2$ and targets $\Lambda$ with empty $2$-core.

\begin{maintheorem}[Positive counting in $\PP$]\label{thm:headline}
Almost all Kronecker and plethysm coefficients lie in $\PP$. More precisely, there exists an absolute constant $c>0$ with the following properties.
\begin{enumerate}
\item \textup{(Kronecker coefficients.)} On the polynomial-time decidable domain
\begin{equation}\label{eq:test-k}
 H_\lambda H_\mu H_\theta \le cn^2,
\end{equation}
every Kronecker coefficient $g(\lambda,\mu,\theta)$ is strictly positive and admits a uniform $\PP$ rule whose witnesses are pairs $(P,Q)\in\T(\lambda)\times\T(\mu)$ (and alternatively, a uniform $\PP$ rule whose witnesses are single tableaux $T\in\T(\lambda)$). The domain~\eqref{eq:test-k} excludes at most an $\exp(-\Omega(n^{1/6}))$ fraction of $\mathcal P_n^3$.

\item \textup{(Plethysm at growing degrees.)} For all $n,d\ge 2$ with $N=nd$ (both degrees growing freely), on the polynomial-time decidable domain
\begin{equation}\label{eq:test-p}
 H_\Lambda H_\beta H_\theta^{1/d} \le cN,
\end{equation}
every plethysm coefficient $a^\Lambda_{\theta,\beta}$ is strictly positive and admits a uniform $\PP$ rule whose witnesses are standard Young tableaux $T\in\T(\Lambda)$ (and, for any fixed upper bound on $d$, a uniform $\PP$ rule whose witnesses are LR chains $C\in\LR_\beta(\Lambda)$). For some absolute constant $b>0$, almost every target $\Lambda\vdash N$ satisfies~\eqref{eq:test-p} simultaneously for every divisor $3\le d\le b\sqrt{N}/\log N$ and every $\beta\vdash d$ and $\theta\vdash N/d$. Moreover, for each fixed $\eta>0$, the range $3\le d\le N^{1/2-\eta}$ fails on at most an $\exp(-\Omega(N^{\min(\eta,1/6)}))$ fraction of targets $\Lambda\vdash N$.

\item \textup{(Cumulative counting and optimal positivity for plethysm.)} Across all ordered plethysm triples with $n,d\ge 2$ and $nd\le X$, a single uniform $\PP$ rule with LR chains $C\in\LR_\beta(\Lambda)$ as the sole witnesses counts $a^\Lambda_{\theta,\beta}$ outside an $\exp(-\Omega(X^{1/6}))$ fraction, covering every triple with $n=2$ including zeros. Restricting its $n=2$ branch to an explicit polynomial-time test based on Littlewood--Richardson positivity yields a polynomial-time decidable positive domain $\mathcal D$, still with LR chains as the sole witnesses, whose degree-bounded subset $\mathcal D_{\le X}$ satisfies
\begin{equation}\label{eq:opt-global}
 T_X - |\mathcal D_{\le X}| = Z_X + O\!\left(X^{-3/4}T_X\right) = (1+o(1))\,Z_X,
\end{equation}
while $Z_X \gg X^{-\rho}T_X$ with $\rho=(\sqrt{2}-1)/2\approx 0.207$. Conditionally on targets with empty $2$-core at $n=2$, the corresponding subset $\mathcal D_{\le X}^\varnothing$ satisfies
\begin{equation}\label{eq:opt-core}
 T_X^\varnothing - |\mathcal D_{\le X}^\varnothing| = Z_X^\varnothing + O\!\left(X^{-1/2}T_X^\varnothing\right) = (1+o(1))\,Z_X^\varnothing.
\end{equation}
\end{enumerate}
\end{maintheorem}

We prove parts~(1) and~(2) in Section~\ref{sec:integers}, and part~(3) in Section~\ref{sec:optimal}. Two features of Theorem~\ref{thm:headline} deserve immediate comment. First, in the cumulative population through degree $X$, nearly half of all triples have $n=2$ and nearly half have $d=2$. An almost-all cumulative statement alone therefore says little when both $n$ and $d$ grow. Condition~\eqref{eq:test-p} removes any fixed bound on $d$: for typical partitions ($H_\Lambda\asymp\sqrt{N}\log N$, $H_\beta\asymp\sqrt{d}\log d$, $H_\theta\asymp\sqrt n\log n$), it holds for almost all triples whenever $n=N/d\ge\log^5 N$, and uniformly over all $\beta,\theta$ throughout $3\le d\le b\sqrt{N}/\log N$. For instance, almost every partition of $k^3$ occurs in $s_\theta[s_\beta]$ for every $\theta\vdash k^2$ and $\beta\vdash k$.

Second, every positive domain must omit all $Z_X$ zeros, so~\eqref{eq:opt-global} and~\eqref{eq:opt-core} are asymptotically optimal. The $O(X^{-3/4}T_X)$ error comes from a short combinatorial argument in Section~\ref{sec:optimal}. When $\Lambda$ has nonempty $2$-core, the symmetric and exterior squares have equal multiplicity $\frac12 c^\Lambda_{\beta,\beta}$, so positivity is decided exactly by Littlewood--Richardson saturation. On empty-$2$-core targets, an explicit tableau shift (Theorem~\ref{thm:injections}) injects LR tableaux into both squares simultaneously; doubling that shift preserves the empty $2$-core and makes the count of missed positives telescope across degrees. The same tableau framework yields a polynomial-time dichotomy for how the two squares split when both partitions are scaled together (Theorem~\ref{thm:dichotomy}).

\subsection{Tableau readings and representation-theoretic structure}
Theorem~\ref{thm:headline} counts each multiplicity as an explicit subset of tableaux or LR chains. A natural further question is whether these counted sets reflect the underlying symmetric-group representation rather than merely matching its dimension. For either module $M\in\{M_{\lambda,\mu},M_{\Lambda,\beta}\}$ with \term{Frobenius characteristic} $\operatorname{ch} M$, write $\pairing(F)=\langle\operatorname{ch}M,F\rangle$, so that
\[
 \pairing(F) = \langle s_\lambda*s_\mu, F\rangle
 \qquad\text{or}\qquad
 \pairing(F) = [s_\Lambda]F[s_\beta].
\]
Restricting $M$ along the chain $S_n\supset S_{n-1}\supset\cdots\supset S_1$ decomposes $M$ into joint eigenspaces $E_T M$ of the commuting \term{Jucys--Murphy elements} $J_j=\sum_{1\le i<j}(i\,j)$ ($1\le j\le n$), indexed by all standard Young tableaux $T$ of size $n$, where $\dim E_T M = \pairing(s_{\sh T})$. A \term{reading} is a map sending every input $C$ (a pair $(P,Q)\in\T(\lambda)\times\T(\mu)$ or a chain $C\in\LR_\beta(\Lambda)$) to a standard Young tableau $T(C)$ of size $n$ such that every \term{fibre} has size
\begin{equation}\label{eq:fibre}
 \#\{C : T(C) = T\} = \pairing(s_\theta) \qquad (T\in\T(\theta)).
\end{equation}
Thus every standard tableau of shape $\theta$ collects its own copy of the multiplicity, and transporting inputs between fibres of the same shape matches all copies of the multiplicity space.

\begin{maintheorem}[Branching readings and projection bases]\label{thm:branch}
There exist readings for both problems with the following properties.
\begin{enumerate}
\item \textup{(Projection bases at every size.)} At every size $n$, there is a reading commuting with deletion of the final step such that, for every standard tableau $T$, the input basis vectors $v_C$ with $T(C)=T$ project to a basis of the joint Young eigenspace $E_T M$.

\item \textup{(Efficient deletion-commuting reading.)} Fix a rational $0<\eps<1/6$ and, for chains, a constant upper bound on $d\ge 2$. For all sufficiently large $n$, on the domains
\begin{equation}\label{eq:eps-tests}
 H_\lambda H_\mu H_\theta \le n^{2-\eps},
 \qquad
 H_\Lambda H_\beta H_\theta^{1/d} \le (nd)^{1-\eps},
\end{equation}
there is a reading that agrees with part~\textup{(1)} on a growing prefix of length $k\to\infty$, commutes with deletion down to $u=\ceil{n^{1-\eps/8}}$, and has strictly positive fibres. For a prescribed $T$, fibre membership is decidable in deterministic polynomial time (placing the fibre count in $\PP$), transporting an input between any two fibres of shape $\theta$ runs in deterministic polynomial time (leaving the input suffix beyond $t\ge u$ fixed whenever the change is confined to the prefix of length $t$), and exact uniform sampling from any such fibre takes expected polynomial time.
\end{enumerate}
\end{maintheorem}

We prove part~(1) directly from the Jucys--Murphy eigenprojections in Section~\ref{sec:spectral}, and part~(2) in Section~\ref{sec:reading}; part~(1) projects to a Young eigenbasis at every size $n$ via linear algebra, whereas part~(2) trades the full-size eigenbasis property beyond the prefix of length $k$ for polynomial-time decidability, transport, and sampling. Whenever all output shapes pass~\eqref{eq:eps-tests}---for instance, for every fixed $d\ge 3$ and $H_\Lambda\le N^{.51}$ at $\eps=.01$---the entire reading $C\mapsto T(C)$ runs in polynomial time before any output shape is specified. Keeping the output tableau $T(C)$ transfers standard combinatorial structures directly onto the input sets (Corollary~\ref{cor:crystals}). Summing $q^{\maj(T(C))}$, where the \term{major index} $\maj(T)$ is the sum of positions $i$ with $i+1$ below $i$ in $T$, gives a positive $q$-analogue counting graded multiplicities in the $S_n$-coinvariant algebra $\C[x_1,\ldots,x_n]/\langle e_1,\ldots,e_n\rangle$. On pairs of words $(w_1,w_2)$, applying the reading to their Robinson--Schensted--Knuth recording tableaux partitions biwords into subsets preserved by Kashiwara's crystal operators on both words, compatibly with deleting the last letter. In Section~\ref{sec:bit} we construct a second reading on the lexicographic bitableaux of Harman and Wilson~\cite{hw}, preserving their bottom crystal. When the inner degree grows in $3\le d\le N^{1/2-\eta}$, Theorem~\ref{thm:blocks} likewise upgrades Theorem~\ref{thm:headline}(2) to a block-by-block reading of $\T(\Lambda)$ recording both inner and outer tableaux simultaneously.

\subsection{Schur inequalities and composition orders}
Two consequences demonstrate what becomes computable once multiplicities are realized by readings and target-tableau sets.

First, proving that a difference of Kronecker or plethysm coefficients is nonnegative---or exhibiting an injection between the corresponding counted sets---is difficult even when the underlying Schur-function inequality is known. Our readings lift Schur positivity directly onto the input sets in two complementary ways. Given an input $C$ with reading $T=T(C)$ of shape $\theta$, let $U_\theta\in\T(\theta)$ be the \term{row-superstandard} tableau (filled left to right across rows from top to bottom), and define the permutation $w(C)\in S_n$ by inverse Robinson--Schensted--Knuth insertion $\RSK(w(C))=(U_\theta,T)$. For any skew diagram $E$ of size $n$ (with skew Schur function $s_E$), write $w\sat E$ when writing $w$ left to right along the rows of $E$ from bottom to top yields a standard skew tableau. Recall that sliding the boxes of a standard skew tableau into a straight Young diagram by jeu de taquin yields its \term{rectification}. Similarly, for a product of straight Schur functions $A=\prod_{i=1}^k s_{\gamma^i}$ of total degree $n$, its \term{grouped fibre} (constructed in Section~\ref{sec:reading}) consists of inputs whose consecutive blocks read as the row-superstandard tableaux of shapes $\gamma^1,\ldots,\gamma^k$, of cardinality $\pairing(A)$. Write $B\preceq A$ when $A-B$ is \term{Schur-positive} (every Schur coefficient of $A-B$ is nonnegative).

\begin{maintheorem}[Lifting skew identities and Schur inequalities]\label{thm:skew}
The readings lift Schur-function identities and inequalities onto the input sets as follows.
\begin{enumerate}
\item \textup{(Universal skew test and strict mixed differences.)} For every skew diagram $E$ of size $n$, the single permutation $w(C)$ satisfies
\begin{equation}\label{eq:universal}
 \pairing(s_E) = \#\{C : w(C)\sat E\}.
\end{equation}
Fixing the row lengths of $E$ and letting $k_i$ denote the column overlap of rows $i$ and $i+1$ (from the bottom), write $F(k)=\pairing(s_{E(k)})$ and $S_i F(k)=F(k+\mathbf e_i)$. With $F$ extended by zero beyond the possible overlaps, every mixed difference $\prod_{i\in I}(1-S_i)F(k)$ counts a subset of the same inputs $C$; if all constituents of $s_{E(k)}$ pass~\eqref{eq:eps-tests}, membership is decidable in polynomial time under Theorem~\ref{thm:branch}(2) and the count is strictly positive. Under the same hypothesis, any polynomial-time injection $\T(E')\hookrightarrow\T(E)$ preserving jeu de taquin rectification pulls back to a polynomial-time injection between the corresponding input sets.

\item \textup{(Polynomial-time injections for general Schur inequalities.)} Let $A,B$ be products of straight Schur functions of total degree $n$ with $B\preceq A$, and let $R$ bound the largest hook of every Schur constituent of $A$. Fix a rational $\delta>0$. For sufficiently large sizes, under $H_\lambda H_\mu R\le n^{2-\delta}$ (for Kronecker) or $H_\Lambda H_\beta R^{1/d}\le (nd)^{1-\delta}$ with $d\ge 2$ (for plethysm, allowing $d$ to grow), there is a deterministic polynomial-time injection from the grouped fibre of $B$ into that of $A$, with polynomial-time image test and inverse, without computing the Schur expansion of $A-B$. In particular, $\pairing(A-B)$ lies in $\PP$ and is positive precisely when $A\ne B$.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:skew} is proved in Section~\ref{sec:reading}. Part~(2) applies directly to the row-sorting and log-concavity inequalities of Lam, Postnikov, and Pylyavskyy~\cite{lpp} across arbitrarily many factors (Corollary~\ref{cor:sorting}).

Second, because Theorem~\ref{thm:headline} embeds the counted sets of different coefficients at a fixed target $\Lambda$ inside the \emph{same} ordered set $\T(\Lambda)$, comparing the two orders of plethysm composition $a^\Lambda_{\beta,\alpha}$ and $a^\Lambda_{\alpha,\beta}$ becomes a direct inclusion of one counted set inside the other. Write
\[
 \bar h(\xi) = \left(\prod_{u\in\xi} h_\xi(u)\right)^{1/|\xi|}
\]
for the \term{geometric mean hook length} of a partition $\xi$, where $h_\xi(u)$ is the hook length of the box $u\in\xi$.

\begin{maintheorem}[Comparing composition orders on a common target]\label{thm:reverse}
Fix $C>1$, put $d=\floor{Cm}$ and $N=md$, and take independent uniform partitions $\alpha\vdash m$, $\beta\vdash d$, and $\Lambda\vdash N$.
\begin{enumerate}
\item Outside an $\exp(-\Omega_C(m^{1/6}))$ fraction of triples $(\alpha,\beta,\Lambda)$,
\[
 \frac{1}{N}\log\frac{a^\Lambda_{\beta,\alpha}}{a^\Lambda_{\alpha,\beta}} = \frac{1}{2}\log C + o(1).
\]
\item For the same degrees, there are explicit nearly rectangular partitions $\alpha\vdash m$ for which, outside an $\exp(-\Omega_C(m^{1/6}))$ fraction of pairs $(\Lambda,\beta)$,
\[
 a^\Lambda_{\alpha,\beta} > e^{N/5}\,a^\Lambda_{\beta,\alpha}.
\]
\end{enumerate}
In both regimes, the larger coefficient counts a subset of $\T(\Lambda)$ strictly containing the subset for the smaller coefficient, and the differences on the certified domains lie in $\PP$.
\end{maintheorem}

We prove Theorem~\ref{thm:reverse} in Section~\ref{sec:comparisons}, together with an explicit square-versus-staircase family whose sign reversal crosses at $C=2$ rather than $C=1$. In the deletion order on $\T(\Lambda)$ defined in Section~\ref{sec:proof-headline}, Proposition~\ref{prop:kron-dom} shows quantitatively that typical Kronecker coefficients exceed every plethysm coefficient passing~\eqref{eq:test-p} across all factorizations $N=md$ ($m,d\ge 2$) by a factor at least $\exp(\frac12 N\log\log N-5N)$. Thus every difference $g(\Lambda,\mu,\nu)-a^\Lambda_{\alpha,\beta}$ also counts a subset of $\T(\Lambda)$ in $\PP$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,
  nd/.style={inner sep=3pt},
  hl/.style={inner sep=3pt,text=accent},
  hlr/.style={inner sep=3pt,text=crimson}]
\hypersetup{linkcolor=ink}
\node[nd] (poly) at (0,1.5)     {Polydisks (\S\ref{sec:polydisks})};
\node[nd] (spec) at (0,-0.35)   {$E_T M$ (\S\ref{sec:spectral})};
\node[nd] (int)  at (3.3,1.5)   {Carries (\S\ref{sec:integers})};
\node[hl] (t1)   at (6.95,2.75) {$g,\,a^\Lambda_{\theta,\beta}\in\PP$};
\node[nd] (t4)   at (6.95,1.3)  {$a^\Lambda_{\beta,\alpha}\gtrless a^\Lambda_{\alpha,\beta}$};
\node[nd] (t2)   at (6.50,-0.35){$T(C)\in\T(\theta)$};
\node[hl,anchor=west] (t13) at (9.9,2.75) {$T_X-|\mathcal D_{\le X}|=(1+o(1))Z_X$};
\node[nd,anchor=west] (p7)  at (9.9,1.3)  {$g(\Lambda,\mu,\nu)>a^\Lambda_{\alpha,\beta}$};
\node[nd,anchor=west] (t3)  at (10.40,0.12){$\pairing(s_E),\,\pairing(A-B)\in\PP$};

\node[hlr,anchor=west] (t8) at (10.40,-0.85) {Crystals and charge (\S\ref{sec:bit})};
\draw[arr,stone,densely dashed] (spec) -- node[lab,left=2pt]{Prop.~\ref{prop:content}} (poly);
\draw[arr,accent,line width=.65pt] (poly) -- node[lab,above=2pt]{Lem.~\ref{lem:anal}} (int);
\draw[arr,crimson,line width=.65pt] (spec) -- node[lab,below]{Thm.~\ref{thm:branch}(1)} (t2);
\draw[arr,accent,line width=.65pt] (int)  -- node[lab,above=2pt,sloped]{Thm.~\ref{thm:headline}(1)--(2)} (t1);
\draw[arr] (int)  -- node[lab,above]{Thm.~\ref{thm:reverse}} (t4);
\draw[arr] (int)  -- node[lab,above,sloped]{Thm.~\ref{thm:branch}(2)} (t2);
\draw[arr,accent,line width=.65pt] (t1)   -- node[lab,above]{Thm.~\ref{thm:headline}(3)} (t13);
\draw[arr] (t4)   -- node[lab,above]{Prop.~\ref{prop:kron-dom}} (p7);
\draw[arr] (t2.east) -- node[lab,above,sloped]{Thms.~\ref{thm:skew}, \ref{thm:blocks}} (t3.west);
\draw[arr,crimson,line width=.65pt] (t2.east) -- node[lab,below=2.5pt,sloped]{Thm.~\ref{thm:bit}, Cor.~\ref{cor:charge}} (t8.west);
\end{tikzpicture}
\caption{Main results on the stated domains. The two readings of Theorem~\ref{thm:branch} lead to Schur comparisons and to the crystal and charge constructions. The dashed arrow indicates motivation.}
\label{fig:roadmap}
\end{figure}

\subsection{Earlier work}\label{sec:prior}
Exact combinatorial rules for Kronecker and plethysm coefficients are known only for restricted families of partitions. For outer degree two, Carr\'e and Leclerc~\cite{cl} split $s_\beta^2$ into symmetric and exterior squares via domino tableaux, and Rush~\cite{rush} linked the signed difference $p_2[s_\beta]$ to evacuation. Asymptotic questions for stretched plethysm with one-row inner partitions were studied by Kahle and Micha{\l}ek~\cite{km} and Kuppel~\cite{ku}; Section~\ref{sec:optimal} treats outer degree two with an arbitrary inner partition. For two-row targets, Pak, Panova, and Swanson~\cite{pps} counted plethysm coefficients by marked trees, recovering rectangular Kronecker coefficients, while Lauda and Panova~\cite{lp} gave a forest formula for Kronecker coefficients with an arbitrary two-row argument. See~\cite{mystery} for a survey of the plethysm problem and~\cite{hw} for the crystal and bitableau approach to Kronecker coefficients.

The complexity-theoretic formulation of these two problems as membership in $\PP$ (with unary encoding) was developed by Pak~\cite{pak} and Pak--Robichaux~\cite{pr}, who showed that both families lie in $\mathsf{GapP}$ and highlighted the division by $n!$ as an obstruction to direct positive counting. While unrestricted subtraction on $\PP$ would collapse $\mathsf{PP}=\mathsf{UP}$~\cite{oh}, absorbing signed gaps into a dominant computable positive count goes back to the early theory of $\mathsf{GapP}$~\cite[Lemma~4.3]{ffk} (see also~\cite{gup,fortnow}). In a similar vein, Pak and Robichaux~\cite[\S9.4]{pr} discussed effective subtraction in algebraic combinatorics, and applications to character sums appear in~\cite[Lemma~2.1]{pos} and in Pak--Slonim~\cite[\S1.5]{ps}. In our setting the reserves must fit inside the true multiplicity, and the resulting sets must admit polynomial-time bijections whenever a Schur factor branches.

Earlier work of the author~\cite{pos} established $\PP$ rules for almost all Kronecker coefficients at longest-side product $n^{5/3}$ and for fixed inner degree $d\ge 3$ in plethysm; the present paper is independent of~\cite{pos}. Pak and Slonim~\cite{ps} gave a $\PP$ rule for Kronecker triples whose dimensions satisfy $f^\lambda,f^\mu,f^\theta\ge\sqrt{n!}\exp(-A\sqrt{n})$ for fixed $A$, relying on Slonim's asymptotic estimates~\cite{sl}. Panova~\cite[Theorem~1.4]{pa} introduced an analytic method based on zero-free polydisks and connected expansions to prove positivity at the sharp exponent two ($H_\lambda H_\mu H_\theta\le 2^{-128}n^2$), settling~\cite[Conjecture~8.1]{pos} (since the longest side $L_\xi=\max(\xi_1,\ell(\xi))$ satisfies $L_\xi\le H_\xi\le 2L_\xi$).

\subsection{Idea of the proof and organization}\label{sec:idea}
The unifying mechanism behind both readings is the vertical branching identity obtained by restricting $M_{\Lambda,\beta}$ or $M_{\lambda,\mu}$ to $S_{n-1}$. In the plethysm case, for a chain ending at $\Lambda$ whose prefix records a tableau of shape $\gamma\vdash n-1$,
\begin{equation}\label{eq:vertical}
 \sum_{\eta} c^\Lambda_{\eta,\beta}\,a^\eta_{\gamma,\beta}
 = \sum_{\theta\gtrdot\gamma} a^\Lambda_{\theta,\beta}.
\end{equation}
The left side remembers the actual last skew step $\Lambda/\eta$. The right side asks which addable corner $\theta\gtrdot\gamma$ receives the letter $n$. Carrying one input reversibly across~\eqref{eq:vertical} without computing either sum is the core task of the paper.

Two features of our construction deserve brief explanation. First, standard tableaux of a single shape can count a signed character sum over $S_n$ because on~\eqref{eq:test-k}--\eqref{eq:test-p} the short-cycle main term dominates all remaining terms, so the signed corrections fit inside one interval of deletion ranks. Second, the fractional parts of exponentially many rational terms are tracked locally by introducing a single prime $p\in(4n,8n)$, which turns their total into a sum of bounded integer carries read from the edges incident to one vertex.

The small examples in Section~\ref{sec:spectral} illustrate Theorem~\ref{thm:branch}(1), which holds in every degree. The efficient rules have effective but very large thresholds. For example, $H_\xi\ge\sqrt{|\xi|}$ forces $n\ge c^{-2}$ even for the most balanced triple in~\eqref{eq:test-k}. We do not optimize these constants. Although the witnesses are genuine tableaux and LR chains---and agree with Young's projection bases on a growing prefix in Theorem~\ref{thm:branch}(2)---acceptance in the large-dimension regime still uses deletion-rank intervals and carry reserves rather than purely local tableau statistics. Whether there are rules free of such arithmetic remains open.

The paper separates into a core (Sections~\ref{sec:spectral}--\ref{sec:reading}) followed by three mutually independent applications (Sections~\ref{sec:optimal}, \ref{sec:comparisons}, and~\ref{sec:bit}), as mapped in Figure~\ref{fig:roadmap}. A reader interested only in the counting and optimal-positivity results of Theorem~\ref{thm:headline} needs only Sections~\ref{sec:polydisks}, \ref{sec:integers}, and~\ref{sec:optimal}. Section~\ref{sec:comparisons} (Theorem~\ref{thm:reverse} and Proposition~\ref{prop:kron-dom}) uses only the contraction and deletion-rank embedding of Sections~\ref{sec:polydisks}--\ref{sec:integers}; it stands on its own and may be skipped without affecting any other section. Independently of Sections~\ref{sec:optimal} and~\ref{sec:comparisons}, Section~\ref{sec:bit} uses the projection bases of Section~\ref{sec:spectral} to construct commuting crystals on bitableaux and uses the readings of Section~\ref{sec:reading} to equip Kronecker and plethysm witnesses with a common charge statistic (Corollary~\ref{cor:charge}).

\section{Projection along Young's lattice and the content product}\label{sec:spectral}

\subsection{Restriction and Jucys--Murphy eigenprojections}
We write $M_A$ for either module of the introduction, with $A=(\lambda,\mu)$ in the Kronecker case and $A=\Lambda$ (with $\beta$ fixed) in the plethysm case. At a current length $t\ge 1$, forgetting the last step of an input gives the $S_{t-1}$-module decomposition
\begin{equation}\label{eq:actual}
 M_A\!\downarrow_{S_{t-1}} = \bigoplus_{B,e} M_B.
\end{equation}
For pairs, $B$ is obtained by deleting one corner from each diagram, and $e$ records that pair of corners. For chains, $B=\eta$ is a partition of $(t-1)d$ contained in $\Lambda$, and $e$ runs over the LR fillings of $\Lambda/\eta$ of content $\beta$. The plethysm decomposition follows by decomposing $V_\beta^{\otimes(t-1)}$ before tensoring with the last $V_\beta$ and applying $\Hom_{\GL}(V_\Lambda,-)$.

For pairs we fix \term{Young's seminormal basis} on each Specht module. For chains we fix a basis of each multiplicity space $\Hom_{\GL}(V_\Lambda,V_\eta\otimes V_\beta)$ indexed by its LR fillings. Explicitly, we realize Schur modules inside tensor powers in dimension $td$ via Young symmetrizers, extract highest-weight vectors by row reduction in lexicographic order, and assign the free columns to fillings in row-word order. These choices extend canonically to larger dimensions because highest-weight vectors of weight size $td$ use only the first $td$ variables. Iterating~\eqref{eq:actual} produces a basis $\{v_C\}$ of $M_A$ indexed by all inputs $C$. In this basis, appending a final step $e$ acts as a fixed $S_{t-1}$-equivariant inclusion.

Let $J_j=\sum_{1\le i<j}(i\,j)\in\C[S_n]$ ($1\le j\le n$) be the commuting Jucys--Murphy elements~\cite{jucys,murphy}. On the Young basis line indexed by $T\in\T(\theta)$, the element $J_j$ acts by the content $c_T(j)$ of the box containing $j$. We write $E_T$ for the \term{joint eigenprojection} onto the simultaneous eigenspace of $(J_1,\ldots,J_t)$ in $M_A$ with eigenvalue tuple $(c_T(1),\ldots,c_T(t))$. Suppose $T$ extends $U$ by an addable cell $x$ of $\sh U$, and let $\mathcal A$ be the set of all addable cells of $\sh U$. Because cells in $\mathcal A$ have pairwise distinct contents, Lagrange interpolation in $J_t$ gives
\begin{equation}\label{eq:project}
 E_T = E_U \prod_{y\in\mathcal A\setminus\{x\}} \frac{J_t - c(y)}{c(x) - c(y)},
\end{equation}
starting from $E_\varnothing=\mathrm{id}$.

\begin{proof}[Proof of Theorem~\ref{thm:branch}(1)]
We argue by induction on $t$. Assume that in each smaller module $M_B$ of length $t-1$, the projected vectors $\{E_U v_D : T(D)=U\}$ form a basis of $E_U M_B$ for every $U\in\T(\gamma)$ ($|\gamma|=t-1$). Appending all possible last steps $e$ via~\eqref{eq:actual} gives vectors
\[
 E_U v_{De} \qquad (T(D)=U)
\]
that form a basis of $E_U M_A$. We order these columns canonically. For pairs we compare the two sequences of row numbers lexicographically, comparing the entire first sequence first. For chains we order lexicographically by successive shapes and row words.

We now visit the columns one by one. Because $E_U = \sum_{T\gtrdot U} E_T$, multilinearity expresses the current nonzero determinant of the column matrix as the sum of the trial determinants obtained by replacing the current column with $E_T v_{De}$ as $T$ ranges over extensions of $U$. Hence at least one trial determinant is nonzero. We replace the current column by $E_T v_{De}$ for the first extension $T$ (trying higher corners first) that preserves linear independence, and set $T(De)=T$.

After all columns have been processed, the resulting vectors still form a basis of $E_U M_A$, now partitioned among the direct summands $E_T M_A$ ($T\gtrdot U$). Therefore the vectors assigned to each $T$ form a basis of $E_T M_A$, whose dimension is $\pairing(s_{\sh T})$. This proves~\eqref{eq:fibre} and compatibility with deletion by induction.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tab,x=4.8mm,y=-4.8mm]
\yt{0}{0}{{1,2},{3}}\node at (-1.1,.95) {$A=$};
\yt{0}{3.1}{{1,3},{2}}\node at (-1.1,4.05) {$B=$};
\foreach \x/\txt in {5/AA,7/BB,9/AB,11/BA}{\node at (\x,0) {$\txt$};}
\foreach \x/\y in {5/1.15,9/3.45}{\fill[accentwash] (\x-.88,\y-.54) rectangle (\x+.88,\y+.54);}
\foreach \x/\y in {7/2.3,11/4.6}{\fill[crimsonwash] (\x-.88,\y-.54) rectangle (\x+.88,\y+.54);}
\foreach \x/\y/\a in {5/1.15/1,9/3.45/1}
  {\node[text=accent] at (\x,\y) {$\boldsymbol{\a}$};}
\foreach \x/\y/\a in {7/2.3/-1,11/4.6/-1}
  {\node[text=crimson] at (\x,\y) {$\boldsymbol{\a}$};}
\foreach \x/\y in {7/1.15,5/2.3,11/3.45,9/4.6}{\node at (\x,\y) {$1$};}
\foreach \x in {5,7}{\foreach \y in {3.45,4.6}{\node[text=stone] at (\x,\y) {$0$};}}
\foreach \x in {9,11}{\foreach \y in {1.15,2.3}{\node[text=stone] at (\x,\y) {$0$};}}
\draw[ink,line width=0.55pt] (4,0.55)--(12,0.55);
\draw[ink,line width=0.55pt] (8,.58)--(8,5.14);
\foreach \y/\labelt in {1.15/{(3)},2.3/A,3.45/B,4.6/{(1^3)}}{\node[anchor=west] at (12.35,\y) {$\labelt$};}
\end{tikzpicture}
\caption{Projection coordinates for $S^{(2,1)}\otimes S^{(2,1)}$ in Young's orthogonal basis (a common factor $1/\sqrt{2}$ is suppressed). Both $AA$ and $BB$ have sign $+$ on $S_2$; assigning $AA$ to $(3)$ forces $BB$ onto $A$, while $AB$ and $BA$ project onto $B$ and $(1^3)$. Shaded entries mark the retained projections (blue for $+1$, red for $-1$).}
\label{fig:pivot}
\end{figure}

Figure~\ref{fig:pivot} shows the projection reading on $S^{(2,1)}\otimes S^{(2,1)}$ in Young's orthogonal basis. Here the invariant vector is $(AA+BB)/\sqrt{2}$, the alternating vector is $(AB-BA)/\sqrt{2}$, and $J_2$ separates the two lines of $S^{(2,1)}$. In general, the projection algorithm needs no multiplicities as input and uses polynomially many field operations in the explicit matrix dimensions. For bounded inner degree $d$, carrying out the projection through length $t$ takes $\exp(O_d(t\log(t+1)))$ bit operations. Indeed, Schur modules of size at most $td$ sit inside tensor powers in dimension $td$ via Young symmetrizers, and the $\GL$-homomorphism equations use Lie algebra matrix units with $(td+1)^{O(td)}$ array entries. Composing at most $t$ inclusions and interpolations~\eqref{eq:project} multiplies bit lengths by at most a polynomial in those array sizes. Thus whenever we choose $t=k$ with $(k+1)^k\le n+1$, the first $k$ steps run in deterministic polynomial time in $n$.

\subsection{A multiplicity-two example}
To see the projection basis when a multiplicity exceeds one, we take $\lambda=\mu=(3,1,1)$ and record the row-superstandard tableau $T$ of shape $(3,2)$. Ordering pairs lexicographically by their two row sequences (starting with the row of $1$), the four pairs extending the prefix $T|_{[4]}$ of shape $(3,1)$ are
\[
 (P,P),\qquad (P,Q),\qquad (Q,P),\qquad (R,R),
\]
with $P,Q,R$ shown in Figure~\ref{fig:twocol}. The addable cells of $(3,1)$ have contents $3,0,-2$, tried in that order. The four columns first preserve independence at contents $3,0,-2,0$. Thus $(P,Q)$ and $(R,R)$ are precisely the two pairs recording $T$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tab,x=4.8mm,y=-4.8mm]
\yt{0}{0}{{1,2,4},{3},{5}}
\yt{5}{0}{{1,2,5},{3},{4}}
\yt{10}{0}{{1,4,5},{2},{3}}
\hi{0}{2}{5}\hi{7}{0}{5}\hi{12}{0}{5}
\foreach \x/\a in {1.5/P,6.5/Q,11.5/R}{\node at (\x,-.85) {$\a$};}
\begin{scope}[shift={(21,.5)}]
\yt{0}{0}{{1,2,3},{4,5}}\hi{1}{1}{5}
\node at (1.5,-1.25) {$T$};
\end{scope}
\node at (16.2,.7) {$(P,Q)$};
\node at (16.2,2.35) {$(R,R)$};
\draw[->,accent,line width=.75pt] (17.95,.7)--(20.55,1.12);
\draw[->,accent,line width=.75pt] (17.95,2.35)--(20.55,1.93);
\end{tikzpicture}
\caption{The two pairs in $\T(3,1,1)\times\T(3,1,1)$ recording $T$ of shape $(3,2)$. Deleting the blue box $5$ leaves both pairs over the same four-letter prefix $T|_{[4]}$, even though the two pairs lose different corners.}
\label{fig:twocol}
\end{figure}

We can check linear independence of $E_T(P,Q)$ and $E_T(R,R)$ directly. In Young's orthogonal form, the adjacent transposition $s_i=(i\,\,i+1)$ has diagonal entry $1/(c_D(i+1)-c_D(i))$ on a tableau $D$ and the nonnegative complementary off-diagonal entry on $s_i D$. Using the recurrence $J_{i+1}=s_i J_i s_i + s_i$, equation~\eqref{eq:project} at the last step becomes $E_T = E_{T|_{[4]}}(3-J_5)(J_5+2)/6$. The Gram matrix of $E_T(P,Q)$ and $E_T(R,R)$ is
\[
 \begin{pmatrix}
  5/24 & -\sqrt{15}/36 \\[2pt]
  -\sqrt{15}/36 & 7/18
 \end{pmatrix},
 \qquad\text{of determinant }\frac{5}{72}>0.
\]
Hence $E_T(P,Q)$ and $E_T(R,R)$ span the two-dimensional space $E_T(S^{(3,1,1)}\otimes S^{(3,1,1)})$. In particular, $g((3,1,1),(3,1,1),(3,2))=2$.

\subsection{Intertwiner delocalization and the content product}
\begin{proposition}[Intertwiner delocalization]\label{prop:deloc}
Let $E$ be a finite-dimensional irreducible unitary representation of a group $G$ with $\dim E=f$, and let $W$ be any finite-dimensional unitary $G$-representation. Every unit $G$-invariant vector $u\in(W\otimes E)^G$ has squared overlap at most $1/f$ with every unit product vector $w\otimes e$, and the diagonal entries of the invariant projector onto $(W\otimes E)^G$ in any orthonormal product basis are at most $1/f$. In particular, any $k$-dimensional subspace of $(S^\lambda\otimes S^\mu\otimes S^\theta)^{S_n}$ requires support on at least $k\max(f^\lambda,f^\mu,f^\theta)$ product basis vectors, and any $k$-dimensional subspace of $(M_{\Lambda,\beta}\otimes S^\theta)^{S_n}$ requires support on at least $kf^\theta$ product basis vectors.
\end{proposition}
\begin{proof}
Identify $u\in(W\otimes E)^G$ with a $G$-equivariant map $\Phi_u\colon E^*\to W$, normalized by $\operatorname{tr}(\Phi_u^*\Phi_u)=1$. By Schur's lemma, $\Phi_u^*\Phi_u = f^{-1}I_{E^*}$. Thus for any unit vectors $e\in E$ and $w\in W$,
\[
 |\langle u, w\otimes e\rangle|^2 = |\langle \Phi_u(\bar e), w\rangle|^2 \le \|\Phi_u(\bar e)\|^2 = \frac{1}{f}.
\]
Taking the supremum over unit invariant vectors bounds every diagonal entry of the orthogonal projector onto $(W\otimes E)^G$ by $1/f$. The projector onto any $k$-dimensional subspace of the invariant space has the same diagonal bound and trace $k$, which gives support size at least $kf$. Taking $E=S^\theta$ yields $kf^\theta$ for plethysm, and permuting the three factors gives $k\max(f^\lambda,f^\mu,f^\theta)$ for Kronecker.
\end{proof}

The Jucys--Murphy elements also suggest the hook bounds in Theorem~\ref{thm:headline}. For a homogeneous symmetric function $F$ written in power sums, let $P_F(z)$ denote its \term{content product}, defined by specializing $p_j=z^{j-1}$ for all $j\ge 1$. Recall that $\bar h(\xi)=(\prod_{u\in\xi}h_\xi(u))^{1/|\xi|}$ is the geometric mean hook length of $\xi$.

\begin{proposition}[The content product]\label{prop:content}
For every partition $\xi\vdash m$ and every $\theta\vdash n$, $\beta\vdash d$,
\begin{equation}\label{eq:content}
 P_{s_\xi}(z) = \frac{f^\xi}{m!}\prod_{u\in\xi}(1+z\,c(u)),
 \qquad
 P_{s_\theta[s_\beta]}(z) = \frac{f^\theta}{n!}\prod_{u\in\theta}\bigl(P_{s_\beta}(z) + z^d c(u)\bigr).
\end{equation}
In particular, $P_{s_\xi}(z)$ is nonzero for $|z|<H_\xi^{-1}$, and $P_{s_\theta[s_\beta]}(z)$ is nonzero for $|z|<(2\bar h(\beta) H_\theta^{1/d})^{-1}$ whenever $|z|<(2H_\beta)^{-1}$.
\end{proposition}
\begin{proof}
In $\C[S_m]$, expanding $\prod_{j=1}^m(1+zJ_j)$ inductively shows that each new letter $j$ either stays fixed (contributing $1$) or is inserted into an existing cycle (contributing $z$). Thus
\[
 \prod_{j=1}^m(1+zJ_j) = \sum_{\pi\in S_m} z^{m-\#\mathrm{cycles}(\pi)}\pi.
\]
Taking the trace on $S^\xi$ and comparing with Frobenius's formula $s_\xi=\frac{1}{m!}\sum_{\pi\in S_m}\chi^\xi(\pi)p_{\mathrm{type}(\pi)}$ proves the first identity in~\eqref{eq:content}. For any homogeneous $G$ of degree $d$ with rational power-sum coefficients, every basis term $p_\mu$ ($\mu\vdash d$) satisfies $P_{p_j[p_\mu]}(z)=\prod_r z^{j\mu_r-1}=z^{d(j-1)}\prod_r z^{\mu_r-1}=z^{d(j-1)}P_{p_\mu}(z)$, and linearity of $p_j[-]$ gives $P_{p_j[G]}(z)=z^{d(j-1)}P_G(z)$. Substituting $p_j\mapsto P_G(z)^j\,(z^d/P_G(z))^{j-1}$ into $s_\theta$ multiplies $P_{s_\theta}(z^d/P_G(z))$ by $P_G(z)^n$, giving the second identity of~\eqref{eq:content}.

Since $|c(u)|<H_\xi$ for every box $u\in\xi$, the first product has no root inside $|z|<H_\xi^{-1}$. For $|z|<(2H_\beta)^{-1}$, every factor $1+zc(u)$ of $P_{s_\beta}(z)$ has modulus greater than $1/2$. By the hook-length formula $f^\beta/d!=\bar h(\beta)^{-d}$, we therefore have $|P_{s_\beta}(z)|>(2\bar h(\beta))^{-d}$. Whenever $|z|<(2\bar h(\beta)H_\theta^{1/d})^{-1}$, each term satisfies $|z^d c(u)| < |z|^d H_\theta < (2\bar h(\beta))^{-d} < |P_{s_\beta}(z)|$, so the second product cannot vanish.
\end{proof}

Already along the one-parameter curve $p_j=z^{j-1}$, the exact $1/d$ exponent on $H_\theta$ and the geometric mean $\bar h(\beta)$ emerge directly from Jucys--Murphy eigenvalues. We next prove a polydisk bound with the same outer exponent and $H_\beta$ in place of $\bar h(\beta)$.

\section{Zero-free polydisks and the character contraction}\label{sec:polydisks}

This section establishes the two analytic inputs used throughout the counting constructions: zero-free polydisks preserved under plethysm (Lemma~\ref{lem:scale}), and a uniform character-contraction bound (Lemma~\ref{lem:anal}) proved via an arbitrary-direction Cauchy estimate. Throughout Sections~\ref{sec:polydisks} and~\ref{sec:integers}, the letter $n$ denotes the total degree of the character pairing (so $n$ stands for $nd$ in the plethysm notation of Section~\ref{sec:intro}). All implied constants in $O(\cdot)$ and $\Omega(\cdot)$ are absolute unless indicated by a subscript. We set $r=3$ for Kronecker coefficients and $r=2$ for plethysm. The first $r-1$ factors are fixed Schur functions $F_i=s_{\lambda_i}$ ($1\le i<r$), and the last factor $F_r=G$ is the Frobenius characteristic of a representation of $S_n$ (namely $G=F$ in the Kronecker case and $G=F[s_\beta]$ in the plethysm case).

\subsection{The scale of a Schur function and preservation under plethysm}
We say that a homogeneous real symmetric function $G$ of degree $s\ge 1$ has \term{scale} $R\ge 1$ if its leading power-sum coefficient satisfies $a_G=G(1,0,\ldots)\ge R^{-s}$ and
\[
 G(1,p_2,p_3,\ldots)\ne 0 \qquad\text{whenever } |p_j|\le R^{1-j} \text{ for all } j\ge 2,
\]
for complex arguments $p_j$ with $p_1=1$. Thus the scale controls both the value at the origin in $(p_2,p_3,\ldots)$ and a complex polydisk around it free of zeros. A product of symmetric functions inherits the maximum of the scales of its factors. For the base Schur estimate we follow the elegant Jacobi--Trudi elimination argument of Panova~\cite[\S3]{pa}, writing out the details in the scale formulation needed for plethystic composition.

\begin{lemma}[Scale under Schur functions and plethysm]\label{lem:scale}
Every Schur function $s_\xi$ has scale $2^{16}H_\xi$. If $F$ and $G$ have scales $A$ and $B$ respectively and $G$ has degree $d$, then the plethysm $F[G]$ has scale $8BA^{1/d}$.
\end{lemma}
\begin{proof}
For a nonempty partition $\xi$, the hook-length formula gives $a_{s_\xi}=f^\xi/|\xi|!\ge H_\xi^{-|\xi|}$. To show that $s_\xi$ does not vanish on the polydisk $|p_j|\le (2^{16}H_\xi)^{1-j}$, put $H=H_\xi$ and $h=1/H$. Since the Jacobi--Trudi formula expresses $s_\xi$ as a determinant of complete homogeneous functions $h_k$ with $k\le H$, power sums $p_j$ with $j>H$ do not appear. We may therefore set $p_{H+1}=0$. Define power series $b_t(X)$ recursively for $0\le t\le H$ by
\[
 b_0(X)=X,
 \qquad
 b_t(X) = X\left(1 + \sum_{j=2}^{t+1} p_j H^{j-1} \prod_{v=1}^{j-1} b_{t-v}(X-vh)\right)^{-1}.
\]
Equip power series with the absolute coefficient norm $\|\sum c_i X^i\|_r = \sum |c_i|r^i$. Translating $X$ by $-vh$ increases the evaluation radius by at most $vh$. We induct on $t$ at radius $67-th$. Each factor $b_{t-v}(X-vh)$ is evaluated at radius at most $67-(t-v)h$, where $\|b_{t-v}\|\le 128$ by induction. Since $|p_j|H^{j-1}\le 2^{-16(j-1)}$, the correction to $1$ inside the inverse has norm at most $\sum_{j\ge 1}(128/2^{16})^j = 1/511$. The geometric series gives $\|b_t-X\|_{67-th}\le 67/510 < 1/4$ and hence $\|b_t\|_{67-th}\le 67+1/4 < 128$, closing the induction.

At $X=kh$ ($0\le k\le t$), the products inside the denominator telescope. Together with Newton's identity $kh_k=\sum_{j=1}^k p_j h_{k-j}$ (with $h_0=1$ and $h_{-1}=0$), induction on $k$ gives
\[
 h_k\ne 0,
 \qquad
 b_t(kh)=\frac{h_{k-1}}{H h_k}
 \qquad (0\le k\le t).
\]
Indeed, for $k\ge 1$, the denominator before inversion equals $kh_k/h_{k-1}$, which is already nonzero by the norm bound $1/511<1$. Terms with $j>k$ contain the factor $b_{t-k}(0)=0$ and vanish.

\smallskip\noindent\emph{Elimination.}
We next write the Jacobi--Trudi matrix of $s_\xi$ with columns in reverse order, numbered $j=0,1,\ldots,\ell(\xi)-1$. At the distinct nodes $x_i=(\xi_i+\ell(\xi)-i)h\in[0,1]$, divide row $i$ by $h_{x_i/h}$ and column $j$ by $H^j$. The $(i,j)$-entry becomes $\prod_{0\le v<j} a(x_i,vh)$ where $a(x,y)=b_H(x-y)$. Whenever an index $x_i/h-v$ is negative, the factor $b_H(0)=0$ supplies the required zero.

To eliminate a pivot row at node $u$, subtract $a(u,jh)$ times column $j$ from column $j+1$ in descending order of $j$. Delete the pivot row and column $0$, and divide each remaining row $x$ by $(x-u)\,Da(x,0)$, where $Df=(f(x)-f(u))/(x-u)$ is the divided difference. The telescoping product collapses again to the same matrix shape, now built from
\[
 \widetilde a(x,y) = a(x,y)\,\frac{Da(x,y+h)}{Da(x,y)}.
\]
To track the error across all $\ell(\xi)\le H$ eliminations simultaneously, write $a(x,y)=x-y+E(x,y)$ and let $f(r)=\|E\|_{2,r}$ denote the two-variable absolute coefficient norm at radii $2$ in $x$ and $r$ in $y$. Because $|u|\le 1$, each monomial satisfies $\|D(x^m)\|_2=\|\sum_{s=0}^{m-1}x^s u^{m-1-s}\|_2\le 1+2+\cdots+2^{m-1}<2^m$, so $\|DE\|_{2,r}\le f(r)$. Since $D(x-y)=1$, we have $Da(x,y)=1+DE(x,y)$. Writing
\[
 \widetilde E = E + a\,\frac{DE(x,y+h)-DE(x,y)}{1+DE(x,y)}
\]
yields, whenever $f(r)<1$, the recurrence
\[
 \widetilde f(r) \le f(r) + \frac{2+r+f(r)}{1-f(r)}\bigl(f(r+h)-f(r)\bigr).
\]
Here the difference bound follows termwise from expanding $(y+h)^j-y^j$, since the power-series coefficients of $f$ are nonnegative.

At step $t$ ($0\le t\le H$), set $R_t = 67e^{-2th}-3$. Initially $R_0=64$, and since $|x|+|y|\le 66$ on radii $(2,64)$, we have $f(64)\le \|b_H(X)-X\|_{66}<1/4$. Assume inductively that $f(R_t)\le 1/4$ and put $r=R_{t+1}$. Then $r\ge R_H = 67e^{-2}-3 > 5$, so
\[
 \frac{2+r+f(r)}{1-f(r)} \le 2(r+3) \le \frac{R_t - r}{h},
\]
because $R_t-r=(r+3)(e^{2h}-1)\ge 2h(r+3)$. By convexity of $f$, this gives $\widetilde f(r)\le f(R_t)\le 1/4$. Hence $|Da(x,0)|\ge 3/4$ at every step, every pivot is nonzero, and the final $1\times 1$ entry is $1$. This proves that $s_\xi$ has scale $2^{16}H_\xi$.

\smallskip\noindent\emph{Composition.}
For the plethysm $F[G]$, set $\rho=(8BA^{1/d})^{-1}$ and $u=B\rho\le 1/8$. Whenever $|p_k|\le\rho^{k-1}$ for all $k\ge 2$, the univariate polynomial $z\mapsto G(1,zp_2,z^2p_3,\ldots)/a_G$ has degree at most $d-1$, constant term $1$, and all roots outside the disk $|z|\le 1/u$. Factoring over its roots gives $e^{-2du}\le |G(1,p_2,\ldots)/a_G|\le e^{du}$, since $1-u\ge e^{-2u}$ for $u\le 1/8$.

For each $j\ge 1$, put $P_j=G(p_j,p_{2j},\ldots)$, so that $F[G]=P_1^{\deg F}F(1,P_2/P_1^2,P_3/P_1^3,\ldots)$. Dividing the $k$th argument $p_{kj}$ by $\rho^{k(j-1)}$ leaves arguments bounded by $\rho^{k-1}$. When the rescaled first argument lies on the unit circle, homogeneity reduces the bound to the case of first argument $1$ by rotating each $k$th argument by the corresponding power. The maximum principle then extends the estimate to the whole disk $|z|\le 1$. Restoring the factor $\rho^{d(j-1)}$ gives
\[
 |P_j|\le a_G\rho^{d(j-1)}e^{du} \quad (j\ge 2),
 \qquad
 |P_1|\ge a_G e^{-2du}.
\]
Because $a_G\ge B^{-d}$ and $1+2j\le 5(j-1)$ for all $j\ge 2$, we obtain
\[
 \left|\frac{P_j}{P_1^j}\right|
 \le a_G^{1-j}\rho^{d(j-1)}e^{(1+2j)du}
 \le \bigl(B\rho e^{5u}\bigr)^{d(j-1)}
 \le \bigl(\tfrac{1}{8}e^{5/8}A^{-1/d}\bigr)^{d(j-1)}
 \le A^{1-j}.
\]
Thus $F(1,P_2/P_1^2,\ldots)\ne 0$. Finally, $a_{F[G]}=a_F a_G^{\deg F}\ge A^{-\deg F}B^{-d\deg F}\ge (8BA^{1/d})^{-d\deg F}$, completing the proof.
\end{proof}

\subsection{The contraction operator and factorial cumulants}\label{sec:contraction}
To keep parameter dependencies transparent, we choose our scales in a fixed order: first we take $R_i$ from Lemma~\ref{lem:scale}, next we let $B_i$ be the least power of two satisfying $B_i\ge 2^{30}R_i$, and finally we work under the single threshold $q\le 2^{-400}$ defined below (no further condition is imposed on $B_i$ in this section). Write $a_i=F_i(1,0,\ldots)$ and define the pairing, the \term{identity contribution}, and the \term{contraction parameter} by
\[
 \pairing(F) = \left\langle \prod_{i<r}\chi^{\lambda_i},\, \chi_G \right\rangle_{S_n},
 \qquad
 M = (n!)^{r-1}\prod_{i=1}^r a_i,
 \qquad
 q = \frac{\prod_{i=1}^r B_i}{n^{r-1}}.
\]
Here $M$ is the contribution of the identity permutation to Frobenius's character formula. Since $a_i\ge B_i^{-n}$ and $n!\ge(n/e)^n$, we have $M\ge(e^{-4}/q)^n$. Notice also that $q\ge n^{-2}$, because each $B_i\ge 2^{30}$ and $r\le 3$. Throughout the remainder of this section we assume $q\le 2^{-400}$.

We now rewrite the character pairing as a differential operator acting on rescaled symmetric functions. Introduce one formal variable $x_j$ of weight $j$ for each cycle length $2\le j\le n$, and define
\[
 U_i(x) = a_i^{-1} F_i\!\left(1, \frac{2x_2}{nB_i}, \ldots, \frac{nx_n}{nB_i^{n-1}}\right)
 \qquad (1\le i\le r).
\]
For $i<r$, multiply each homogeneous component of $U_i$ of weight $s$ by the \term{falling-factorial correction} $n^s/(n)_s$, where $(n)_s=n!/(n-s)!$, and call the resulting polynomial $V_i(x)$. We leave the last factor unchanged by setting $V_r=U_r$, because the conjugacy-class size contains only one falling factorial $(n)_s$.

Give the $r$ factors separate variable sets $x_i=(x_{i2},\ldots,x_{in})$ with $\dd_{ij}=\dd/\dd x_{ij}$. Let $\Trunc$ be the linear operator summing the coefficients of $w^0,w^1,\ldots,w^n$, and set $\tau_j=nq^{j-1}/j$. For any subset $A\subseteq\{2,\ldots,n\}$ of allowed nontrivial cycle lengths, write $\pairing^A(F)$ for the character pairing restricted to permutations whose nontrivial cycles all have lengths in $A$. Then
\begin{equation}\label{eq:con}
 \frac{\pairing^A(F)}{M} = \Trunc\left.\exp\!\left(\sum_{j\in A} w^j\tau_j\prod_{i=1}^r \dd_{ij}\right)\prod_{i=1}^r V_i(x_i)\right|_{x=0}.
\end{equation}
To verify~\eqref{eq:con}, take a cycle-multiplicity vector $b=(b_j)$ of total weight $s=\sum jb_j\le n$. The derivative of $V_i$ at $x=0$ equals the normalized character $\chi_{F_i}(b,1^{n-s})/\chi_{F_i}(1)$ multiplied by $\prod_j(n/B_i)^{(j-1)b_j}$, with an extra $(n)_s/n^s$ when $i=r$. Multiplying by $\prod_j\tau_j^{b_j}/b_j!$ cancels all factors of $B_i$ and $n^s$, leaving precisely the conjugacy-class size $(n)_s/\prod_j j^{b_j}b_j!$ times the product of character ratios.

\begin{lemma}[Contraction]\label{lem:anal}
For $q\le 2^{-400}$, uniformly over all subsets $A\subseteq\{2,\ldots,n\}$,
\[
 \frac{\pairing^A(F)}{M} = \exp(O(nq)).
\]
\end{lemma}

The apparent obstacle to taking absolute values in~\eqref{eq:con} is the factor $n$ inside $\tau_j=nq^{j-1}/j$: a list of $t$ cycles contributes $n^t/t!$ before any derivatives are estimated. Following the translation and connected expansion of Panova~\cite[\S\S3--4]{pa}, we translate each variable $x_{ij}$ so that every remaining differential operator couples at least two factors simultaneously. At the new origin, each coupled derivative saves a factor $\sqrt{t/n}$ via Cauchy's inequality. Together the $2t$ savings reduce $n^t/t!$ to at most $t^t/t!\le e^t$, which the powers of $q\le 2^{-400}$ absorb. We prove the intermediate derivative bound in arbitrary complex directions so that Section~\ref{sec:integers} can extract polarized coefficients term by term.

For each factor $1\le i\le r$, let $K_i = [\wt\le n]\log V_i$ be the formal logarithm of $V_i$ at the origin, truncated at total weight $n$. We first bound the derivatives, or \term{cumulants}, of $K_i$ at $0$: for any list $\alpha$ of $k\ge 1$ derivatives of total weight $s$ in one factor,
\begin{equation}\label{eq:cumulant}
 |\dd^\alpha K_i(0)| \le k!\,n^{1-k}16^{-s}.
\end{equation}
To prove~\eqref{eq:cumulant}, first ignore the falling-factorial correction and consider the univariate polynomial $z\mapsto U_i(nzy)$ for complex coordinates $|y_j|\le 2^{29(j-1)}$. Since $j\le 2^{j-1}$ and $B_i\ge 2^{30}R_i$, we have $|jzy_j/B_i^{j-1}|\le R_i^{1-j}$ on $|z|\le 1$. Thus $U_i(nzy)$ is zero-free on $|z|\le 1$ and has degree at most $n$. Factoring over its roots bounds the coefficient of $z^k$ in $\log U_i(nzy)$ by $n/k$. Applying Cauchy's inequality in $y$ then yields
\[
 |\dd^\alpha\log U_i(0)| \le (k-1)!\,n^{1-k}2^{-29(s-k)} \le k!\,n^{1-k}2^{-14s},
\]
since $s\ge 2k$. This already proves~\eqref{eq:cumulant} for the uncorrected factor $i=r$.

For $i<r$ and $s\le n$, we incorporate the falling-factorial factor $n^s/(n)_s$. Represent a list of $k$ derivatives of indices $j_1,\ldots,j_k$ ($\sum j_a=s$) as $k$ labelled groups of sizes $j_1,\ldots,j_k$ on a total of $s$ letters. Expanding $U_i=\exp(\log U_i)$ partitions the $k$ groups into $l$ blocks ($1\le l\le k$), contributing one derivative of $\log U_i$ per block. Expanding the correction factor by geometric series gives
\[
 \frac{n^s}{(n)_s} = \prod_{v=1}^s\left(1-\frac{v-1}{n}\right)^{-1}
 = \sum_{\substack{1\le u_a < v_a \le s \\ v_1\le\cdots\le v_m}} n^{-m},
\]
summed over all $m\ge 0$. Join two groups by an edge whenever they belong to the same block or contain the two letters of a pair $(u_a,v_a)$. Because all pairs sharing a right endpoint $v_a$ lie in one connected component, the connected components determine the pair list on each component, and conversely the pair lists of components merge uniquely in nondecreasing order of right endpoint. By the exponential formula, $\dd^\alpha\log V_i(0)$ sums over precisely the \emph{connected} configurations of blocks and pairs.

Connecting $l$ blocks requires at least $l-1$ pairs, so $m\ge l-1$. Write $n^{-m}=(s/n)^m s^{-m}\le (s/n)^{l-1}s^{-m}$. Summing $s^{-m}$ over all pair lists (connected or not) recovers $s^s/s!\le e^s$ by the same product formula. Moreover, lining up the $k$ groups in $k!$ orders, inserting $l-1$ dividers, and dividing by $l!$ for block order shows that the sum of the products of block factorials over all partitions into $l$ nonempty blocks is $k!\binom{k-1}{l-1}/l!$. Combining these estimates gives
\[
 |\dd^\alpha K_i(0)|
 \le k!\,n^{1-k}2^{-14s}e^s \sum_{l=1}^k \binom{k-1}{l-1}\frac{s^{l-1}}{l!}
 \le k!\,n^{1-k}2^{-14s}2^k e^{2s}
 \le k!\,n^{1-k}16^{-s},
\]
using $\sum_{l\ge 1}s^{l-1}/l!\le e^s$ and $s\ge 2k$. For $s>n$, $\dd^\alpha K_i(0)=0$ by truncation. This proves~\eqref{eq:cumulant}.

\subsection{Translation and the arbitrary-direction Cauchy bound}
We now choose a translation that cancels the single-factor terms in~\eqref{eq:con}. Given real centres $|m_{ij}|\le 1$ ($j\in A$, with $m_{ij}=0$ for $j\notin A$), set
\begin{gather*}
 z_{ij}(w) = w^j\tau_j\prod_{h\ne i} m_{hj},
 \qquad
 C(w) = -(r-1)\sum_{j\in A} w^j\tau_j\prod_{i=1}^r m_{ij},\\
 Z(w) = \exp\!\left(C(w)+\sum_{i=1}^r K_i(z_i(w))\right),
\end{gather*}
with $z_{ij}=0$ for $j\notin A$. On the disk $|w|\le 4$, the sum of the absolute translations in any factor satisfies $\sum_{j\in A}|z_{ij}(w)|\le \sum_{j\ge 2} 4^j(nq^{j-1}/j)\le 16nq$. Summing~\eqref{eq:cumulant} by Taylor's theorem gives, on $|w|\le 4$,
\begin{equation}\label{eq:shifted-cum}
 |K_i(z_i)|\le 32nq,
 \qquad
 |\dd^\alpha K_i(z_i)| \le k!\,n^{1-k}16^{-s}(1-16q)^{-k-1} \le k!\,n^{1-k}4^{-s}.
\end{equation}
In particular, $\exp(-256nq)\le |Z(w)|\le\exp(256nq)$ on $|w|\le 4$, and $Z(1)>0$ for real centres.

To eliminate single-factor terms at $w=1$, we solve the fixed-point system $m_{ij}=\dd_{ij}K_i(z_i(1))$ ($j\in A$) up to error $1/n$. By~\eqref{eq:shifted-cum} and $\sum_{j\in A}\tau_j\le nq$, the fixed-point map preserves the real unit box $[-1,1]^{r|A|}$ and has maximum-norm Lipschitz constant at most $64q\ll 1/2$. Starting at $m=0$ and iterating $a=\ceil{4\log_2(n+2)}$ times---rounding each coordinate down to $a$ binary places after each step---produces dyadic rational centres $m_{ij}$ with $|m_{ij}-\dd_{ij}K_i(z_i(1))|\le 2^{1-a}\le 1/n$.

Write $\Delta_{ij}=\dd_{ij}-m_{ij}$. The terms of degree zero and one in $\Delta$ inside the exponent of~\eqref{eq:con} sum precisely to $C(w)+\sum_{i,j}z_{ij}(w)\dd_{ij}$. Hence only operators coupling at least two factors survive:
\begin{equation}\label{eq:edges}
 \mathcal E = \sum_{j\in A}\sum_{\substack{B\subseteq[r]\\|B|\ge 2}} w^j a_{jB}\prod_{i\in B}\Delta_{ij},
 \qquad
 a_{jB} = \tau_j\prod_{i\notin B} m_{ij}.
\end{equation}
Because every differentiation or translation of index $j$ carries a factor $w^j$, monomials of weight above $n$ in any factor never contribute to $\Trunc$ (which retains only degrees $\le n$ in $w$). Replacing $V_i$ by $e^{K_i}$ is therefore exact, and~\eqref{eq:con} becomes
\[
 \frac{\pairing^A(F)}{M} = \Trunc\!\left(e^{C(w)}\left.\exp(\mathcal E)\prod_{i=1}^r e^{K_i(x_i)}\right|_{x_i=z_i(w)}\right).
\]

We next bound derivatives in arbitrary complex directions inside a single factor (suppressing the index $i$). For any complex vector $u=(u_j)$ with $\sum_j|u_j|\le 1$, let $D_u=\sum_j u_j\dd_{ij}$ be the ordinary directional derivative, and call $\widetilde D_u = D_u - \sum_j u_j m_{ij}$ the \term{centred derivative} (requiring $u$ to be supported on $A$). For any $k$ centred derivatives and $l$ ordinary derivatives with $k+l\le n$, and any integer $t$ with $k\le t\le n$, we claim that
\begin{equation}\label{eq:marked}
 \left|e^{-K(z)}\prod_{a=1}^k \widetilde D_{u_a}\prod_{b=1}^l D_{v_b}\,e^{K(z)}\right|
 \le 16^{k+l}\begin{cases}
  (t/n)^{k/2} & \text{if } w=1,\\
  1 & \text{if } |w|=4,
 \end{cases}
\end{equation}
interpreting $(t/n)^{k/2}=1$ when $k=0$.

To verify~\eqref{eq:marked}, assign a fresh variable $x_a$ to each of the $k+l$ derivatives and extract the coefficient of $x_1\cdots x_{k+l}$ from
\[
 \exp\!\left(K(z+v)-K(z)-\sum_{a=1}^k x_a\,u_a\cdot m\right),
 \qquad v=\sum_{a=1}^k x_a u_a + \sum_{b=1}^l x_{k+b} v_b.
\]
At $w=1$ (with $k>0$), choose Cauchy radii $r_a=\sqrt{n/t}/8$ for $1\le a\le k$ and $r_a=1/8$ for $a>k$. Since $|\dd_j K(z)-m_j|\le 1/n$ for $j\in A$, the linear term in the exponent has modulus at most $k\sqrt{n/t}/(8n) + l/4$. Putting $R=\sum|x_a|$, we have $R\le (k\sqrt{n/t}+l)/8\le n/4$ and $R^2\le n(k+l)/32$. By~\eqref{eq:shifted-cum}, the higher Taylor terms contribute at most $\sum_{j\ge 2}n^{1-j}R^j = R^2/(n-R)\le (k+l)/24$. At $|w|=4$ or when $k=0$, take all radii equal to $1/8$ and bound the linear term by $2R\le (k+l)/4$. In both cases the exponent has modulus at most $(k+l)/2$, so Cauchy's inequality proves~\eqref{eq:marked}.

Finally, we combine the factors. Consider an ordered list of $t$ operators from~\eqref{eq:edges} of total weight $s$, divided by $t!$, together with $l_i$ additional ordinary directional derivatives in factor $i$ ($L=\sum l_i$) and an external factor $w^h$ with $s+h\le n$, acting on $\prod e^{K_i}$ (with at most $n$ derivatives per factor). Each centred derivative in the list may be replaced by any complex direction of $\ell^1$-norm at most $1$, keeping its scalar weight $a_{jB}$ and $w^j$. After applying $\Trunc$, we claim that the modulus of the resulting term divided by $Z(1)$ is at most
\begin{equation}\label{eq:oneTerm}
 2\cdot 4^{s+h}\,64^{rt+L}\,q^{s-t}.
\end{equation}
Indeed, if $k_i$ centred derivatives land in factor $i$, then $k_i\le t$ and $\sum_{i=1}^r k_i\ge 2t$ (since $|B|\ge 2$ in~\eqref{eq:edges}). Write $\Trunc$ as evaluation at $w=1$ minus the Taylor tail of degrees $>n$. At $w=1$, equation~\eqref{eq:marked} and $\tau_j=nq^{j-1}/j$ yield a total power of $n$ bounded by
\[
 \frac{n^t}{t!}\left(\frac{t}{n}\right)^{\sum_i k_i/2} \le \frac{t^t}{t!} \le e^t
\]
(equal to $1$ when $t=0$). For the Taylor tail beyond degree $n$, Cauchy's estimate on $|w|=4$ using the second line of~\eqref{eq:marked} costs at most
\[
 4^{s+h}\cdot 4^{-n}\,\frac{\max_{|w|=4}|Z(w)|}{Z(1)}\,\frac{n^t}{t!}
 \le 4^{s+h}\left(\frac{e^{1+512q}}{4}\right)^n \le 4^{s+h}.
\]
Gathering the factors $16^{rt+L}e^t\le 64^{rt+L}$ and $q^{s-t}$ proves~\eqref{eq:oneTerm}.

\begin{proof}[Proof of Lemma~\ref{lem:anal}]
For the empty list ($t=0,s=0,L=0,h=0$), the Taylor-tail bound on $|w|=4$ gives $\Trunc(Z) = Z(1)(1+O(4^{-n}e^{512nq}))$. At weight $s\ge 2$, the number of ordered lists of operators from~\eqref{eq:edges} is at most $64^s$ (counting compositions of $s$ and subsets $B\subseteq[r]$). Because $t\le s/2$ for every nonempty list, summing~\eqref{eq:oneTerm} gives a relative error bounded by
\[
 \sum_{s\ge 2} 2\cdot 64^s\cdot 4^s\cdot 64^{3s/2}\,q^{s/2} = O(q) < \frac{1}{4}
\]
for $q\le 2^{-400}$. Recall that $q\ge n^{-2}$, so the empty-list tail $4^{-n}e^{512nq}$ is also $O(q)$. Hence both $\Trunc(Z)$ and $\pairing^A(F)/M$ lie between $Z(1)/2$ and $2Z(1)$, proving $\pairing^A(F)/M=\exp(O(nq))$.
\end{proof}

\section{Single-prime integerization and counting on target tableaux}\label{sec:integers}

We now convert the signed character expansion of Section~\ref{sec:polydisks} into an exact positive count on standard tableaux. Lemma~\ref{lem:carries} turns global fractional parts into bounded local integer carries at the vertices of a split/join graph, Section~\ref{sec:grid} constructs that graph from Schur alternants and bounds its reserves and bit cost, and Section~\ref{sec:proof-headline} embeds the resulting intervals into $\T(\Lambda)$ in deletion order to prove Theorem~\ref{thm:headline}(1)--(2).

\subsection{Prime carries}
A \term{split} replaces a rational summand by several with the same sum. A \term{join} reverses a split. In the resulting directed acyclic graph, the edge values $x$ satisfy $\sum_{\mathrm{in}}x=\sum_{\mathrm{out}}x$ at each internal vertex. Suppose the initial values sum to $\pairing(F)$ and have denominators dividing powers of a prime $p$. The terminal values $h$ and $X_{b,Y}$ have denominators prime to $p$.

\begin{lemma}[Prime carries]\label{lem:carries}
For any rational number $x=a/(p^e b)$ with $b>0$ prime to $p$, define
\[
 \omega_p(x) = \frac{a(p^e)^{-1}\bmod b}{b} \in [0,1)
 \qquad (\omega_p(x)=0 \text{ if } b=1).
\]
At each internal vertex $v$, define the \term{carry} $c_v = \sum_{\mathrm{out}}\omega_p(x) - \sum_{\mathrm{in}}\omega_p(x)$. Then each $c_v$ is an integer satisfying $|c_v|\le\deg(v)$, and
\[
 \pairing(F) = \floor{h} + \sum_{b\ne 0,Y}\floor{X_{b,Y}} + \sum_v c_v.
\]
\end{lemma}
\begin{proof}
By construction, $x-\omega_p(x)\in\Z[1/p]$. Since $\Z[1/p]\cap\Z_{(p)}=\Z$, this uniquely characterizes $\omega_p(x)\in[0,1)$ with denominator prime to $p$. At every internal vertex $v$, conservation of edge values gives
\[
 c_v = \sum_{\mathrm{in}}(x-\omega_p(x)) - \sum_{\mathrm{out}}(x-\omega_p(x)).
\]
Hence $c_v\in\Z[1/p]\cap\Z_{(p)}=\Z$, and $|c_v|\le\deg(v)$ since $0\le\omega_p(x)<1$.

At each stage the current summands form a cut (Figure~\ref{fig:carry}). Let $\Omega$ be the sum of $\omega_p(x)$ over these summands. Initially $\Omega=0$. Passing $v$ changes $\Omega$ by $c_v$, so $\Omega$ stays integral. At the final cut $\omega_p(x)=x-\floor{x}$, giving $\sum_v c_v=\pairing(F)-\sum_{\mathrm{term}}\floor{x}$.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  zero/.style={ink,line width=.72pt,dash pattern=on 2.6pt off 2.0pt},
  unit/.style={accent,line width=1.05pt},
  slice/.style={stone!85,line width=.62pt,dash pattern=on 1.3pt off 2.0pt},
  actzero/.style={circle,fill=stone,inner sep=0pt,minimum size=3.4pt},
  actpos/.style={circle,fill=accent,inner sep=0pt,minimum size=3.8pt},
  actneg/.style={circle,fill=crimson,inner sep=0pt,minimum size=3.8pt}]
\foreach \offset/\middle/\titletext in {0/0/Join first,7.55/2/Split first}{
 \begin{scope}[xshift=\offset cm]
 \node at (2.87,1.66) {\itshape \titletext};
 \node at (-.32,-1.45) {$\Omega$};
 \foreach \x/\mass in {.32/0,2.87/\middle,5.42/1}{
   \draw[slice] (\x,1.10)--(\x,-1.10);
   \node at (\x,-1.45) {$\mass$};}
 \end{scope}}
\foreach \s in {-1,1}{
 \draw[zero] (0,\s*.75)--(.53,\s*.75) .. controls (1.06,\s*.75) and (1.17,0) .. (1.78,0);
 \draw[unit] (3.96,0) .. controls (4.57,0) and (4.68,\s*.89) .. (5.21,\s*.89)--(5.74,\s*.89);}
\draw[zero] (1.78,0)--(3.96,0);
\draw[unit] (3.96,0)--(5.74,0);
\node[actzero,label={[text=stone]above:$0$}] at (1.78,0) {};
\node[actpos,label={[text=accent]above:$\boldsymbol{+1}$}] at (3.96,0) {};
\begin{scope}[xshift=7.55cm]
\foreach \s in {-1,1}{
 \draw[zero] (0,\s*.75)--(1.50,\s*.75);
 \draw[unit] (1.50,\s*.75) .. controls (2.14,\s*.75) and (2.23,\s*.89) .. (2.87,\s*.89)--(5.74,\s*.89);
 \foreach \dy in {.25,.41}{
  \draw[unit] (1.50,\s*.75) .. controls (2.14,\s*.75) and (2.23,\s*\dy) .. (2.87,\s*\dy)
   .. controls (3.51,\s*\dy) and (3.65,0) .. (4.24,0);}
 \node[actpos] at (1.50,\s*.75) {};
 \node[text=accent] at (1.50,\s*1.11) {$\boldsymbol{+1}$};}
\draw[unit] (4.24,0)--(5.74,0);
\node[actneg,label={[text=crimson]above:$\boldsymbol{-1}$}] at (4.24,0) {};
\end{scope}
\end{tikzpicture}
\caption{Two ways to turn two halves into three thirds ($p=2$). Vertices show carries (blue for $+1$, red for $-1$). Dashed edges contribute zero to $\Omega$ and each solid blue strand contributes $1/3$. On the right each half splits into a third and a sixth. Each sixth gives two strands since $1/6-2/3=-1/2$. Joining the sixths replaces four strands by one.}
\label{fig:carry}
\end{figure}

Write $a_v=c_v$ at an internal vertex and $a_v=\floor{X_{b,Y}}$ at a nonhead terminal. To absorb negative values, assign integer \term{reserves} $b_v\ge |a_v|$ with $\sum_v b_v\le\floor h$. The intervals
\begin{equation}\label{eq:intervals}
 I_0 = [0,\floor{h}-\textstyle\sum_v b_v)
 \qquad\text{and}\qquad
 I_v = [0,b_v+a_v) \quad (v \text{ an internal vertex or nonhead terminal})
\end{equation}
tagged by their indices have total cardinality $\pairing(F)$. Membership in $I_v$ inspects only the edges at $v$. The \term{head} interval $I_0$ requires only $\floor h$ and the total reserve $\sum_v b_v$.

\subsection{Schur alternant grid, dyadic polarization, and terminal bounds}\label{sec:grid}
Take $G$ to be a product of Schur functions, possibly composed with a common inner Schur function $s_\beta$; then $n!G$ has integral power-sum coefficients and $\chi_G(1)\le n!$ by induction from Young or wreath-product subgroups. For $q\le 2^{-400}$, we use the \term{centred expansion} of~\eqref{eq:con} with $A=\{2,\ldots,n\}$, expanding $\exp(\mathcal E)$ from~\eqref{eq:edges} with distinguished head
\[
 h = M\Trunc\!\left(e^{C(w)}\prod_{i=1}^r V_i(z_i(w))\right) = M\Trunc(Z).
\]
Index the coupled operators in~\eqref{eq:edges} by $t=(j,B)$ ($2\le j\le n$, $|B|\ge 2$). A multi-index $b=(b_t)$ of weight $s=\sum jb_t\le n$ carries the prefactor $Mw^s\prod_t a_{jB}^{b_t}/b_t!$ and the factor-$i$ derivative $\prod_{t:i\in B}\Delta_{ij}^{b_t}$, followed by translation to $z_i(w)$, multiplication by $e^{C(w)}$, and $\Trunc$.

We now construct the initial edges of the graph. Choose the least prime $p\in(4n,8n)$ and the least power of two $Q>n$. By an \term{alphabet} $X$ we mean a set of $L$ distinct $p$th roots of unity listed in increasing order of exponent, with $\ell(\lambda)\le L\le n$. Define the \term{alternant}, the \term{kernel}, and the power sums of $X$ by
\[
 D_\lambda(X)=\det(x_j^{\lambda_i+L-i})_{i,j=1}^L,
 \qquad
 K_\lambda(X)=p^{-L}D_\lambda(X^{-1})D_0(X),
 \qquad
 P_j(X)=\sum_{x\in X} x^j.
\]
For every homogeneous symmetric function $F$ of degree $n$,
\begin{equation}\label{eq:grid}
 [s_\lambda]F = \sum_{|X|=L} K_\lambda(X)\,F(X).
\end{equation}
To check~\eqref{eq:grid} on $F=s_\mu$, note that the alternant formula turns $D_0 s_\mu$ into $D_\mu$ (zero if $\ell(\mu)>L$). Cauchy--Binet then evaluates the sum of products of determinants as $\det(p^{-1}\sum_{x^p=1}x^{\mu_j-\lambda_i+i-j})=\delta_{\lambda\mu}$, because every exponent lies in $(-p,p)$. More generally, Cauchy--Binet gives, for any single-letter weight function $u$,
\begin{equation}\label{eq:cb}
 \sum_{|X|=L} K_\lambda(X)\prod_{x\in X} u(x)
 = \det\!\left(p^{-1}\sum_{x^p=1} x^{i-j-\lambda_i} u(x)\right)_{i,j=1}^L.
\end{equation}
Multiplying $u(x)$ by a formal marker on required roots and by $0$ on forbidden roots lets us sum in polynomial time over all alphabets $X$ whose $p$ membership bits match any given prefix.

We assign one independent alphabet $X_i$ to each fixed factor $i<r$, put $P_j^{(i)}=P_j(X_i)$ and $\Pi_j=\prod_{i<r}P_j^{(i)}$, and place on the initial edges the values
\[
 \prod_{i<r} K_{\lambda_i}(X_i)\cdot G(\Pi_1,\ldots,\Pi_n).
\]
By~\eqref{eq:grid} and Frobenius's formula, their sum is $\pairing(F)$. Because $G$ is Schur-integral and $\Pi_j$ is the $j$th power sum of the product alphabet $\{x^{(1)}\cdots x^{(r-1)}\}$, every initial value is an algebraic integer divided by a power of $p$. Under grid summation against $K_{\lambda_i}$, each factor $V_i$ ($i<r$) may be replaced through weight $n$ by
\begin{equation}\label{eq:ex}
 \frac{P_1^n}{n!a_i}\exp\!\left(\sum_{j\ge 2} x_j\left(\frac{n}{B_i}\right)^{j-1}\frac{P_j}{P_1^j}\right),
\end{equation}
because the kernel average of $P_1^{n-s}\prod P_j^{b_j}$ is $\chi^{\lambda_i}(b,1^{n-s})$. At a fixed grid point, each $\Delta_{ij}$ on a factor $i<r$ acts as a scalar $d_{ij}=(n/B_i)^{j-1}P_j^{(i)}/(P_1^{(i)})^j - m_{ij}$. Undoing the centring at this grid point translates $x_{rj}$ by $w^j\tau_j\prod_{i<r}(d_{ij}+m_{ij})$. Including $M$ and the prefactors in~\eqref{eq:ex} gives $\Pi_1^n G(1,w^2 \Pi_2/\Pi_1^2,\ldots,w^n \Pi_n/\Pi_1^n)$, whose degree in $w$ is at most $n$, so $\Trunc$ recovers $G(\Pi_1,\ldots,\Pi_n)$ identically. No $P_1$ vanishes, because fewer than $p$ distinct $p$th roots of unity cannot sum to zero (and $P_1(X_i)$ has norm at most $n^{8n}$ in $\Q(\zeta_p)$, prime to $p$); equivalently, multiplying through by $(P_1^{(i)})^n$ from~\eqref{eq:ex} cancels all negative powers of $P_1$ through truncation weight $n$ before evaluation.

\smallskip\noindent\emph{Dyadic polarization, splitting, and joining.}
The number of distinct derivatives in a single term can grow with $n$. We express their product as an average of powers of directional derivatives, using only two auxiliary variables per factor. For each factor $i$ and multi-index $b$, put $l_i=\sum_{t:i\in B}b_t$ and $s_i=\sum_{t:i\in B}jb_t$. Assign an independent $Q$th root of unity $Y_{it}$ to each incident index with $b_t>0$, writing $h_b$ for the total number of chosen roots. By root orthogonality modulo $Q>n$, for any operators $D_{it}$ (here $D_{it}=\Delta_{ij}$, and $D_{it}=\dd_{ij}$ in Section~\ref{sec:reading}), the factor-$i$ derivative equals the average over the $Y_{it}$ of
\begin{equation}\label{eq:polar}
 \left(\prod_{t:i\in B,\,b_t>0} b_t! Y_{it}^{-b_t}\right)
 [v^{l_i}z^{s_i}]\exp\!\left(v\sum_{t:i\in B,\,b_t>0} z^j Y_{it} D_{it}\right).
\end{equation}
This formula is useful because an exponential of a linear combination of the $D_{it}$ acts by a simple translation multiplied by a scalar exponential.

We build the directed acyclic graph from initial grid values to polarized terminals in two phases, keeping polynomial degree at every vertex:
\begin{enumerate}
\item \emph{Splitting a grid value:} We first split off indices $t=(j,B)$ with $r\notin B$ one at a time by expanding their scalar exponentials. For indices with $r\in B$, put $L_t=w^j a_{jB}\prod_{i<r,\,i\in B}d_{ij}$. After processing an initial segment $U$ with processed count $l$ and weight $s'$, we carry
\[
 \left(\prod_{t\in U,\,b_t>0} Q^{-1}(L_t/Y_{rt})^{b_t}\right)
 [v^l z^{s'}]\exp\!\left(v\sum_{t\in U,\,b_t>0} z^j Y_{rt}\Delta_{rj} + \sum_{t\notin U} L_t \Delta_{rj}\right),
\]
splitting at the next index $t$ by its multiplicity $b_t$ and root $Y_{rt}$ (omitting the direction and $Q^{-1}$ when $b_t=0$, and truncating at remaining weight $n$). Since the $v$-degree is at most $n<Q$, summing over $Y_{rt}$ isolates $b_t$ copies and restores $L_t^{b_t}\Delta_{rj}^{b_t}/b_t!$, and summing over $b_t$ restores $\exp(L_t\Delta_{rj})$. Next, for each factor $i<r$, we polarize the fixed scalar product $\prod d_{ij}^{b_t}$ one nonzero entry at a time in the same way.
\item \emph{Joining the grid values:} For each fixed multi-index $b$ and root tuple $Y$, we sum over the alphabets $X_i$ by forgetting their $p$ membership bits in reverse order. After~\eqref{eq:polar}, every monomial in~\eqref{eq:ex} uses quotients $P_j/P_1^j$ of total weight $u\le n$. Marking $u$ and restoring $P_1^{n-u}$ via $(n-u)![y^{n-u}]\exp(yP_1)$ turns the $X_i$-dependence into a product of single-letter weights $\prod_{x\in X_i}\exp(\sum_j c_j x^j)$, so~\eqref{eq:cb} evaluates every partial sum over prefix bits in polynomial time.
\end{enumerate}

The terminals are precisely~\eqref{eq:polar} applied to the $V_i$. They lie in $\Q(\zeta_Q)$ with denominators prime to $p$ after cancelling $M$ against $\prod a_i$, since all remaining denominators divide products of $n!$, powers of $2$, integers at most $n$, and $Q$. To obtain rational edge values for Lemma~\ref{lem:carries}, we apply to every edge the $\Q$-linear projection onto the coordinate of $1$ in the product power basis of $\Q(\zeta_p,\zeta_Q)$. On $\Q(\zeta_p)$ this projection is $p^{-1}\sum_{a=1}^{p-1}(1-\zeta_p^a)\sigma_a$, and on $\Q(\zeta_Q)$ it is simply the normalized trace (since $\Phi_Q(x)=x^{Q/2}+1$). It preserves all sums, fixes $h\in\Q$, costs at most twice the maximum conjugate modulus, keeps denominators dividing powers of $p$ on initial edges, and keeps denominators prime to $p$ on terminal edges.

\smallskip\noindent\emph{Terminal bound, reserves, and polynomial bit cost.}
For every projected nonhead terminal $X_{b,Y}$ of weight $s\ge 2$, we claim that
\begin{equation}\label{eq:cap}
 |X_{b,Y}| \le h\,2^{-14s}\,Q^{-h_b}.
\end{equation}
Here we use the arbitrary-direction estimate~\eqref{eq:oneTerm}. In~\eqref{eq:polar}, taking $|z|=1/8$ gives a direction $\sum_{b_t>0}(8^{-j}Y_{it})\,\Delta_{ij}$ of $\ell^1$-norm at most $\sum_{j\ge 2}32\cdot 8^{-j}=4/7<1$, while $\prod b_t!\le l_i!$. Cauchy's inequality in $z$ therefore costs at most $8^{s_i}$, uniformly over all Galois conjugates. Put $t_0=\sum b_t\le s/2$. Counting orderings of a list costs $t_0!/\prod b_t!\le 64^s$. Applying~\eqref{eq:oneTerm} with $t=t_0$, $L=0$, and $h\ge MZ(1)/2$ gives
\[
 \frac{Q^{h_b}|X_{b,Y}|}{h} \le 2^{80s}\,q^{s-t_0} \le 2^{80s}\,2^{-200s} \le 2^{-14s},
\]
proving~\eqref{eq:cap}.

We now choose reserves $b_v$ small enough to fit inside $h$ and structured enough to sum in polynomial time. Fix a common polynomial reserve $R_0$ exceeding twice the maximum vertex degree (to be enlarged in Section~\ref{sec:reading}). Assign $b_v=R_0$ at every internal vertex and $b_v=R_0+\ceil{h\,2^{-14s}Q^{-h_b}}$ at every nonhead terminal; by~\eqref{eq:cap}, these reserves cover all carries and negative floors. Order nonhead terminals by weight $s$, then multi-index $b$ lexicographically, then root tuple $Y$. Counting multi-indices with given $(s,h_b)$ by dynamic programming computes all reserve prefix sums in polynomial time. There are at most $64^s$ multi-indices of weight $s$, each with $O(\sqrt{s})$ nonzero entries.

We index internal vertices by padded arrays of a common size storing the stage, at most two $p$-bit alphabet prefixes, and sorted lists of nonzero operator indices with multiplicities and root exponents. Invalid arrays contribute $0$ and receive the same reserve $R_0$, so their reserves sum directly without counting valid arrays. With at most two alphabets there are at most $2^{16n}n^{O(\sqrt{n})}$ arrays in total, so all polynomial reserves and rounding errors sum to at most $2^{17n}$ for large $n$. Because $h\ge MZ(1)/2\ge 2^{300n}$ for large $n$ and the $Q^{-h_b}$ factors cancel when summing over root tuples, we obtain
\[
 \sum_v b_v \le h\sum_{s\ge 2} 64^s 2^{-14s} + 2^{17n} < \frac{h}{4}.
\]

\smallskip\noindent\emph{Cost of an edge evaluation.}
Every local edge evaluation works over a truncated multivariate polynomial ring $\mathcal R$ in $O(1)$ formal markers (each truncated at degree at most $n$) over $\Q(\zeta_p,\zeta_Q)$ (of degree $O(n^2)$ over $\Q$). Newton's recurrence and truncated logarithms and exponentials divide only by integers in $\{1,\ldots,n\}$, while the Cauchy--Binet determinants~\eqref{eq:cb} and Jacobi--Trudi determinants are evaluated over $\mathcal R$ (which has zero divisors) by a division-free determinant algorithm such as Berkowitz's algorithm, using $O(L^4)$ ring additions and multiplications and no inversions. For bit complexity, clear input denominators by a common multiple of polynomial bit length. In each recurrence the degree in the inputs is at most $n$, and in Berkowitz at most the matrix size. At each of the constantly many successive stages we therefore need only polynomial powers of this multiple and $n!$. Coefficient sizes also have polynomial bit length, by the product bound on the sum of absolute coefficients (cyclotomic reduction costs a polynomial factor per multiplication). The fixed-point iterations restart from rounded dyadics. Thus all edge evaluations have polynomial bit cost and membership in~\eqref{eq:intervals} is decided in deterministic polynomial time. 

Padding each nonhead interval $I_v$ to length $2b_v$ gives a disjoint union with $I_0$ of total length at most $5h/4$, of which at least $h/2$ positions belong to $I_0$. Sampling a uniform position in that padded union by binary search on reserve prefix sums and rejecting outside the original intervals gives an exact uniform sampler in expected polynomial time.

\begin{remark}
The same expansion yields deterministic polynomial-time approximation. Already the computable head $h$ approximates $\pairing(F)$ within relative error $O(q)$ by Lemma~\ref{lem:anal}---giving a constant-factor approximation throughout~\eqref{eq:test-k}--\eqref{eq:test-p} and relative error $o(1)$ on almost all Kronecker and growing-degree plethysm triples, in contrast with the general $\mathsf{NP}$-hardness of positivity~\cite{fi,imw}. Retaining also all terms of weight $s\le D$ before polarization sharpens this rate, as in~\cite{pos}: by~\eqref{eq:cap} and the $64^s$ bound on multi-indices, the omitted sum has absolute value at most $h\sum_{s>D}2^{-8s}$, so since $\pairing(F)\ge h/2$ the relative error is $O(2^{-8D})$. Compute the derivatives by translating each $V_i$ by formal increments of weights $j$, retaining monomials through weight $D$ and expanding the centred derivatives by the binomial theorem. The monomials and operator lists with multiplicities are partitions with boundedly many colours, hence number $\exp(O(\sqrt D))$. Thus $D=\ceil{\log^2 n}$ gives relative error $\exp(-\Omega(\log^2 n))$ in polynomial bit time.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:headline}(1)--(2)}\label{sec:proof-headline}
To state our density bounds cleanly, we first record the classical Hardy--Ramanujan asymptotics~\cite{hr}. Put $a=\pi/\sqrt{6}$ and $s_j=\sqrt{j}/a$. Then
\begin{equation}\label{eq:part}
 p(j) \sim \frac{e^{2a\sqrt{j}}}{4\sqrt{3}\,j},
 \qquad
 \frac{p(j-v)}{p(j)} \le C e^{-v/s_j} \quad (0\le v\le j),
\end{equation}
with $p(j-v)/p(j)=(1+o(1))e^{-v/s_j}$ uniformly for $0\le v\le \sqrt{j}\log^2 j$. The global upper bound follows from concavity of $\sqrt{\cdot}$ on $v\le j/2$ and strict concavity beyond.

We now embed the interval set~\eqref{eq:intervals} directly into standard Young tableaux of the target shape, proving parts~(1) and~(2) of Theorem~\ref{thm:headline}.

\begin{proof}[Proof of Theorem~\ref{thm:headline}(1)--(2)]
Returning to the degree notation of Section~\ref{sec:intro} (so the total degree is $N=n$ for Kronecker and $N=nd$ for plethysm), apply Lemma~\ref{lem:scale} with $r=3$, $G=s_\theta$ for Kronecker, or $r=2$, $G=s_\theta[s_\beta]$ for plethysm. In either case $q$ is bounded by an absolute constant times $H_\lambda H_\mu H_\theta/n^2$ or $H_\Lambda H_\beta H_\theta^{1/d}/N$. For the analytic bound alone, $c=2^{-541}$ suffices. Indeed, rounding the scales gives $B_i<2^{47}H_{\lambda_i}$ for a Schur factor and $B_r<2^{58}H_\beta H_\theta^{1/d}$ for plethysm, so either test forces $q\le 2^{-400}$. Decrease $c$ further to exclude the finite small-degree cutoff in the counting construction. Lemma~\ref{lem:anal} proves strict positivity, and~\eqref{eq:intervals} supplies a uniform $\PP$ counting rule.

We next identify these positions with standard Young tableaux of a single shape $\Lambda$ (taking $\Lambda=\lambda$ in the Kronecker case, so $|\Lambda|=N$). Order $\T(\Lambda)$ by deleting the largest entry first, with higher corners preceding lower ones; we call this the \term{deletion order}. Equivalently, it lists $\T(\Lambda)$ in decreasing lexicographic order of the Jucys--Murphy content vector $(c_T(N),c_T(N-1),\ldots,c_T(1))$. Write $R(T)\in\{0,\ldots,f^\Lambda-1\}$ for the \term{deletion rank} of $T$. Because deleting a corner to leave $\eta$ accounts for $f^\eta$ tableaux, the hook-length formula computes and inverts $R$ in polynomial time. Placing $I_0$ first and the padded intervals $[0,2b_v)$ next in index order, we accept precisely those tableaux $T\in\T(\Lambda)$ whose rank $R(T)$ lands in an accepted position of~\eqref{eq:intervals}. Whenever $5h/4\le f^\Lambda$, the resulting witness set $\mathcal W\subseteq\T(\Lambda)$ satisfies $|\mathcal W|=\pairing(s_\theta)$ and the two-sided sandwich
\begin{equation}\label{eq:sandwich}
 \{T\in\T(\Lambda) : R(T) < 2h/3\}
 \ \subseteq\ \mathcal W \ \subseteq\
 \{T\in\T(\Lambda) : R(T) < 5h/4\}.
\end{equation}
Between $2h/3$ and $5h/4$, the accepted set $\mathcal W$ is necessarily ragged rather than an exact initial segment $\{T\in\T(\Lambda) : R(T) < \pairing(s_\theta)\}$. Indeed, membership in an exact initial segment of a polynomial-time rankable order would compute the exact multiplicity in polynomial time by binary search on $R$ (and decide positivity in a single query), which is impossible in general unless $\mathsf{P}=\mathsf{NP}$~\cite{fi,imw}.

We verify $5h/4\le f^\Lambda$ in both problems. For plethysm ($N=nd$),
\[
 \frac{M}{f^\Lambda} = \frac{f^\theta}{n!}\left(\frac{f^\beta}{d!}\right)^n \le (n!)^{-1/2}(d!)^{-n/2} \le 2^{-N/4},
\]
and since $h/M\le 2e^{256Nq}$ with $q\le 2^{-400}$, we have $5h/4\ll f^\Lambda$. For Kronecker ($N=n$), let $\pi\in S_n$ move $s$ letters in $t>0$ nontrivial cycles. In the corrected factor $V_1$ for $\lambda$, equation~\eqref{eq:cumulant} and the exponential series bound the derivative of $V_1$ at $0$ by
\[
 16^{-s}\,t!\,[x^t]\exp\!\left(\sum_{k\ge 1} n^{1-k}x^k\right) \le 16^{-s}\,2^t e^{2t/3} \le 1,
\]
using $x=t/2\le n/4$. Undoing the rescaling yields $|\chi^\lambda(\pi)|/f^\lambda\le (2^{47}H_\lambda/n)^{s-t}$. Because $H_\mu,H_\theta\ge\sqrt{n}$, condition~\eqref{eq:test-k} forces $H_\lambda\le cn$, making this character ratio at most $1/8$ for every $\pi\ne 1$. By branching and Cauchy--Schwarz, $(f^\xi)^2\le \sqrt{2n}(n-1)!$ for every $\xi\vdash n$, because $a$ corners require at least $\binom{a+1}{2}$ boxes. The identity permutation therefore contributes at most $\sqrt{2/n}$ to $g(\lambda,\mu,\theta)/f^\lambda$, while nonidentity classes contribute at most $1/8$ by character orthogonality and Cauchy--Schwarz. Thus $g(\lambda,\mu,\theta)<f^\lambda/4$, and since $I_0$ alone contributes at least $2h/3\le g$, we again have $5h/4<f^\lambda$.

For Kronecker pairs $(P,Q)\in\T(\lambda)\times\T(\mu)$, the product deletion order embeds the same ranks into $f^\lambda f^\mu\ge f^\lambda$ positions. For plethysm with any fixed upper bound on $d$, Lemma~\ref{lem:anal} applied to $G=s_\beta^n$ gives $|\LR_\beta(\Lambda)|=[s_\Lambda]s_\beta^n = f^\Lambda(f^\beta/d!)^n\exp(O(Nq))$, leaving room by a factor $f^\theta/n!\le(n!)^{-1/2}$ for all $5h/4$ positions. Moreover, ordering $\LR_\beta(\Lambda)$ recursively by the last skew step ranks and unranks chains in polynomial time, because each branch size $[s_\eta]s_\beta^j$ depends only on $p_1,\ldots,p_d$ and is evaluated by Newton's identities and Jacobi--Trudi determinants.

Finally, we check the density assertions. For a uniform partition $\xi\vdash m$, deleting a largest part (after conjugation if necessary) gives $\Pr(H_\xi>u)\le 2\sum_{v>u/2}p(m-v)/p(m)$. If~\eqref{eq:test-k} fails, then some diagram has a hook above $c^{1/3}n^{2/3}$, so~\eqref{eq:part} gives an excluded fraction of $\exp(-\Omega(n^{1/6}))$. For part~(2), we have $H_\beta H_\theta^{1/d}\le dN^{1/d}$. Because $\log(dN^{1/d})$ decreases up to $d=\log N$ and increases thereafter, its maximum on any interval $[3,D]$ occurs at an endpoint. By~\eqref{eq:part}, almost every $\Lambda\vdash N$ satisfies $H_\Lambda\le 10\sqrt{N}\log N$ (with failure probability $O(N^{-5})$). On $[3,b\sqrt{N}/\log N]$ with $b=c/20$, the maximum of $dN^{1/d}$ is at most $\max(3N^{1/3},(1+o(1))b\sqrt{N}/\log N)$, which gives~\eqref{eq:test-p} simultaneously for all divisors $d$ in that range. For fixed $\eta>0$, put $\delta=\min(\eta,1/6)$. The same endpoint bound gives $dN^{1/d}\le 4N^{1/2-\delta}$ on $[3,N^{1/2-\eta}]$ for large $N$. Taking $H_\Lambda\le(c/4)N^{1/2+\delta}$ now gives the claimed $\exp(-\Omega(N^\delta))$ exceptional fraction by~\eqref{eq:part}.
\end{proof}

\section{Deletion-commuting readings, crystals, and Schur comparisons}\label{sec:reading}

Returning to the degree notation of Section~\ref{sec:intro} ($n$ for outer degree), with $m_0$ denoting the ambient total degree, we replace the nonlinear fixed-point centres of Section~\ref{sec:polydisks} by a linear uncentred expansion so that every linear Schur identity induces a one-hop local bijection on witness positions (Lemma~\ref{lem:switch}). Section~\ref{sec:corner} passes the final input step through the alternant grid by group carries; together they prove Theorem~\ref{thm:branch}(2) in Section~\ref{sec:proof-branch}, after which Sections~\ref{sec:crystals}--\ref{sec:blocks} deduce the crystal, skew-diagram, block-reading, and Schur-inequality lifts.

\subsection{The linear expansion and the edge-by-edge switch}
Because the fixed-point centres $m_{ij}$ of Section~\ref{sec:polydisks} depend nonlinearly on $G$, we introduce the \term{linear expansion} of~\eqref{eq:con} at a slight loss in the exponent ($q\le m^{-\sigma}$ for a fixed rational $0<\sigma<1$). Fix our parameters in the hierarchy $1/m_0 \ll 1/J \ll \sigma < \eps < 1/6$: first the rational $0<\eps<1/6$ (and bounded $d\ge 2$ for chains), next $\sigma=\eps/4$, then a fixed integer $J\ge\max(d,\ceil{100/\sigma}+10)$, and finally an ambient total degree $m_0$ sufficiently large (with $m_0=n$ for pairs and $m_0=nd$ for chains, setting $d=1$ in size conventions for pairs). Put
\[
 u = \ceil{n^{1-\eps/8}},
 \qquad
 k = \max\{j\le u : (j+1)^j \le n+1\},
 \qquad
 K = dk.
\]
For Theorem~\ref{thm:branch}(2), we start with the projection reading of Section~\ref{sec:spectral} on the first $k$ steps, which runs in polynomial time in $n$ because $(k+1)^k\le n+1$. We then bridge from length $k$ to length $u$, and thereafter read one step at a time.

Choose the prime $p\in(4m_0,8m_0)$ and power of two $Q>m_0$ once at the ambient degree $m_0$, and keep the common alphabet size $L=\ceil{m_0^{1-\eps/2}}$ throughout. At a current length $t\ge u$ (with $m=dt$), call an input-source tuple \term{eligible} if the input diagrams have at most $L$ rows, $q\le m^{-\sigma}$ under the scales of Lemma~\ref{lem:scale}, and $m$ exceeds the finite threshold.

\smallskip\noindent\emph{Fixed full degree.}
For the fixed-degree applications in Theorem~\ref{thm:blocks} and Theorem~\ref{thm:skew}(2) below---where $m=m_0$, the inner degree $d$ may grow, and Section~\ref{sec:corner} is not used---we drop the requirement $J\ge d$, set $J=\ceil{100/\sigma}+10$ and $K=0$, and use the dense $p$-bit prefix encoding of Section~\ref{sec:integers} with any $\ell(\lambda_i)\le L\le m_0$ (since $h\ge m_0^{\Omega(m_0)}\gg 2^{17m_0}$).

In~\eqref{eq:con} (in degree $m$ with $A=\{2,\ldots,m\}$), we keep the uncentred short-cycle operator on $2\le j\le J$ inside the head,
\[
 h = M\operatorname{Trunc}_m\left.\exp\!\left(\sum_{2\le j\le J} w^j\tau_j\prod_{i=1}^r\dd_{ij}\right)\prod_{i=1}^r V_i(x_i)\right|_{x=0},
\]
and expand only the long cycle lengths $j>J$ (with ordinary derivatives $\dd_{ij}$ on all $r$ factors). Because $a_r$ cancels against $M$, every edge---including $h$---is linear in $G$. To make the graph independent of the scale bounds $B_i$, write $\Pi_j=\prod_{i<r}P_j^{(i)}$ at a grid point (suppressing kernels), and split off for a separate sequence of grid joins into the head all monomials of $G$ of total weight at most $K$ in the long variables $p_j$ ($j>J$). This small part uses boundedly many short variables and at most $\sum_{v\le K}p(v)$ long monomials (polynomially many in $n$), so we evaluate its joins via~\eqref{eq:cb} using truncation lengths $b_j+1$ with product at most $2^K$. On the remaining part $G_>$, after splitting an initial set $U$ of long lengths $j>J$, the edge value before grid summation is
\begin{equation}\label{eq:lineargrid}
 \left(\prod_{j\in U:\,b_j>0}\frac{1}{Q}\left(\frac{\Pi_j}{jY_j}\right)^{b_j}\right)
 [v^{\sum_U b_j}z^{\sum_U jb_j}] G_>(\widetilde\Pi),
 \qquad
 \widetilde\Pi_j = \begin{cases}
  \Pi_j & j\notin U,\\
  jvz^j Y_j & j\in U,\ b_j>0,\\
  0 & j\in U,\ b_j=0.
 \end{cases}
\end{equation}
Once $U$ contains all long lengths, we polarize the scalar powers in each alphabet $X_i$ ($i<r$) using~\eqref{eq:polar} with $D_{it}=\dd_{ij}$ and $d_{ij}=P_j^{(i)}$. Because the two formal extractions fix both the count and total weight of long derivatives, all normalization powers of $m,B_i,P_1^{(i)}$ cancel identically against~\eqref{eq:ex}, so every edge prior to joins is a scale-independent polynomial in the alphabets. During joins, we expand the bounded-order short-cycle operator over $2\le j\le J$ using $J-1$ weighted markers of total weight at most $m$; the resulting truncated marker ring $\mathcal R$ has dimension $O(m_0^{O(J)})$ over $\Q(\zeta_p,\zeta_Q)$ (polynomial in $m_0$ for fixed $J$, i.e., for fixed $\eps$ and $d$ in Theorem~\ref{thm:branch}(2), and for fixed $\sigma$ alone at fixed full degree) and is evaluated by Berkowitz's division-free determinant algorithm as in Section~\ref{sec:integers}.

Every projected nonhead terminal $X_{b,Y}$ of weight $s$ has $t_0=\sum_{j>J}b_j\le s/(J+1)$. Applying~\eqref{eq:oneTerm} to all short lists over $A=\{2,\ldots,J\}$ with these $t_0$ long derivatives as outside ordinary derivatives (and the same $|z|=1/8$ polarization bound as in Section~\ref{sec:integers}) gives
\[
 \frac{Q^{h_b}|X_{b,Y}|}{h} \le 2^{80s}\,m^{t_0}q^{s-t_0} \le 2^{80s}\,m^{-\sigma s/2} \le 2^{-14s}
\]
by the choice of $J$ and $q\le m^{-\sigma}$. Absorbing the weight-$\le K$ monomials alters the head by less than $h/100$, so~\eqref{eq:cap} holds with $2^{-13s}$ in place of $2^{-14s}$. In applying~\eqref{eq:oneTerm} the $v,z$ extractions fix the weight in each factor, so replacing $V_i$ by $e^{K_i}$ before estimation is exact through the required weight. We use one common padded graph (retaining zero edges) up to degree $m_0$ at every length, specifying each alphabet by an increasing list of $L$ exponents and each prefix by the chosen exponents and a cutoff (the sparse encoding of a membership-bit prefix). Even a fixed number of copies of these arrays gives only $m_0^{O(L+\sqrt{m_0})}=\exp(o(m))$ indices for variable $t\ge u$. Assign each index a common polynomial reserve $R_0$, enlarged as needed below. We write $\Sc_A(F)$ for the resulting integer-position set~\eqref{eq:intervals} of cardinality $\pairing_A(F)$, with $G=F$ or $G=F[s_\beta]$.

\begin{lemma}[Linear edge-by-edge switch]\label{lem:switch}
Fix the ambient input diagrams $A$ and common grid and cutoff parameters. For a polynomial-size identity $\sum_i F_i = \sum_j F^\prime_j$ among nonzero eligible sources, assume the common graph has polynomial-time edge evaluations and the boundary denominators, head lower bound and terminal bounds just established. Then there is a deterministic polynomial-time bijection, invertible in polynomial time,
\[
 \bigsqcup_i \Sc_A(F_i) \ \longleftrightarrow\ \bigsqcup_j \Sc_A(F'_j).
\]
In particular, whenever the terms are eligible and $|\gamma|=j<t$,
\begin{equation}\label{eq:branching}
 \Sc_A(s_\gamma p_1^{t-j}) \ \longleftrightarrow\ \bigsqcup_{\delta\gtrdot\gamma} \Sc_A(s_\delta p_1^{t-j-1}).
\end{equation}
\end{lemma}
\begin{proof}
Every edge value $x_i$ on the left and $x'_j$ on the right is linear in the source before rounding. Thus $\sum_i x_i = \sum_j x'_j$ on every directed edge $e$ of the common graph, and the pooled head values agree ($\sum_i h_i = \sum_j h'_j$). On each directed edge $e$, define the \term{carry flow}
\[
 d_e = \sum_i \omega_p(x_i) - \sum_j \omega_p(x'_j).
\]
Because $\sum_i (x_i-\omega_p(x_i)) - \sum_j (x'_j-\omega_p(x'_j)) = -d_e$ lies in $\Z[1/p]$ while $d_e$ has denominator prime to $p$, each $d_e$ is an integer bounded in magnitude by the combined list length. Moreover, $d_e=0$ on initial edges. Send $d_e$ units along $e$, reversing orientation if $d_e<0$. At every internal vertex $v$, the divergence (outgoing minus incoming flow) equals $\sum_i c_v(F_i) - \sum_j c_v(F'_j)$. At every terminal (viewing terminals as sinks), it equals $\sum_i\floor{X_v(F_i)} - \sum_j\floor{X_v(F'_j)}$.

We now pool the lists on each side at every index in list order. At each nonhead index $v$, equalize the two pooled reserves to their maximum by transferring the difference from the smaller side's pooled head (placed in index order at the end of the original head). Since each side's total reserve is at most $h/4$ for the common pooled head $h$, at least $h/2$ positions remain in both heads, and the transfer is reversible by prefix sums. Indeed the pooled maximum is constant on each terminal class $(s,h_b)$, so the same dynamic program sums it over any prefix. Now the difference in pool sizes at every index---including the head---equals the divergence of the flow.

Enlarge the common polynomial reserve $R_0$ to exceed the maximum vertex degree times the combined list length plus two. Every index then holds enough positions on the left for its outgoing flow and on the right for its incoming flow. At each index, match outgoing units on the left directly to incoming units across incident edges in fixed edge order, and match the remaining positions in order at the same index. Every position crosses at most one edge, and computing its image or preimage inspects only the polynomial list of local lengths at its two endpoints together with reserve prefix sums. Applying this to Pieri's identity $s_\gamma p_1 = \sum_{\delta\gtrdot\gamma} s_\delta$ yields~\eqref{eq:branching}.
\end{proof}

For instance, compare $3=\frac32+\frac32$ with the two splits $1=\frac34+\frac14$ and $2=\frac34+\frac54$ for odd $p$. The flows are $d_1=\frac12-\frac34-\frac34=-1$ and $d_2=\frac12-\frac14-\frac14=0$. One position moves backwards from the first floor term to the split, paying for the extra carry on the right.

\subsection{Passing a corner through an alternant and group carries}\label{sec:corner}
To make deletion of the last input step commute with the reading, we also need a reversible bijection across the restriction~\eqref{eq:actual}:
\begin{equation}\label{eq:up}
 \bigsqcup_{B,e} \Sc_B(s_\gamma) \ \longleftrightarrow\ \Sc_A(s_\gamma p_1)
 \qquad (|\gamma|=t-1),
\end{equation}
where $(B,e)$ runs over the smaller input endpoints and final steps of~\eqref{eq:actual}. Here the extra factor on the right is $P_1(X_1)P_1(X_2)$ for pairs and $s_\beta(X)$ for chains, involving only short power sums of bounded degree $d$.

For a single alphabet $X$ of size $L$, write $D_\lambda(X^{-1})=\det(x_j^{-a_i})$ with $a_i=\lambda_i+L-i$. Expand the extra symmetric polynomial $B(X)=\sum_z b_z X^z$ into its polynomially many monomials of bounded degree. By symmetry in the variables of $X$,
\begin{equation}\label{eq:lower}
 B(X)\det(x_j^{-a_i}) = \sum_z b_z \det(x_j^{-a_i+z_i}).
\end{equation}
Terms with repeated exponents vanish. Sort $a-z$ in decreasing order with the sorting sign. If all resulting exponents are nonnegative, we obtain an ordinary kernel $K_\eta(X)$ for a smaller partition $\eta$, whose total signed coefficient across all $z$ equals $[s_\lambda]s_\eta B$ (as seen by multiplying by $D_0(X)s_\eta(X)$ and summing via~\eqref{eq:grid}).

If the smallest exponent is negative, say $-a<0$, expand along that last row. For a fixed set $W$ of $L-1$ remaining letters, the terms with removed letter $x$ have, up to a factor independent of $x$, the form
\begin{equation}\label{eq:zero}
 x^a \prod_{w\in W}(w-x)\,F(W\cup\{x\}),
\end{equation}
where $F$ is the edge polynomial before the joins, of degree at most $m_0$ in $x$. Including $x\in W$ adds only zero terms. Since $0<a$ and $a+(L-1)+m_0 < 3m_0 < p$, every exponent of $x$ lies strictly between $0$ and $p$, so summing~\eqref{eq:zero} over $x^p=1$ gives zero (Figure~\ref{fig:corner}). For two alphabets, we apply~\eqref{eq:lower} to the product; if a negative exponent occurs, we expand in the first offending alphabet only. Thus the two sides of~\eqref{eq:up} cancel in small polynomial-size groups at every stage, including equality of the total heads.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tab,x=5mm,y=-5mm]
\foreach \x/\y in {0/0,1/0,2/0,0/1,1/1}{\graybox{\x}{\y}{}}
\node at (1.5,3) {$(3,2)$};
\node at (6,1) {$(5,3,0)$};
\foreach \y/\a/\b/\c/\shp in {-1/4/3/0/{(2,2)},1/5/2/0/{(3,1)}}{
  \draw[->,ink,line width=.6pt] (8.2,1)--(10,\y);
  \node at (12.3,\y){$(\a,\b,\c)$};
  \node at (17.2,\y){$\shp$};}
\draw[->,crimson,line width=.65pt] (8.2,1)--(10,3);
\node at (12.3,3){$(5,3,\textcolor{crimson}{\boldsymbol{-1}})$};
\node[text=crimson] at (17.2,3){$\boldsymbol{0}$};
\draw[->,ink,line width=.6pt] (14.6,-1)--(15.8,-1);
\draw[->,ink,line width=.6pt] (14.6,1)--(15.8,1);
\draw[->,crimson,line width=.75pt] (14.6,3)--(15.8,3);
\end{tikzpicture}
\caption{Multiplying the $3$-variable alternant of $(3,2)$ by $p_1$ lowers one exponent $a_i=\lambda_i+3-i$. The two nonnegative triples delete the two corners of $(3,2)$; the triple $(5,3,-1)$ produces a sum of positive powers of $p$th roots of unity and vanishes by~\eqref{eq:zero}.}
\label{fig:corner}
\end{figure}

\smallskip\noindent\emph{Group carries.}
To convert these group cancellations into an integer bijection for~\eqref{eq:up}, we proceed in three steps.

\emph{(1) Group pieces during splits and joins.} Give external sign $+$ to the left graph and $-$ to the right graph, and pool corresponding terminals (whose signed sum vanishes). During splits, label each cancellation group $g$ by its full monomial and minor data. During joins, forget membership bits in the same order in the grid and in $g$, retaining the smaller kernel and prefix of $X$ for ordinary terms, and the monomial/minor data plus prefix of $W$ for~\eqref{eq:zero}. Each edge has polynomially many pieces $x_g$, and each group meets polynomially many edges. We compute the pieces by~\eqref{eq:cb}.

For~\eqref{eq:zero}, number the roots from $0$ to $p-1$ and fix the first $j$ membership bits. If the prefixes of $X$ and $W$ differ, their difference identifies the removed root $x$. Apply~\eqref{eq:cb} to the $(L-1)$-letter alphabet $W$ with the prescribed prefix, absorbing $w-x$ into the weight of $w$. If the prefixes agree, sum this determinant over the $p-j$ remaining choices of $x$. Forgetting bit $j-1$ simply adds its root to the latter sum when that root is absent from $W$, so the pieces are conserved; for a fixed prefix of $W$, grouping all choices of $x$ restores the sum over all $p$ roots (since $x\in W$ contributes zero), which vanishes by~\eqref{eq:zero}.

\emph{(2) Auxiliary vertices and balanced flows.} Create one auxiliary vertex per stage and group label $g$, retaining multi-index and root data and using the shorter label after a join. For each signed original edge $e$ of value $x$ and external sign $\delta\in\{\pm 1\}$, place flow $\delta(\omega_p(x)-\sum_g\omega_p(x_g))$ on $e$, and place $\sum_{e\in g}\delta\omega_p(x_g)$ on the auxiliary edge for $g$. Both flows are integers (the second by vanishing of the group sum) and vanish at the initial boundary (where denominators divide powers of $p$). Pool corresponding original vertices on the two sides, keeping their edges distinct. At each original internal vertex, send to the auxiliary vertex of label $g$ the integer $\sum_{\mathrm{out}}\delta\omega_p(x_g) - \sum_{\mathrm{in}}\delta\omega_p(x_g)$, collecting incoming labels that shorten to $g$. This cancels every auxiliary divergence, reproduces the exact signed carry at every original vertex, and at pooled terminals yields the exact difference of floors.

\emph{(3) Auxiliary reserve budget.} At each auxiliary vertex, set aside $R_{\mathrm{aux}}$ positions on each side from the corresponding pooled head, in auxiliary-index order, choosing $R_{\mathrm{aux}}$ larger than the sum of absolute incident flows at any one vertex (which are polynomially many and polynomially bounded). Zero divergence then leaves equally many unused positions on both sides, which we match in order. An auxiliary index specifies a stage, a padded multi-index and root array ($m_0^{O(\sqrt{m_0})}$ choices), bounded-degree monomial and minor data ($m_0^{O_d(1)}$ choices), and at most two sparse $L$-element alphabet prefixes ($m_0^{O(L)}$ choices), giving at most $m_0^{O(L+\sqrt{m_0})}=\exp(O(m_0^{1-\eps/2}\log m_0))$ auxiliary vertices in total. Across the variable-length range $t\ge u=\ceil{n^{1-\eps/8}}$ (where $m=dt\ge m_0^{1-\eps/8}$ and $q\le m^{-\sigma}$), the pooled head satisfies $h\ge MZ(1)/2\ge\exp(\Omega(m\log m))$, so the total auxiliary reserve is $\exp(o(m))\ll h$ (below $h/100$ for large $m_0$), with closed-form prefix sums over the padded auxiliary array. Equalizing original reserves from the remaining common head and matching across incident edges in one hop as in Lemma~\ref{lem:switch} proves~\eqref{eq:up} in deterministic polynomial time.

\subsection{Proof of Theorem~\ref{thm:branch}(2)}\label{sec:proof-branch}
\begin{proof}
Fix the reading $U\in\T(\xi)$ returned by the projection rule of Theorem~\ref{thm:branch}(1) on the first $k$ steps of an input ending at $A$ (of length $u=\ceil{n^{1-\eps/8}}$). Iterating~\eqref{eq:actual} shows that the number of length-$u$ inputs ending at $A$ whose length-$k$ prefix records $U$ is $\pairing_A(s_\xi p_1^{u-k})$. We rank these inputs recursively by deleting the last step down to length $k$, where the projection list is explicit. Every branch size $\pairing_B(s_\xi p_1^{j-k})$ involves long power sums of weight at most $dk=K$, so the exact truncated calculation used for the head evaluates it in polynomial time.

At the same time, the starting interval set $\Sc_A(s_\xi p_1^{u-k})$ has $G_>=0$ identically, so the only surviving grid joins sum whole initial values. Their denominators divide powers of $p$, hence all carries and nonhead floors vanish and every nonhead interval equals its reserve. Thus $\Sc_A(s_\xi p_1^{u-k})$ is also rankable by prefix sums. Identify the two orders, and apply~\eqref{eq:branching} repeatedly ($u-k$ times) to grow $U$ to a standard tableau of size $u$ and a position in $\Sc_A(s_{\sh T})$ for the resulting tableau $T$. For each subsequent step $t=u+1,\ldots,n$, pass the actual $t$th input step forward through~\eqref{eq:up} and then apply~\eqref{eq:branching} once to add the box $t$ to the recording tableau.

Reversing the switches recovers the input uniquely, proving~\eqref{eq:fibre}. Changing the recording tableau within its shape keeps the final position and reverses the switches. Whenever the change is confined to a prefix of length $t\ge u$, the later switches~\eqref{eq:up}--\eqref{eq:branching} are untouched, so the entire input suffix beyond $t$ stays fixed.

Finally, we handle ineligible sources and verify polynomial time. For an ineligible source use one interval of the exact multiplicity, and whenever any term of a switch is ineligible, match both entire lists by ordinal position while keeping the prescribed sets for eligible terms. On any path ending at a shape $\theta$ passing~\eqref{eq:eps-tests}, every intermediate input hook is bounded by its final value (and siblings add at most $d$ boxes), while every output hook is at most $H_\theta+1$. All diagrams fit in $L=\ceil{m_0^{1-\eps/2}}$ rows (since $H_\xi\ge\sqrt{|\xi|}$), and for $t\ge u$ the contraction parameter satisfies $q=O_d(n^{-\eps}(n/t)^2)$ (pairs) or $O_d(n^{-\eps}(n/t))$ (chains), staying strictly below $m^{-\sigma}$ for large $n$. Thus membership over a prescribed passing $T$ rejects immediately on any mismatch and runs in deterministic polynomial time ($\PP$ under standard row-sequence or cell-list unary encodings). Transport runs in polynomial time, and drawing a uniform final position in $\Sc_A(s_\theta)$ and reversing gives exact uniform sampling in expected polynomial time.
\end{proof}

\subsection{Dual equivalence, graded coinvariants, and biword crystals}\label{sec:crystals}
Write $\Des(T)$ for the \term{descent set} of $T$, consisting of the positions $i$ with $i+1$ below $i$. Thus $\maj(T)=\sum_{i\in\Des(T)}i$. Let $\mathcal H=\C[x_1,\ldots,x_n]/\langle e_1,\ldots,e_n\rangle=\bigoplus_{k\ge 0}\mathcal H_k$ denote the $S_n$-coinvariant algebra. On $\T(\theta)$, Assaf's \term{elementary dual equivalence} involution $d_i$ ($2\le i<n$) fixes $T$ if $i$ lies between $i-1$ and $i+1$ in the reading word of $T$, and otherwise swaps $i$ with whichever of $i\pm 1$ lies farther from it~\cite{assaf}. On words over $\{1,\ldots,a\}$, Kashiwara's \term{coplactic crystal operators} $e_i,f_i$ cancel adjacent $(i+1,i)$ pairs in the two-letter subword and change the leftmost uncancelled $i+1$ to $i$ (or rightmost uncancelled $i$ to $i+1$), acting on the RSK insertion tableau while fixing the recording tableau~\cite{bs}. A \term{biword} of length $n$ is an ordered pair $(w_1,w_2)\in[a]^n\times[b]^n$ of words of the same length.

\begin{corollary}[Dual equivalence, coinvariant grading, and crystals]\label{cor:crystals}
Under either reading of Theorem~\ref{thm:branch}:
\begin{enumerate}
\item \textup{(Dual equivalence and graded coinvariants.)} Pulling back Assaf's standard dual equivalence involutions~\cite{assaf} and Young's orthogonal action along the fibre bijections equips $\T(\lambda)\times\T(\mu)$ and $\LR_\beta(\Lambda)$ with standard dual equivalence graphs whose connected components correspond to the irreducible summands of $M$, and yields positive $q$-analogues realizing the graded coinvariant multiplicities:
\begin{align*}
 \sum_{k\ge 0}\dim\Hom_{S_n}(M_{\lambda,\mu},\mathcal H_k)\,q^k
 &= \sum_{(P,Q)\in\T(\lambda)\times\T(\mu)} q^{\maj(T(P,Q))},\\
 \sum_{k\ge 0}\dim\Hom_{S_n}(M_{\Lambda,\beta},\mathcal H_k)\,q^k
 &= \sum_{C\in\LR_\beta(\Lambda)} q^{\maj(T(C))}.
\end{align*}
\item \textup{(Crystals and branching.)} Let $B$ be either the alphabet $[a]\times[b]$ with independent crystal operators, or the tableau crystal $\SSYT_l(\beta)$. For each $T\in\T(\theta)$ there is a union $\mathcal B_T$ of connected components of $B^{\otimes n}$ with character $s_\theta[Z]$, where $Z=XY$ or $s_\beta(X)$, respectively. At each step from length $t$ to $t+1$ where the reading commutes with deletion,
\[
 \mathcal B_U\otimes B=\bigsqcup_{T\gtrdot U}\mathcal B_T
 \qquad (|U|=t).
\]
The transports of part~\textup{(1)} commute with all the crystal operators.
\end{enumerate}
\end{corollary}
\begin{proof}
For each shape, identify the fibres by keeping the same final position (use ordinal position for the projection reading). This gives $\pairing(s_\theta)$ copies of the standard graph and the orthogonal action on $\T(\theta)$. The two identities follow from the Lusztig--Stanley formula~\cite{sta79} for the graded multiplicity of $S^\theta$, namely $\sum_{T\in\T(\theta)}q^{\maj(T)}$.

For biwords, apply RSK separately and read the recording pair $(Q_1,Q_2)$ (Figure~\ref{fig:crystal}). The insertion tableaux vary freely, giving character $\sum_{\lambda,\mu}g(\lambda,\mu,\theta)s_\lambda(X)s_\mu(Y)=s_\theta[XY]$ by the internal coproduct~\cite{mac}. For tableau factors, successively decompose the tensor product by the crystal LR rule, recording the LR filling at each step. Indeed, in each product $\SSYT_l(\eta)\otimes\SSYT_l(\beta)$ the highest elements label the LR copies, each with one free insertion tableau of the resulting shape. Reading the chain therefore gives character $\sum_\Lambda a^\Lambda_{\theta,\beta}s_\Lambda(X)=s_\theta[s_\beta(X)]$. In either case the crystal operators leave the record fixed, and forgetting the last factor drops its last step. This proves the disjoint union and, by keeping insertion tableaux fixed, the commutation assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.06cm,y=-.68cm,font=\small]
\foreach \x/\w in {0/111,1/112,2/122,3/222}{
  \node at (\x,-.63) {$\w$};
  \node at (-.66,\x) {$\w$};
  \foreach \y in {0,1,2,3}{
   \fill[ink] (\x,\y) circle(1.5pt);
   \ifnum\x<3 \draw[arr,accent,line width=.65pt] (\x+.1,\y)--(\x+.9,\y);\fi
   \ifnum\y<3 \draw[arr,crimson,line width=.65pt] (\x,\y+.14)--(\x,\y+.86);\fi}}
\node at (4.2,1.5) {$\displaystyle\sqcup$};
\begin{scope}[shift={(5.85,.8)},x=2.75cm,y=-.98cm]
\foreach \x/\w in {0/12,1/22}{
 \foreach \y/\v in {0/12,1/22}{
  \node[inner sep=2pt] (p\x\y) at (\x,\y) {$(\w\text{\setlength{\fboxsep}{0.9pt}\colorbox{goldwash}{$\mathbf{1}$}},\v\text{\setlength{\fboxsep}{0.9pt}\colorbox{goldwash}{$\mathbf{1}$}})$};}}
\draw[arr,accent,line width=.72pt] (p00)--(p10);\draw[arr,accent,line width=.72pt] (p01)--(p11);
\draw[arr,crimson,line width=.72pt] (p00)--(p01);\draw[arr,crimson,line width=.72pt] (p10)--(p11);
\end{scope}
\end{tikzpicture}
\caption{The fibre of $123$ on binary words. Blue horizontal arrows apply $f_1$ to the first word (columns) and red vertical arrows apply $f_1$ to the second (rows). On the right the recording pair is $AA$ of Figure~\ref{fig:pivot}; deleting the shaded final letters leaves $\{12,22\}^2$ in the fibre of $12$.}
\label{fig:crystal}
\end{figure}

\subsection{Skew diagrams and row-overlap differences}
We now prove Theorem~\ref{thm:skew}(1), showing that the single permutation $w(C)$ defined by $\RSK(w(C))=(U_\theta,T(C))$ simultaneously counts every skew Schur pairing $\pairing(s_E)$, lifts skew-tableau injections directly onto fibres, and certifies strict positivity of mixed row-overlap differences.

\begin{proof}[Proof of Theorem~\ref{thm:skew}(1)]
For each fixed $\theta\vdash n$, the permutations $w$ with insertion tableau $U_\theta$ and $w\sat E$ are precisely the row reading words of standard skew tableaux of shape $E$ that rectify by jeu de taquin to $U_\theta$. By the rectification form of the Littlewood--Richardson rule~\cite{ful}, there are $[s_\theta]s_E$ such permutations. Since each $T\in\T(\theta)$ has fibre size $\pairing(s_\theta)$, summing over $\theta$ gives
\[
 \#\{C : w(C)\sat E\} = \sum_{\theta\vdash n} \pairing(s_\theta)\,[s_\theta]s_E = \pairing(s_E),
\]
proving~\eqref{eq:universal}.

Now fix the row lengths of an $r$-row skew diagram $E$ and consider two consecutive rows $u_1<\cdots<u_p$ above $v_1<\cdots<v_q$. At column overlap $h\in\{0,\ldots,\min(p,q)\}$ (with the leftmost $h$ cells of the upper row directly above the rightmost $h$ cells of the lower row), the vertical standardness condition is
\begin{equation}\label{eq:overlap}
 u_j < v_{q-h+j} \qquad (1\le j\le h).
\end{equation}
Reducing $h$ drops the last comparison and moves each remaining lower entry one place to the right, weakening the inequality. Hence every word increasing along each row has a well-defined vector $b=(b_1,\ldots,b_{r-1})$ of maximum allowed overlaps. The mixed difference $\prod_{i\in I}(1-S_i)F(k)$ therefore counts precisely the inputs $C$ whose permutation $w(C)$ increases along every row and satisfies $b_i=k_i$ for $i\in I$ and $b_i\ge k_i$ for $i\notin I$ (Figure~\ref{fig:slide}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tab]
\foreach \h in {0,1,2}{
 \begin{scope}[shift={({7.7*\h},0)}]
 \graybox{0}{1}{1}\graybox{1}{1}{4}
 \hi{2-\h}{0}{2}\hi{3-\h}{0}{3}
 \node at (1.98,-.88) {$h=\h$};
 \end{scope}}
\draw[->,accent,line width=.75pt] (5.45,.5)--(7.9,.5);
\draw[->,accent,line width=.75pt] (12.25,.5)--(14.65,.5);
\draw[crimson,line width=1.5pt] (15.42,.02) rectangle (16.38,1.98);
\node at (2,2.95) {$s_{(4)}+s_{(3,1)}+s_{(2,2)}$};
\node at (9.68,2.95) {$s_{(3,1)}+s_{(2,2)}$};
\node at (17.38,2.95) {$s_{(2,2)}$};
\end{tikzpicture}
\caption{Row-overlap sliding for $w=1423$ on two rows of length two. The word allows overlap $h\le 1$ and fails at $h=2$ in the red outlined column ($2\not<1$). The Schur summand lost at the step $h=1\to 2$ is its insertion shape $(3,1)$.}
\label{fig:slide}
\end{figure}

To verify strict positivity, observe that every overlap vector $b$ is achieved by some permutation. Build the rows from bottom to top, placing the $i$th new row in increasing order inside the open interval $(v_{q-b_i},v_{q-b_i+1})$ (allowing $\pm\infty$ at the endpoints) while avoiding earlier entries, and standardize. For any fixed insertion tableau of shape $\theta$, the mixed difference of $[s_\theta]s_{E(k)}$ is nonnegative by the same threshold property and independent of the insertion tableau. Summing over all $\theta$ with weights $f^\theta$ counts all permutations with threshold vector $b_i=k_i$ ($i\in I$) and $b_i\ge k_i$ ($i\notin I$), which is nonempty. Thus at least one constituent $\theta$ of $s_{E(k)}$ has strictly positive mixed difference. Since every constituent of $s_{E(k)}$ passes~\eqref{eq:eps-tests} and therefore has $\pairing(s_\theta)>0$, the mixed difference of $F(k)$ is strictly positive. In the efficient algorithm, we reject immediately if the growing output hook crosses the threshold of~\eqref{eq:eps-tests}.

Finally, suppose $\Phi\colon\T(E')\hookrightarrow\T(E)$ is a polynomial-time computable injection preserving jeu de taquin rectification ($\rect(\Phi(S))=\rect(S)$). Given an input $C$ with $w(C)\sat E'$, let $S\in\T(E')$ be the filling of $E'$ by $w(C)$, so $\rect(S)=U_\theta$. Let $w'$ be the row word of $\Phi(S)\in\T(E)$, which still rectifies to $U_\theta$, and let $T'$ be the recording tableau of $w'$, which also has shape $\theta$. Applying the polynomial-time fibre transport of Theorem~\ref{thm:branch}(2) from $T(C)$ to $T'$ gives a polynomial-time injection $\{C:w(C)\sat E'\}\hookrightarrow\{C:w(C)\sat E\}$. Moreover, if $\Phi$ misses any tableau rectifying to some straight tableau $R$ of shape $\theta$, counting rectification fibres at $R$ gives $[s_\theta](s_E-s_{E'})>0$. By the Littlewood--Richardson rule the same strict inequality holds at $U_\theta$, guaranteeing strict positivity whenever $\theta$ passes~\eqref{eq:eps-tests}.
\end{proof}

\subsection{Block readings and Schur-inequality injections}\label{sec:blocks}
For $N=nd$, partition $\{1,\ldots,N\}$ into $n$ consecutive blocks of size $d$. Given shapes $\beta_1,\ldots,\beta_n\vdash d$, write $m_\beta$ for the multiplicity of $\beta$ in this list. A \term{block record} consists of standard tableaux $Q_i\in\T(\beta_i)$ ($1\le i\le n$) together with one outer tableau $T_\beta\in\T(\alpha^\beta)$ ($\alpha^\beta\vdash m_\beta$) for each occupied shape $\beta$.

\begin{theorem}[Growing-degree block reading]\label{thm:blocks}
There is a reading of $\T(\Lambda)$ ($\Lambda\vdash N$) in which the number of standard tableaux producing each prescribed block record is
\begin{equation}\label{eq:record}
 [s_\Lambda]\prod_{\beta:\,m_\beta>0} s_{\alpha^\beta}[s_\beta].
\end{equation}
Fix a rational $\delta>0$. For all sufficiently large $N$, whenever $H_\Lambda\,d\,n^{1/d}\le N^{1-\delta}$, every block record occurs with strictly positive multiplicity, reading and transporting between records with the same multiplicity data $(\alpha^\beta)_\beta$ run in deterministic polynomial time, and exact uniform sampling of a tableau with a prescribed record takes expected polynomial time. In particular, for any fixed $0<\eta<1/6$, off an $\exp(-\Omega(N^{\eta/2}))$ fraction of targets $\Lambda\vdash N$, this single reading works simultaneously for every divisor $3\le d\le N^{1/2-\eta}$ and every record.
\end{theorem}
\begin{proof}
Work at fixed full degree $N$ against $s_\Lambda$ ($r=2$) in the fixed-degree linear expansion of Section~\ref{sec:reading} with $\sigma=\delta/2$, $J=\ceil{100/\sigma}+10$, $K=0$, and dense $p$-bit prefix encoding. Start from the source $p_1^N$. Its $f^\Lambda$ positions in $\Sc_\Lambda(p_1^N)$ involve no long cycles ($j>J$) and are therefore rankable in polynomial time, so we identify them with $\T(\Lambda)$ via the deletion rank $R(T)$ of Section~\ref{sec:integers}.

In Phase~1, process blocks $i=1,\ldots,n$ in order. Inside block $i$, apply the Pieri switch of Lemma~\ref{lem:switch} $d$ times to convert the $i$th factor $p_1^d$ into $s_{\beta_i}$, recording each added box in $Q_i\in\T(\beta_i)$ while leaving all other factors untouched. After all $n$ blocks are processed, the source is
\[
 \prod_{i=1}^n s_{\beta_i} = \prod_{\beta:\,m_\beta>0} p_1^{m_\beta}[s_\beta],
\]
an identity requiring no transport. In Phase~2, for each occupied shape $\beta$ in lexicographic order, apply the Pieri switch $m_\beta$ times inside the outer plethysm argument $p_1^{m_\beta}$ to grow $s_{\alpha^\beta}[s_\beta]$, recording each added box in $T_\beta\in\T(\alpha^\beta)$.

By Lemma~\ref{lem:scale}, every intermediate source across both phases has scale $O(dn^{1/d})$. Indeed, during Phase~1 each factor has degree at most $d$, and during Phase~2 each factor $(s_\gamma p_1^{m_\beta-|\gamma|})[s_\beta]$ has scale $O(H_\beta H_\gamma^{1/d})=O(dn^{1/d})$. Every intermediate source is evaluated on power sums in polynomial time by tabulating $s_\beta(p_k,p_{2k},\ldots)$ for $kd\le N$ via Newton's recurrence and Jacobi--Trudi determinants. Thus $q\le N^{-\delta/2}$ uniformly across all steps. Reversing the recorded corners gives the fibre count~\eqref{eq:record}, polynomial-time transport, and exact uniform sampling. Outside the test, we use exact ordinal intervals. For the simultaneous statement, impose $H_\Lambda\le N^{1/2+\eta/2}$, which misses an $\exp(-\Omega(N^{\eta/2}))$ fraction by part deletion. Maximizing $d(N/d)^{1/d}$ at the endpoints of $[3,N^{1/2-\eta}]$ gives $dn^{1/d}=O(N^{1/2-\eta})$, so $\delta=\eta/3$ suffices.
\end{proof}

Fixing every $Q_i$ in Theorem~\ref{thm:blocks} to the same row-superstandard tableau of shape $\beta$ specializes~\eqref{eq:record} directly to the ordinary plethysm coefficient $a^\Lambda_{\alpha,\beta}$, providing an actual tableau reading of $\T(\Lambda)$ throughout $3\le d\le N^{1/2-\eta}$.

Now let $A=\prod_{i=1}^k s_{\gamma^i}$ be a product of straight Schur functions of total degree $n$. Starting from $p_1^n$ (for Kronecker, or from the block-processed source $p_1^n[s_\beta]$ of Theorem~\ref{thm:blocks} with every $Q_i$ fixed to the row-superstandard tableau of shape $\beta$ for plethysm), run the Pieri switch sequentially on consecutive blocks of sizes $|\gamma^1|,\ldots,|\gamma^k|$, requiring the row-superstandard tableau of shape $\gamma^i$ in block $i$. We call the resulting set of inputs the grouped fibre of $A$; its cardinality is $\pairing(A)$.

\begin{proof}[Proof of Theorem~\ref{thm:skew}(2)]
In the fixed-degree linear expansion (with common dense $p$-bit grids, $J=\ceil{100/\sigma}+10$, $K=0$, and $\sigma=\delta/2$ at full degree $m_0$), every edge value $X_v(F)$ and the head $h(F)$ are linear in $F$ prior to rounding. In Phase~1 we test the prescribed record as we go, rejecting at the first mismatch. All siblings of a prescribed prefix add just one box, so the inner scale is $O(H_\beta)$, and every intermediate factor $\eta\subseteq\gamma^j$ satisfies $H_\eta\le H_{\gamma^j}\le R$ (since every constituent of $A=\prod s_{\gamma^j}$ contains $\gamma^j$), so every intermediate source has scale $O(H_\beta R^{1/d})$. Therefore, for any Schur-positive symmetric function $F=\sum_\theta c_\theta s_\theta$ ($c_\theta\ge 0$) whose constituents all pass the linear threshold $q\le m_0^{-\delta/2}$ with common scale bound ($2^{16}R$ for Kronecker, $O(H_\beta R^{1/d})$ for plethysm), every nonhead terminal satisfies
\[
 |X_v(F)| \le \sum_\theta c_\theta |X_v(s_\theta)|
 \le Q^{-h_b}\,2^{-14s}\sum_\theta c_\theta h(s_\theta)
 = Q^{-h_b}\,2^{-14s}\,h(F).
\]
Moreover, any nonzero $F$ inherits the lower bound on $h(F)$ from any single positive constituent.

We apply this to $F=A-B\succeq 0$. Every edge of $F$ is evaluated directly in polynomial time by subtracting the two products of Jacobi--Trudi determinants, without computing the Schur expansion of $A-B$. Testing $F=0$ reduces to checking $F(1,0,\ldots)=0$. Applying Lemma~\ref{lem:switch} to the single identity
\[
 A = B + (A - B)
\]
gives a polynomial-time bijection $\Sc(A)\leftrightarrow \Sc(B)\sqcup\Sc(A-B)$. Composing the grouped-fibre reading for $B$ with the inclusion $\Sc(B)\hookrightarrow\Sc(A)$ and the inverse grouped-fibre reading for $A$ produces the desired deterministic polynomial-time injection, with image recognized by the summand tag and complement of size $\pairing(A-B)$.
\end{proof}

As an immediate application, recall the \term{cyclic sorting} theorem of Lam, Postnikov, and Pylyavskyy~\cite[Theorem~13]{lpp}: pooling all parts of partitions $\alpha^1,\ldots,\alpha^k$ and dealing them out in nonincreasing order cyclically among $k$ new partitions $\gamma^1,\ldots,\gamma^k$ satisfies $\prod_i s_{\alpha^i}\preceq\prod_i s_{\gamma^i}$ (and for $k=2$, coordinatewise max/min and rounded means satisfy the same inequality~\cite[Theorems~5, 11]{lpp}).

\begin{corollary}[Simultaneous sorting injections]\label{cor:sorting}
Let $B_1,\ldots,B_r$ be $r$ products of straight Schur functions of combined degree $n$, let $A_i$ be obtained from $B_i$ by cyclic sorting (or either two-factor operation of~\cite{lpp}), and put $D_i=A_i-B_i$ and $A=\prod_{i=1}^r A_i$. Under the hypotheses of Theorem~\ref{thm:skew}(2), a single deterministic polynomial-time map partitions the grouped fibre of $A$ into $2^r$ subsets indexed by $I\subseteq\{1,\ldots,r\}$, where part $I$ has cardinality
\[
 \pairing\!\left(\prod_{i\in I} D_i \prod_{i\notin I} B_i\right).
\]
In particular, the empty subset $I=\varnothing$ is the image of the grouped fibre of $\prod_{i=1}^r B_i$.
\end{corollary}
\begin{proof}
Read an input in the grouped fibre of $A$ to its terminal position in $\Sc(A)$. Then process $i=1,\ldots,r$ sequentially: first check whether $D_i(1,0,\ldots)=0$ (in which case $A_i=B_i$ identically, so we keep the current position unchanged and omit $i$ from $I$); otherwise apply Lemma~\ref{lem:switch} to the fork $A_i = B_i + D_i$, keeping all remaining factors fixed and recording whether $D_i$ is chosen. At every intermediate stage the product is Schur-positive and bounded in Schur order by $A$, and each edge is evaluated by multiplying the corresponding sums and differences of Jacobi--Trudi determinants. Reversing the $r$ switches and the grouped reading proves the cardinality formula.
\end{proof}

Keeping the insertion tableaux fixed also lifts these injections to strict crystal embeddings on the components retained by the injection. Indeed, the maps alter only the recording data, so they commute with every raising and lowering operator.

\section{Outer degree two: injections and stretching}\label{sec:optimal}

We now complete the proof of Theorem~\ref{thm:headline} by treating outer degree $n=2$, where $d$ may be arbitrarily large and the symmetric and exterior square multiplicities
\[
 p^+(\Lambda,\beta) = a^\Lambda_{(2),\beta},
 \qquad
 p^-(\Lambda,\beta) = a^\Lambda_{(1,1),\beta}
\]
split the Littlewood--Richardson square $c^\Lambda_{\beta,\beta}=[s_\Lambda]s_\beta^2$. Because $f^{(2)}=f^{(1,1)}=1$, the delocalization obstruction of Proposition~\ref{prop:deloc} disappears and the two signs can be separated on the LR tableaux themselves.

\subsection{Evacuation on a pair of factors}\label{sec:exchange}
Fix $\beta\vdash d$ with $l=\ell(\beta)$ and $\Lambda\vdash 2d$. For each LR filling $Y$ of $\Lambda/\beta$ of content $\beta$, add $l$ to every entry of $Y$ and fill the inner shape $\beta$ with the \term{lowest tableau} on $\{1,\ldots,l\}$, whose columns end in $l$ and increase by $1$ downward. Let $X_\beta$ denote the resulting set of semistandard tableaux of shape $\Lambda$ on $\{1,\ldots,2l\}$, let $e$ denote Sch\"utzenberger \term{evacuation} on $2l$ letters, and set $\varepsilon_\Lambda = (-1)^{\Lambda_2+\Lambda_4+\cdots}$. The identity of Rush~\cite[Theorem~1.1]{rush} states that
\begin{equation}\label{eq:fold}
 [s_\Lambda]p_2[s_\beta] = \varepsilon_\Lambda\,|\operatorname{Fix}(e\mid X_\beta)|.
\end{equation}
Since $|X_\beta|=[s_\Lambda]s_\beta^2$ and $s_{(2)},s_{(1,1)}=(p_1^2\pm p_2)/2$, every two-element $e$-orbit in $X_\beta$ contributes one tableau to each square, while every fixed tableau contributes to the sign $\varepsilon_\Lambda$. This already gives a polynomial-time partition of $\LR_\beta(\Lambda)$ into sets of exact cardinalities $p^+(\Lambda,\beta)$ and $p^-(\Lambda,\beta)$ for every $(\Lambda,\beta)$ (zeros included); we will specify the choice inside each two-element orbit intrinsically in Section~\ref{sec:twoinj}. We first include a concise self-contained proof of~\eqref{eq:fold} to make the sign, the two-alphabet convention, and the $2$-core vanishing criterion explicit.

\smallskip\noindent\emph{Folding the evacuation word.}
Recall the two standard descriptions of evacuation on semistandard tableaux on $m=2l$ letters: by inserting the reversed, complemented row word, and by successive \term{Bender--Knuth switches}~\cite{bk}. For adjacent letters $i,i+1$, the switch $t_i$ freezes every column containing both $i$ and $i+1$, and in each row interchanges the counts of free $i$'s and free $(i+1)$'s while keeping rows weakly increasing. Applying the word
\[
 t_1\,(t_2 t_1)\,\cdots\,(t_{m-1}\cdots t_1)
\]
from left to right performs evacuation $e$. Label the $j$th switch of block $r$ by $(r,j)$, of index $r+1-j$. Reordering the switches by increasing $r+j$ uses only commutations between switches whose indices differ by at least two, because a later block at a smaller sum $r+j$ has index at least two larger. Reflection $(r,j)\mapsto(m-j,m-r)$ reverses this order while preserving switch indices, and the middle diagonal consists of the commuting switches $t_1,t_3,\ldots,t_{m-1}$, each once (Figure~\ref{fig:fold}). Writing $U$ for the first half of the folded word, we have $e = U^{-1}(t_1 t_3\cdots t_{m-1})U$. Thus $U$ maps evacuation-fixed tableaux bijectively to tableaux fixed simultaneously by $t_1,t_3,\ldots,t_{m-1}$. On weights, $U$ sends any palindromic weight $(c_l,\ldots,c_1,c_1,\ldots,c_l)$ to $(c_1,c_1,\ldots,c_l,c_l)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.08cm,y=-.49cm,font=\small]
\fill[goldwash] (4.04,-.42) rectangle (4.96,5.42);
\foreach \x/\lab in {2/U,4.5/{t_1\,t_3\,t_5},7/{U^{-1}}}
  \node at (\x,-1.12){$\lab$};
\foreach \y/\v in {0/3,1/2,2/1,3/1,4/2,5/3}{
  \node[anchor=east] at (-.07,\y){$c_\v$};
  \node[anchor=west] at (9.07,\y){$c_\v$};}
\draw[accent,line width=1.05pt] (0,0)--(0.17,0)--(0.83,1)--(1,1)--(1.17,1)--(1.83,2)--(2,2)--(2.17,2)--(2.83,3)--(3,3)--(3.17,3)--(3.83,4)--(4,4)--(4.17,4)--(4.83,5)--(5,5)--(6,5)--(7,5)--(8,5)--(9,5);
\draw[stone,line width=.88pt] (0,1)--(0.17,1)--(0.83,0)--(1,0)--(2,0)--(2.17,0)--(2.83,1)--(3,1)--(3.17,1)--(3.83,2)--(4,2)--(4.17,2)--(4.83,3)--(5,3)--(5.17,3)--(5.83,4)--(6,4)--(7,4)--(8,4)--(9,4);
\draw[ink,line width=.92pt] (0,2)--(1,2)--(1.17,2)--(1.83,1)--(2,1)--(2.17,1)--(2.83,0)--(3,0)--(4,0)--(4.17,0)--(4.83,1)--(5,1)--(5.17,1)--(5.83,2)--(6,2)--(6.17,2)--(6.83,3)--(7,3)--(8,3)--(9,3);
\draw[ink,line width=.92pt,dash pattern=on 2.2pt off 1.3pt] (0,3)--(1,3)--(2,3)--(2.17,3)--(2.83,2)--(3,2)--(3.17,2)--(3.83,1)--(4,1)--(4.17,1)--(4.83,0)--(5,0)--(6,0)--(6.17,0)--(6.83,1)--(7,1)--(7.17,1)--(7.83,2)--(8,2)--(9,2);
\draw[stone,line width=.88pt,dash pattern=on 2.2pt off 1.3pt] (0,4)--(1,4)--(2,4)--(3,4)--(3.17,4)--(3.83,3)--(4,3)--(4.17,3)--(4.83,2)--(5,2)--(5.17,2)--(5.83,1)--(6,1)--(6.17,1)--(6.83,0)--(7,0)--(8,0)--(8.17,0)--(8.83,1)--(9,1);
\draw[crimson,line width=1.05pt,dash pattern=on 2.2pt off 1.3pt] (0,5)--(1,5)--(2,5)--(3,5)--(4,5)--(4.17,5)--(4.83,4)--(5,4)--(5.17,4)--(5.83,3)--(6,3)--(6.17,3)--(6.83,2)--(7,2)--(7.17,2)--(7.83,1)--(8,1)--(8.17,1)--(8.83,0)--(9,0);
\end{tikzpicture}
\caption{The six-letter evacuation word $e=U^{-1}(t_1 t_3 t_5)U$ read along diagonals. Each crossing swaps two adjacent weights; inside the shaded middle band the two copies of each weight $c_i$ meet. Solid and dashed strands distinguish the two halves of the alphabet.}
\label{fig:fold}
\end{figure}

Now evaluate $s_\Lambda(x_1,-x_1,\ldots,x_l,-x_l)$ by summing over semistandard tableaux of shape $\Lambda$ and fixing the nested shapes after each pair $\{2k-1,2k\}$. Within one pair, each column containing both letters contributes a sign $-1$. Each free horizontal segment of length $a$ contributes the alternating sum $1-1+\cdots+(-1)^a$ (after factoring out $x_k^a$), which survives if and only if $a$ is even---precisely when that segment admits a unique filling fixed by $t_{2k-1}$. Two consequences follow immediately:
\begin{enumerate}
\item Every surviving tableau decomposes $\Lambda$ into vertical dominoes (double columns) and even-length horizontal strips (tileable by horizontal dominoes). Therefore $\Lambda$ has \emph{empty $2$-core} whenever any term survives. If $\Lambda$ has nonempty $2$-core, then $s_\Lambda(x_1,-x_1,\ldots,x_l,-x_l)=0$.
\item Each vertical domino covers one box in an even-indexed row and one in an odd-indexed row, while every horizontal domino covers two boxes in the same row. Hence the total sign is $\varepsilon_\Lambda=(-1)^{\Lambda_2+\Lambda_4+\cdots}$, and the coefficient of $x_1^{2c_1}\cdots x_l^{2c_l}$ equals $\varepsilon_\Lambda$ times the number of $e$-fixed tableaux of palindromic weight $(c_l,\ldots,c_1,c_1,\ldots,c_l)$.
\end{enumerate}

\smallskip\noindent\emph{Separating the two alphabets.}
Under type-$A$ Kashiwara coplactic operators acting independently on $\{1,\ldots,l\}$ and $\{l+1,\ldots,2l\}$, the rectification form of the LR rule~\cite{ful} decomposes $\SSYT_{2l}(\Lambda)$ into products $\SSYT_l(\mu)\times\SSYT_l(\nu)$ with multiplicity $c^\Lambda_{\mu,\nu}$, indexed by taking the skew half to its highest-weight tableau. Because reverse complementation swaps raising operators in one half with lowering operators in the other, evacuation $e$ exchanges the two coordinates (evacuating each) and permutes the $c^\Lambda_{\mu,\nu}$ copies. A fixed point of $e$ requires $\mu=\nu$ and an $e$-invariant copy. Each invariant copy has one fixed pair for every choice of the second coordinate, since the first must be its evacuation. Setting the second coordinate highest and the first lowest selects a unique representative in $X_\mu$. Putting $y_i=x_i^2$, the weight count above gives
\begin{equation}\label{eq:alt-spec}
 s_\Lambda(x_1,-x_1,\ldots,x_l,-x_l)
 = \varepsilon_\Lambda \sum_{\mu\vdash d,\,\ell(\mu)\le l} |\operatorname{Fix}(e\mid X_\mu)|\,s_\mu(y).
\end{equation}
Because this specialization sends $p_{2j}\mapsto 2p_j(y)$ and $p_{2j+1}\mapsto 0$, and $z_{2\omega}=2^{\ell(\omega)}z_\omega$, it is the Hall adjoint of $p_j\mapsto p_{2j}$. Extracting $[s_\beta(y)]$ proves~\eqref{eq:fold}. In particular, whenever $\Lambda$ has nonempty $2$-core, $[s_\Lambda]p_2[s_\beta]=0$, so
\begin{equation}\label{eq:nonempty-core}
 p^+(\Lambda,\beta) = p^-(\Lambda,\beta) = \frac{1}{2}\,c^\Lambda_{\beta,\beta}
 \qquad (\operatorname{core}_2(\Lambda)\ne\varnothing).
\end{equation}

\subsection{The cancellation statistic and two tableau injections}\label{sec:twoinj}
Evacuation preserves $X_\beta$, so we may write $eY$ for the LR tableau obtained by evacuating the extension of $Y$, removing the inner shape $\beta$, and subtracting $l$ from the skew letters. To separate the two squares directly on LR tableaux, omit the first row of $Y$, keep only the $1$'s and $2$'s in the remaining right-to-left reading word, and cancel each $2$ against an earlier uncancelled $1$ whenever possible. Define the \term{cancellation statistic}
\begin{equation}\label{eq:defD}
 D(Y) = \#\{1\text{'s in row two}\} - \#\{\text{uncancelled }1\text{'s}\}.
\end{equation}
Write $x_{ij}$ for the number of $i$'s in row $j$ of $Y$, and let $r_j$ count the $1$'s still uncancelled after reading row $j$ (allowing trailing zero rows). Since the $2$'s in row $j$ precede its $1$'s from right to left,
\begin{equation}\label{eq:recur}
 r_1 = 0,
 \qquad
 r_j = (r_{j-1} - x_{2j})_+ + x_{1j} \quad (j\ge 2),
 \qquad
 r(Y) = r_{\ell(\Lambda)},
\end{equation}
where $z_+=\max(z,0)$, and $D(Y) = x_{12} - r(Y)$.

\begin{lemma}[Evacuation negates $D$]\label{lem:twoletters}
For every LR tableau $Y$ of shape $\Lambda/\beta$ and content $\beta$, evacuation exchanges $x_{12}(Y)$ and $r(Y)$. In particular, $D(eY) = -D(Y)$.
\end{lemma}
\begin{proof}
It suffices to show $x_{12}(eY)=r(Y)$. In the reversed, complemented row word for evacuating the extension of $Y$, retain only letters at most $l+1$. Row insertion commutes with this restriction because larger letters never bump smaller ones. The output is the lowest tableau of shape $\beta$ together with the letters $l+1$ coming from the $1$'s of $eY$, so we need only count the copies of $l+1$ in its second row.

Write $\bar i=l+1-i$ ($1\le i\le l$) and denote $l+1$ by a dot. Process the rows of the original extended tableau from the top down. Row $j$ contributes the letters $\bar i$ in increasing order, $x_{ij}$ of each, followed by $\beta_j-\beta_{j+1}$ dots coming from the bottom entries of the inner columns.

First ignore the dots, and let $n_i$ be the number of $i$'s already read in $Y$ before row $j$. We claim by induction on $j$ that the insertion tableau before row $j$ is the lowest tableau of shape $(n_1,n_2,\ldots)$, in which row $h$ contains $n_{i+h-1}-n_{i+h}$ copies of $\bar i$. When row $j$ enters row $1$, each incoming $\overline{i+1}$ bumps a $\bar i$, since the lattice condition gives $x_{i+1,j}\le n_i-n_{i+1}$. The same argument in row $h$ gives $x_{i+h,j}$ bumps of $\bar i$, updating every difference by replacing $n_i$ with $n_i+x_{ij}$ and closing the induction.

Now restore the dots, which follow all other letters in each row. In row $1$, the only letters that can bump dots are the $x_{1j}$ copies of $\bar 1$. There are always enough dots, since the previous row supplied $\beta_{j-1}-\beta_j$ dots and strict columns give $x_{1j}\le\beta_{j-1}-\beta_j$ for $j\ge 2$. In row $2$, exactly $x_{2j}$ copies of $\bar 1$ arrive from row $1$. Each removes a dot if one remains, and then the $x_{1j}$ newly bumped dots arrive from row $1$. The number of dots in row $2$ therefore satisfies~\eqref{eq:recur}, giving $x_{12}(eY)=r(Y)$.
\end{proof}

We also record the linear characterization of LR tableaux by their row-count arrays. A nonnegative integer array $(x_{ij})$ specifies an LR tableau of shape $\gamma/\alpha$ and content $\delta$ if and only if it has row sums $\sum_i x_{ij}=\gamma_j-\alpha_j$, letter sums $\sum_j x_{ij}=\delta_i$, and satisfies
\begin{equation}\label{eq:arrays}
 \sum_{h<j} x_{ih} \ge \sum_{h\le j} x_{i+1,h},
 \qquad
 \alpha_j + \sum_{a<i} x_{aj} \ge \alpha_{j+1} + \sum_{a\le i} x_{a,j+1}
\end{equation}
for all $i,j$. The first inequality checks the lattice condition just after all $(i+1)$'s in row $j$, and the second checks column strictness above entries at most $i$ in row $j+1$. Because~\eqref{eq:arrays} is linear and homogeneous, adding two arrays and their boundary partitions componentwise produces another LR tableau, which we denote by $Y+Z$.

Figure~\ref{fig:seed} shows the two LR fillings of $(3,2,1)/(2,1)$ of content $(2,1)$, exchanged by evacuation. Put $u=(2,1)$ and $v=(3,2,1)$, let $Z$ be the left tableau of Figure~\ref{fig:seed} (with reading word $112$ and $D(Z)=1$), and let $B(\Lambda,\beta)$ count the LR tableaux of shape $\Lambda/\beta$ and content $\beta$ with $D(Y)=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tab]
\begin{scope}[shift={(0,0)}]
\graybox{0}{0}{1}\graybox{1}{0}{2}\graybox{0}{1}{2}
\cell{2}{0}{3}{white}
\hi{1}{1}{3}\hi{0}{2}{4}
\end{scope}
\begin{scope}[shift={(8,0)}]
\graybox{0}{0}{1}\graybox{1}{0}{2}\graybox{0}{1}{2}
\cell{2}{0}{3}{white}
\hir{1}{1}{4}\hir{0}{2}{3}
\end{scope}
\draw[darr,line width=.65pt] (3.35,1.45)--node[above=2pt]{$e$}(7.65,1.45);
\end{tikzpicture}
\caption{Evacuation exchanges the two extensions of the lowest tableau of shape $(2,1)$ inside $(3,2,1)$. Removing the grey inner shape and subtracting $2$ gives the two LR tableaux of shape $v/u=(3,2,1)/(2,1)$ with words $112$ ($D=1$) and $121$ ($D=-1$).}
\label{fig:seed}
\end{figure}

\begin{theorem}[Two tableau injections]\label{thm:injections}
Set $u=(2,1)$ and $v=(3,2,1)$, and add partitions componentwise. The LR tableaux of shape $\Lambda/\beta$ and content $\beta$ with $D(Y)\ge 0$ inject explicitly into both sets counted by $p^+(\Lambda+v,\beta+u)$ and $p^-(\Lambda+v,\beta+u)$. Consequently,
\begin{equation}\label{eq:bothsigns}
 \min_{\sigma=\pm} p^\sigma(\Lambda+v,\beta+u)
 \ \ge\ \frac{c^\Lambda_{\beta,\beta} + B(\Lambda,\beta)}{2}
 \ \ge\ \max_{\sigma=\pm} p^\sigma(\Lambda,\beta),
\end{equation}
and each successive difference in~\eqref{eq:bothsigns} lies in $\PP$.
\end{theorem}
\begin{proof}
We orient the evacuation orbits on $X_\beta$ using $D$. On a two-element orbit $\{Y,eY\}$, assign sign $+$ to the member with $D>0$ and sign $-$ to the member with $D<0$; if both have $D=0$, assign sign $+$ to the lexicographically earlier row word. Fixed points keep the sign $\varepsilon_\Lambda$ from~\eqref{eq:fold}. Every two-element orbit still contributes once to each square, so this counts $p^+(\Lambda,\beta)$ and $p^-(\Lambda,\beta)$ exactly.

Define $S(Y)=Y+Z$, where $Z$ is the LR tableau of shape $v/u$ with word $112$ (Figure~\ref{fig:seed}, left). Thus $S$ adds a $1$ to rows $1$ and $2$ and a $2$ to row $3$. In~\eqref{eq:recur}, the extra $1$ in row $2$ increases $r_2$ by $1$, and the extra $2$ in row $3$ cancels that increase identically. Hence
\[
 r(SY) = r(Y),
 \qquad
 D(SY) = D(Y) + 1.
\]
For every $Y$ with $D(Y)\ge 0$, we therefore have $D(SY)\ge 1$ and $D(eSY)\le -1$, so $S$ injects $\{Y:D(Y)\ge 0\}$ into $p^+(\Lambda+v,\beta+u)$ and $eS$ injects it into $p^-(\Lambda+v,\beta+u)$. To invert either map on its image, undo evacuation if needed, subtract the three entries of $Z$, and test~\eqref{eq:arrays} and $D\ge 0$.

By Lemma~\ref{lem:twoletters}, the source $\{Y:D(Y)\ge 0\}$ has cardinality $(c^\Lambda_{\beta,\beta}+B(\Lambda,\beta))/2$, while the larger old count is $(c^\Lambda_{\beta,\beta}+|\operatorname{Fix}e|)/2$. Their difference counts two-element orbits at $D=0$, represented uniquely by the earlier word. For the first difference in~\eqref{eq:bothsigns}, select the smaller new sign $-\varepsilon_{\Lambda+v}$ and reject tableaux lying in the image of $S$ or $eS$ using the inverse test. Both differences therefore lie in $\PP$.
\end{proof}

More generally, $(s+t)_+\le s_+ + t_+$ in~\eqref{eq:recur} implies $D(Y+Z)\ge D(Y)+D(Z)$ for any LR tableau $Z$ for a square, with equality at $Z=112$. Already on $\beta=(2,2,1)$ and $\Lambda=(4,3,2,1)$ (where $c^\Lambda_{\beta,\beta}=2$ consists of one two-element orbit with $D=0$, so $p^+=p^-=1$), Theorem~\ref{thm:injections} forces $p^\pm((7,5,3,1),(4,3,1))\ge 2$; in fact the new multiplicities are $3$ and $2$, making the second inequality of~\eqref{eq:bothsigns} strict.

Call a pair $(\beta,\Lambda)$ \term{feasible} if $c^\Lambda_{\beta,\beta}>0$. We define our polynomial-time \term{outer-two positivity test} on pairs $(\beta,\Lambda)$ with $\beta\vdash d$ and $\Lambda\vdash 2d$:
\begin{itemize}
\item If $\operatorname{core}_2(\Lambda)\ne\varnothing$, accept $(\beta,\Lambda)$ whenever $(\beta,\Lambda)$ is feasible.
\item If $\operatorname{core}_2(\Lambda)=\varnothing$, set $u_0=2u=(4,2)$ and $v_0=2v=(6,4,2)$, and accept $(\beta,\Lambda)$ whenever the componentwise differences $\beta-u_0$ and $\Lambda-v_0$ are partitions (allowing $\varnothing$) and
\begin{equation}\label{eq:shift}
 c^{\Lambda-v_0}_{\beta-u_0,\beta-u_0} > 0.
\end{equation}
\end{itemize}
Testing emptiness of $\operatorname{core}_2(\Lambda)$ is immediate: pad $\Lambda$ to an even length $2m$ and check whether the shifted parts $b_i=\Lambda_i+2m-i$ contain equally many even and odd integers. Testing feasibility takes deterministic polynomial time via linear programming in~\eqref{eq:arrays} and Knutson--Tao saturation~\cite{kt}, since a rational solution yields an integral filling after clearing denominators and saturation removes that common factor.

Every accepted pair satisfies both $p^+(\Lambda,\beta)>0$ and $p^-(\Lambda,\beta)>0$. For nonempty $2$-core this is immediate from~\eqref{eq:nonempty-core}. For empty $2$-core, if $(\beta-2u,\Lambda-2v)$ is feasible, adding $Z$ once shows that $(\beta-u,\Lambda-v)$ is feasible, and Theorem~\ref{thm:injections} then exhibits explicit tableaux of both signs for $(\beta,\Lambda)$.

\subsection{Proof of Theorem~\ref{thm:headline}(3)}
In~\eqref{eq:shift}, we apply the shift twice ($u_0=2u=(4,2)$, $v_0=2v=(6,4,2)$) because adding an even vector to the parts of $\Lambda$ preserves the parity of every shifted part $b_i=\Lambda_i+2m-i$, and thus preserves $\operatorname{core}_2(\Lambda)$ identically. Let $p_\varnothing(2d)$ count partitions of $2d$ with empty $2$-core, set $B_d=p(d)p(2d)$ and $B_d^\varnothing=p(d)p_\varnothing(2d)$, and let $A_d^\varnothing$ count feasible pairs $(\beta,\Lambda)$ with $\beta\vdash d$, $\Lambda\vdash 2d$, and $\operatorname{core}_2(\Lambda)=\varnothing$. For $\operatorname{core}_2(\Lambda)\ne\varnothing$, our test misses zero positive triples. On $\operatorname{core}_2(\Lambda)=\varnothing$, the map $(\beta,\Lambda)\mapsto(\beta+u_0,\Lambda+v_0)$ sends the $A_{d-6}^\varnothing$ feasible pairs at degree $d-6$ bijectively onto the accepted empty-$2$-core pairs at degree $d$, while every positive coefficient requires feasibility. Summing through $D=\floor{X/2}$ telescopes the missed positive triples at $n=2$:
\begin{equation}\label{eq:tel}
 2\sum_{d=2}^D \bigl(A_d^\varnothing - A_{d-6}^\varnothing\bigr)
 \le 2\sum_{j=0}^{5} A_{D-j}^\varnothing
 \le 12\,B_D^\varnothing,
\end{equation}
with negative subscripts understood as zero.

\begin{proof}[Proof of Theorem~\ref{thm:headline}(3)]
For exact cumulative counting, we use the evacuation rule of Section~\ref{sec:exchange} on every triple with $n=2$ (including zeros), and the LR-chain counting rule of Theorem~\ref{thm:headline}(2) on~\eqref{eq:test-p} when $d=2$ and $n>2$. We omit all triples with $n,d\ge 3$ to keep a single bounded-degree LR-chain verifier. At $d=2$ we have $H_\beta=2$, so $H_\Lambda\le c_1(2n)^{2/3}$ and $H_\theta\le c_1 n^{2/3}$ pass~\eqref{eq:test-p} and exclude only an $\exp(-\Omega(n^{1/6}))$ fraction by~\eqref{eq:part}. To form the positive domain $\mathcal D$, restrict the $n=2$ branch to the outer-two positivity test above.

Summing a geometric majorant via~\eqref{eq:part} and retaining the last $\floor{\sqrt{D}}$ terms gives $\sum_{d=2}^D B_d\asymp \sqrt{D}\,B_D$. The two degree-two populations ($n=2$ and $d=2$) have equal size, whereas $n,d\ge 3$ satisfies $\sqrt{n}+\sqrt{d}\le\sqrt{3}+\sqrt{X/3}$ and contributes exponentially negligibly relative to $B_D$ (as do total degrees $nd<X/2$). Thus $T_X\asymp\sqrt{D}\,B_D$, proving the $\exp(-\Omega(X^{1/6}))$ cumulative counting bound.

To estimate $B_D^\varnothing$, recall that the $2$-quotient bijection maps empty-$2$-core partitions $\Lambda\vdash 2d$ bijectively onto ordered pairs of partitions $(q^{(0)},q^{(1)})$ with $|q^{(0)}|+|q^{(1)}|=d$, giving $p_\varnothing(2d)=\sum_{k=0}^d p(k)p(d-k)$. Writing $k=d/2+t$ ($|t|\le d/2$) and using $\sqrt{1+u}+\sqrt{1-u}\le 2-u^2/4$ for $u=2t/d\in[-1,1]$, we have
\[
 2a\bigl(\sqrt{k}+\sqrt{d-k}\bigr)
 \le 2a\sqrt{2d} - \frac{a}{\sqrt{2}}\,\frac{t^2}{d^{3/2}}.
\]
Summing $p(k)p(d-k)$ over $|t|\le d/4$ yields a Gaussian sum of width $\Theta(d^{3/4})$ times $\Theta(d^{-2}e^{2a\sqrt{2d}})$, while $|t|>d/4$ is exponentially negligible. Hence
\[
 p_\varnothing(2d) \asymp d^{-1/4}\,p(2d),
 \qquad
 B_d^\varnothing \asymp d^{-1/4}\,B_d,
 \qquad
 T_X^\varnothing = 2\sum_{d=2}^D B_d^\varnothing \asymp \sqrt{D}\,B_D^\varnothing \asymp X^{-1/4}\,T_X.
\]
Substituting into~\eqref{eq:tel} bounds the missed positive triples at $n=2$ by $12 B_D^\varnothing = O(X^{-1/2}T_X^\varnothing) = O(X^{-3/4}T_X)$. This proves both~\eqref{eq:opt-global} and~\eqref{eq:opt-core} once we establish $Z_X^\varnothing\gg X^{-\rho}T_X^\varnothing$ and $Z_X\gg X^{-\rho}T_X$.

For the zero lower bound, put $R=s_{2d}(\log s_{2d}+C_0)$ and $\rho=(\sqrt{2}-1)/2$. Under the $2$-quotient bijection for an empty-$2$-core partition $\Lambda\vdash 2d$, padding $\Lambda$ to even length $2m$ expresses the largest shifted part $b_1=\Lambda_1+2m-1$ either as $2(q^{(0)}_1+m-1)$ (if even) or $2(q^{(1)}_1+m-1)+1$ (if odd). Thus
\[
 \Lambda_1 = \max\bigl(2q^{(0)}_1 - 1,\, 2q^{(1)}_1\bigr) \le 2\max\bigl(q^{(0)}_1,\, q^{(1)}_1\bigr).
\]
By the Gaussian bound above, $|k-d/2|\le d^{7/8}$ holds with probability $1-o(1)$, where $2s_k=s_{2d}(1+O(d^{-1/8}))$. Conditioned on such $k$, summing~\eqref{eq:part} over parts $v>R/2$ gives $\Pr(2q^{(0)}_1>R\mid k)\le C s_k e^{-R/(2s_k)}\le 1/8$ for large fixed $C_0$, and similarly for $q^{(1)}$. Hence $\Pr_\varnothing(\Lambda_1\le R)\ge 1/2$, and likewise $\Pr(\Lambda_1\le R)\ge 1/2$ over all $\Lambda\vdash 2d$. Independently, for uniform $\beta\vdash d$, the single-part probabilities that $\beta$ has a part in $(R,R+\sqrt{d}]$ sum to $\asymp\sqrt{d}\,e^{-R/s_d}\asymp d^{-\rho}$, while pairwise intersections sum to $O(d^{-2\rho})$ by deleting both distinct parts. Thus $\Pr(\beta_1>R)\gg d^{-\rho}$. Whenever $\beta_1>\Lambda_1$, both $p^+(\Lambda,\beta)$ and $p^-(\Lambda,\beta)$ vanish by containment. Summing over the last $\floor{\sqrt{D}}$ values of $d\le D$ gives $Z_X^\varnothing\gg X^{-\rho}T_X^\varnothing$ and $Z_X\gg X^{-\rho}T_X$. Since $\rho<1/2<3/4$, both error terms are $o(Z_X^\varnothing)$ and $o(Z_X)$ respectively. (In fact, because $\rho<1/4$, even at a single fixed inner degree $d$ the unconditioned $O(d^{-1/4}B_d)$ possible omissions are of smaller order than the zeros there.)
\end{proof}

\subsection{The symmetric and exterior squares under stretching}\label{sec:stretch}
The preceding count varied $\beta$ and $\Lambda$ independently. We now ask what happens along a single ray: fix a feasible pair $(\beta,\Lambda)$ and multiply every part of both partitions by $k$, writing $c_k=c^{k\Lambda}_{k\beta,k\beta}$. Under this \term{stretching}, could a fixed positive proportion of fillings be exchanged by evacuation while another positive proportion remains fixed?

Two small examples show the opposite behaviors. For $\beta=(2,1)$ and $\Lambda=(3,2,1)$, the number of $1$'s in row $2$ can be any $0\le i\le k$, each determining a unique filling, and evacuation sends $i$ to $k-i$ by Lemma~\ref{lem:twoletters}. For $\beta=(3,2,1)$ and $\Lambda=(4,4,2,2)$, we again have $c_k=k+1$ (the rows are $1^k, 1^k2^k, 1^i2^{k-i}, 1^{k-i}2^i3^k$), yet every filling is fixed by evacuation. The distinction comes from comparing two polytope dimensions.

Write $P(\gamma;\alpha,\delta)$ for the polytope of nonnegative real arrays satisfying~\eqref{eq:arrays} with the specified row and letter sums. Separate the target into its \term{odd and even row subpartitions} $\Lambda^{\mathrm{o}} = (\Lambda_1,\Lambda_3,\ldots)$ and $\Lambda^{\mathrm{e}} = (\Lambda_2,\Lambda_4,\ldots)$, and set
\[
 R = \dim P(\Lambda;\beta,\beta),
 \qquad
 F = \dim P(2\beta;\Lambda^{\mathrm{o}},\Lambda^{\mathrm{e}}).
\]

\begin{theorem}[Splitting under stretching]\label{thm:dichotomy}
For every feasible pair $(\beta,\Lambda)$ we have $0\le F\le R$, and the comparison of $F$ and $R$ determines how the multiplicity $c_k=c^{k\Lambda}_{k\beta,k\beta}$ splits under stretching:
\begin{enumerate}
\item If $F=R$, then every LR filling at every scale $k\ge 1$ is fixed by evacuation, and the entire multiplicity $c_k$ belongs to the sign $\varepsilon_\Lambda^k$.
\item If $F<R$, then for both signs
\[
 p^\pm(k\Lambda,k\beta) = \frac{1}{2}\,c_k + O(k^F),
 \qquad
 c_k \asymp k^R,
\]
with absolute error of exact order $k^F$ on even scales. In particular, both multiplicities are positive for all sufficiently large $k$.
\end{enumerate}
Both dimensions $R$ and $F$ can be computed in polynomial time, so the occurrence of both signs at some scale is decidable in polynomial time without computing a plethysm coefficient.
\end{theorem}

\begin{proof}
We first extend evacuation from the integer points of $kP$ to a continuous piecewise-linear involution on $P=P(\Lambda;\beta,\beta)$. Extend a filling as in Section~\ref{sec:exchange}, and write $\lambda^{(i)}$ for the subdiagram occupied by letters at most $i$; these coordinates are partial sums of the row counts together with the lowest inner tableau. The Bender--Knuth switch $t_i$ replaces $\lambda^{(i)}_j$ by
\begin{equation}\label{eq:toggle}
 \min\bigl(\lambda^{(i+1)}_j,\lambda^{(i-1)}_{j-1}\bigr)
 + \max\bigl(\lambda^{(i-1)}_j,\lambda^{(i+1)}_{j+1}\bigr)
 - \lambda^{(i)}_j,
\end{equation}
taking $\lambda^{(i-1)}_0=+\infty$, since the two extrema are the endpoints of the interlacing interval and reflecting in its midpoint swaps the two free counts. Because~\eqref{eq:toggle} commutes with positive scaling, the evacuation word acts on all rational points of $P$ by clearing denominators, and continuity extends it to a piecewise-linear involution $e$ of $P$.

Next we observe a rigidity property: if a piecewise-linear involution of a convex polytope fixes a relatively open subset pointwise, it must fix the entire polytope. Subdivide $P$ into a face-to-face complex of cells of linearity and take the common refinement with its image under $e$; after barycentric subdivision, $e$ acts simplicially. A maximal simplex meeting the open set in its interior is fixed pointwise. Across any interior facet there is only one other maximal simplex, so its remaining vertex is fixed as well. Joining interior points by a generic segment propagates the conclusion across all maximal simplices. Thus either $e$ fixes all of $P$, or the fixed set of $e$ in $P$ is a finite union of rational polytopes of dimensions strictly below $R$.

Now we measure the largest dimension $s$ of a fixed piece. Recall that an $s$-dimensional rational polytope has $O(k^s)$ lattice points in its $k$th dilate (by projecting onto $s$ independent coordinates) and $\gg k^s$ lattice points along multiples of the denominator of any rational point (or along all $k$ if it contains an integer point). In particular, $c_k\asymp k^R$. For the fixed points at an even scale $k=2j$, take $l$ sufficiently large in the alternant formula for $s_{2j\Lambda}(x_1,-x_1,\ldots,x_l,-x_l)$. Adding and subtracting columns at each pair $\pm x_i$ splits the numerator into two $l\times l$ blocks supported on the even and odd rows of exponents $2j\Lambda_h+2l-h$. After factoring $x_i$ from the odd block, the halved exponents are $j\Lambda_{2h-1}+l-h$ and $j\Lambda_{2h}+l-h$, and the signs and column factors cancel against the Vandermonde denominator, giving
\[
 s_{2j\Lambda}(x_1,-x_1,\ldots,x_l,-x_l)
 = s_{j\Lambda^{\mathrm{o}}}(y)\,s_{j\Lambda^{\mathrm{e}}}(y)
 \qquad (y_i=x_i^2).
\]
Comparing with~\eqref{eq:alt-spec} and extracting $[s_{2j\beta}(y)]$ yields the exact even-scale count
\begin{equation}\label{eq:even}
 |\operatorname{Fix}(e\mid 2jP)| = c^{2j\beta}_{j\Lambda^{\mathrm{o}},\,j\Lambda^{\mathrm{e}}}.
\end{equation}

By Brouwer's fixed-point theorem, $e$ fixes some point of $P$. Since the fixed set is a finite union of rational polytopes, it contains a rational point, so~\eqref{eq:even} is positive at some even scale. Knutson--Tao saturation~\cite{kt} then supplies an integer point in $P(2\beta;\Lambda^{\mathrm{o}},\Lambda^{\mathrm{e}})$, forcing the right side of~\eqref{eq:even} to have exact order $j^F$ for all $j\ge 1$. Comparing with the $O(j^s)$ upper bound and $\gg j^s$ lower bound along multiples of a denominator forces $s=F$. Hence $0\le F\le R$. If $F=R$, rigidity forces $e=\mathrm{id}$ on $P$. If $F<R$, the fixed points have count $O(k^F)$ on all scales and $\asymp k^F$ on even scales. Applying~\eqref{eq:fold} with $\varepsilon_{k\Lambda}=\varepsilon_\Lambda^k$ proves parts~(1) and~(2).

Finally, both $R$ and $F$ are computable in polynomial time by rational linear programming: maximize the slack of each inequality in~\eqref{eq:arrays} to detect those that are tight everywhere, and average points with positive slack in the remaining inequalities to obtain a relative interior point, so the rank of the forced equalities gives the dimension.
\end{proof}

In the second example above, $\beta=(3,2,1)$ and $\Lambda=(4,4,2,2)$ have $R=1$, while $P((6,4,2);(4,2),(4,2))$ contains the distinct fillings with rows $11,11,22$ and $11,12,12$, giving $F=1=R$ and placing all $k+1$ copies in the symmetric square. Conversely, a single tableau with $D(Y)\ne 0$ at any scale immediately rules out $F=R$ by Lemma~\ref{lem:twoletters}. Thus whenever $(\beta-u,\Lambda-v)$ is feasible, Theorem~\ref{thm:injections} already certifies asymptotic $50/50$ splitting along the ray $(k\beta,k\Lambda)$, and by~\eqref{eq:tel} at most $\sum_{j=0}^5 B_{D-j}^\varnothing = O(D^{-3/4}T_{2D})$ feasible pairs with $2\le d\le D$ can remain one-sided under all scalings.

\section{Comparing multiplicities on a common target}\label{sec:comparisons}

This section depends only on Sections~\ref{sec:polydisks}--\ref{sec:integers} and may be read or skipped independently of Sections~\ref{sec:reading}, \ref{sec:optimal}, and~\ref{sec:bit}. Returning to the deletion-rank embedding $R(T)$ of Section~\ref{sec:integers} for a fixed target $\Lambda\vdash N$, every counting set covered by Theorem~\ref{thm:headline} embeds into the same ordered set $\T(\Lambda)$. By~\eqref{eq:sandwich}, whenever $h_2\ge 2h_1$, we have $\mathcal W_1\subset\mathcal W_2$, and comparing the rational heads counts the difference as $\mathcal W_2\setminus\mathcal W_1$ in $\PP$. We apply this first to compare $a^\Lambda_{\alpha,\beta}$ with $a^\Lambda_{\beta,\alpha}$, and then to embed every plethysm coefficient passing~\eqref{eq:test-p} inside one Kronecker set.

\subsection{Typical geometric mean hook length}
For $\alpha\vdash m$, $\beta\vdash d$, and $\Lambda\vdash N=md$ passing~\eqref{eq:test-p} in both orders (with contraction parameters $q_1=q_{\alpha,\beta}$ and $q_2=q_{\beta,\alpha}$), the identity contribution to $a_1=a^\Lambda_{\alpha,\beta}$ is $M_1 = f^\Lambda\bar h(\alpha)^{-m}\bar h(\beta)^{-N}$. Lemma~\ref{lem:anal} therefore gives
\begin{equation}\label{eq:gap}
 \frac{1}{N}\log\frac{a^\Lambda_{\beta,\alpha}}{a^\Lambda_{\alpha,\beta}}
 = \left(1-\frac{1}{m}\right)\log\bar h(\beta) - \left(1-\frac{1}{d}\right)\log\bar h(\alpha) + O(q_1+q_2),
\end{equation}
and the same relation holds for the head ratio $h_2/h_1$. To determine the sign of~\eqref{eq:gap} on typical diagrams even when $C=d/m$ is arbitrarily close to $1$, we first establish sharp concentration of $\log\bar h(\xi)$.

\begin{lemma}[Typical geometric mean hook length]\label{lem:typical}
Let $\xi$ be uniform among partitions of $l$, and put $a=\pi/\sqrt{6}$. Outside a fraction $\exp(-\Omega(l^{1/6}))$ of $\mathcal P_l$,
\begin{equation}\label{eq:hooklog}
 \log\bar h(\xi) = \frac{1}{2}\log l + \kappa + O\!\left(l^{-1/6}\log l\right),
 \qquad
 \kappa = \int_0^\infty \frac{x\log x}{e^{ax}-1}\,dx.
\end{equation}
\end{lemma}
\begin{proof}
We give each partition $\xi$ probability proportional to $q^{|\xi|}$ with $q=\exp(-a/\sqrt{l})$, the \term{Boltzmann measure}. By the \term{hook-count identity} of Han~\cite{han}, the expected number of boxes of hook length $j$ equals $jq^j/(1-q^j)$. Indeed, encoding a partition by its occupied integers $\{\xi_i-i\}$ and vacant integers $\{b-1-\xi'_b\}$, each hook of length $j$ corresponds to an occupied integer exceeding a vacant integer by $j$, and swapping such a pair removes $j$ boxes. If $A$ counts these hooks and $B$ counts the reverse pairs, telescoping the occupation indicators gives $B-A=j$. The swap gives $\mathbb E A=q^j\mathbb E B$, proving the identity.

Clip hook lengths at $l$ and set $F(\xi)=\sum_{u\in\xi}\log(\min(h_\xi(u),l)/\sqrt{l})$. Han's identity gives
\[
 \mathbb E F = \sum_{j\ge 1}\frac{j\log(\min(j,l)/\sqrt{l})}{e^{aj/\sqrt{l}}-1}
 = l\kappa + O(\sqrt{l}\log l).
\]
Here the clipped tail $j>l$ is exponentially small, the first mesh step contributes $O(l^{-1/2}\log l)$, and the integrand has variation $O(\log l)$ on the rest.

Adding one corner box alters $F$ by at most $3\log l$ for $l\ge 2$. Indeed, the affected hook lengths in its row are distinct, so their log increments sum to at most $\sum_{j<l}\log(1+1/j)=\log l$, and likewise in its column, plus at most $\log l$ for the new box itself. Inserting a part of size $j$ therefore changes $F$ by at most $L_j=3j\log l$. Expose the independent geometric part multiplicities $Y_j$ (of ratio $r=q^j$) in order, and let $D_j$ be the $j$th \term{martingale difference}. The conditional expectation is $L_j$-Lipschitz in $Y_j$. Symmetrizing with an independent copy $Y'_j$ and applying Jensen's inequality gives, whenever $|t|L_j<-\log r$,
\[
 \mathbb E\bigl(e^{tD_j}\mid\text{past}\bigr)
 \le \mathbb E\cosh\bigl(tL_j(Y_j-Y'_j)\bigr)
 = \left(1 - \frac{2r(\cosh(tL_j)-1)}{(1-r)^2}\right)^{-1}.
\]
For $|t|\le c_0/(\sqrt{l}\log l)$ with $c_0$ small, the subtracted fraction is at most $1/2$ and bounded by $O(t^2 L_j^2 e^{-aj/(2\sqrt{l})}(1-e^{-aj/\sqrt{l}})^{-2})$. Summing first over $j\le\sqrt{l}$ and then over $j>\sqrt{l}$ (passing to the limit by Fatou's lemma) yields $\log\mathbb E e^{t(F-\mathbb E F)}\le C_0 t^2 l^{3/2}\log^2 l$. Choosing $|t|=c_1 l^{-2/3}/\log l$ gives tail probability $\exp(-\Omega(l^{1/6}))$ for $|F-\mathbb E F|\ge l^{5/6}\log l$.

Finally, conditioning on $|\xi|=l$ costs only a polynomial factor: by~\eqref{eq:part} and $\int_0^\infty\log(1-e^{-ax})\,dx=-a$,
\[
 \log\Pr(|\xi|=l) = \log p(l) - a\sqrt{l} + \sum_{j\ge 1}\log(1-e^{-aj/\sqrt{l}}) = O(\log l).
\]
Conditional on $|\xi|=l$, the partition is uniform and clipping has no effect. Dividing by $l$ proves~\eqref{eq:hooklog}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:reverse}}
\begin{proof}
For part~(1), impose $H_\Lambda\le N^{7/12}$, $H_\alpha\le m^{2/3}$, and $H_\beta\le d^{2/3}$. By part deletion~\eqref{eq:part}, the excluded fraction is $\exp(-\Omega_C(m^{1/6}))$, and both contraction parameters satisfy $q_1,q_2=O_C(m^{-1/6})$. Inserting~\eqref{eq:hooklog} into~\eqref{eq:gap} yields
\[
 \frac{1}{N}\log\frac{a^\Lambda_{\beta,\alpha}}{a^\Lambda_{\alpha,\beta}}
 = \frac{1}{2}\log C + O_C\!\left(m^{-1/6}\log m\right).
\]
The same asymptotic holds for $h_2/h_1$, certifying the strict inclusion $\mathcal W_1\subset\mathcal W_2$ via~\eqref{eq:sandwich}.

For part~(2), put $t=\ceil{100C}$ and $k=\floor{\sqrt{m/t}}$, and let $\alpha\vdash m$ be the nearly rectangular partition dividing $m$ as evenly as possible among $k$ rows. Each row of length $v$ contributes at least $v!$ to the hook product, so $\bar h(\alpha)\ge\floor{m/k}/e\ge (10\sqrt{Cm}-1)/e$, while $H_\alpha=O_C(\sqrt{m})$. Because $\int_0^\infty x(e^{ax}-1)^{-1}\,dx=1$, Jensen's inequality gives $e^\kappa\le\int_0^\infty x^2(e^{ax}-1)^{-1}\,dx = 2\zeta(3)/a^3 < 2$. Retain the bounds on $H_\Lambda,H_\beta$ from part~(1). For typical $\beta\vdash d$ satisfying~\eqref{eq:hooklog}, we obtain
\[
 \log\frac{\bar h(\alpha)}{\bar h(\beta)}
 \ge \log\frac{10\sqrt{C}/e}{2\sqrt{C}} - o(1) = \log\frac{5}{e} - o(1) > \frac{1}{5}.
\]
Hence~\eqref{eq:gap} reverses to $a^\Lambda_{\alpha,\beta}>e^{N/5}a^\Lambda_{\beta,\alpha}$ and places $\mathcal W_2\subset\mathcal W_1$ strictly inside $\T(\Lambda)$. In either direction, requiring both hook tests~\eqref{eq:test-p} and the exact rational head inequality $h_{\mathrm{large}}\ge 2h_{\mathrm{small}}$ defines a polynomial-time decidable domain on which the difference counts the tableaux in $\mathcal W_{\mathrm{large}}\setminus\mathcal W_{\mathrm{small}}$ in $\PP$.
\end{proof}

The same argument handles varying degree ratios $d\ge m\to\infty$ whenever $\log d = o(m^{1/4})$. Setting $R=m^{1/6}+\log d$ and imposing $H\le 10\sqrt{l}\,R$ at each size $l\in\{m,d,N\}$ excludes $\exp(-\Omega(m^{1/6}))$, forces $q_1,q_2=O(R^2/\sqrt{m})=o(1)$, and gives $\frac{1}{N}\log(a_2/a_1)=\frac{1}{2}\log(d/m)+O(m^{-1/6}\log m + R^2/\sqrt{m})$.

\subsection{Squares versus staircases}
To see how diagram geometry shifts the \term{critical ratio} away from $C=1$, take the square $\alpha=(k^k)$ ($m=k^2$) and the staircase $\beta=(r,r-1,\ldots,1)$ ($d=\binom{r+1}{2}$), with $d/m\to C>0$ and $H_\Lambda\le N^{2/3}$. The square has hooks $i+j+1$ ($0\le i,j<k$), while the staircase has hook $2i+1$ with multiplicity $r-i$ ($0\le i<r$). Evaluating the Riemann sums (the boundary $\delta$-strip of small hooks costs $O(\delta|\log\delta|)$) gives
\begin{align*}
 \log\frac{\bar h(\alpha)}{k} &\longrightarrow \int_0^1\int_0^1\log(x+y)\,dx\,dy = 2\log 2 - \frac{3}{2},\\
 \log\frac{\bar h(\beta)}{r} &\longrightarrow \int_0^1 2(1-x)\log(2x)\,dx = \log 2 - \frac{3}{2}.
\end{align*}
Because $r\sim\sqrt{2d}$ and $q_1,q_2=O_C(N^{-1/12})$, equation~\eqref{eq:gap} gives $\frac{1}{N}\log(a^\Lambda_{\beta,\alpha}/a^\Lambda_{\alpha,\beta}) = \frac{1}{2}\log(C/2) + o(1)$. Thus throughout $1<C<2$, the sign of $a^\Lambda_{\beta,\alpha}-a^\Lambda_{\alpha,\beta}$ is opposite to the typical sign at the same ratio (Figure~\ref{fig:ratio}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tab,x=4.6mm,y=-4.6mm]
\foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
  \pgfmathtruncatemacro{\h}{7-\i-\j}
  \ifnum\h=3\hi{\i}{\j}{3}\else\cell{\i}{\j}{\h}{white}\fi}}
\begin{scope}[shift={(6,-1)}]
\foreach \i in {0,...,5}{\pgfmathtruncatemacro{\last}{5-\i}
  \foreach \j in {0,...,\last}{\pgfmathtruncatemacro{\h}{11-2*\i-2*\j}
  \ifnum\h=3\hi{\i}{\j}{3}\else\cell{\i}{\j}{\h}{white}\fi}}
\end{scope}
\begin{scope}[shift={(14.4,2)}]
\fill[goldwash] (2.28,-3.25) rectangle (4.56,3.25);
\draw[->,ink,line width=.55pt] (0,0)--(10,0) node[right] {$C$};
\draw[ink,line width=.55pt] (0,-3.25)--(0,3.25);
\foreach \v in {1,2,3,4}{\draw[ink] (2.28*\v,-.09)--(2.28*\v,.09);}
\node[below=3.5pt,xshift=3pt,font=\footnotesize,inner sep=1pt] at (2.28,0) {$1$};
\node[below=3.5pt,xshift=2.5pt,font=\footnotesize,inner sep=1pt] at (4.56,0) {$2$};
\node[below=3.5pt,font=\footnotesize,inner sep=1pt] at (6.84,0) {$3$};
\node[below=3.5pt,font=\footnotesize,inner sep=1pt] at (9.12,0) {$4$};
\draw[ink,line width=.85pt] plot[domain=.65:4.1,samples=60] ({2.28*\x},{-3.65*ln(\x)/2});
\draw[accent,line width=1.15pt] plot[domain=.65:4.1,samples=60] ({2.28*\x},{-3.65*ln(\x/2)/2});
\fill[ink] (2.28,0) circle (1.6pt);
\fill[accent] (4.56,0) circle (1.75pt);
\node[anchor=south,font=\footnotesize] at (6.45,-2.18) {typical};
\node[anchor=north,text=accent,font=\scriptsize] at (7.65,.88) {square, staircase};
\end{scope}
\end{tikzpicture}
\caption{Hook length $3$ occurs three times in $(4^4)$ and five times in $(6,5,4,3,2,1)$. The limiting values of $N^{-1}\log(a^\Lambda_{\beta,\alpha}/a^\Lambda_{\alpha,\beta})$ have opposite signs throughout the shaded interval $1<C<2$.}
\label{fig:ratio}
\end{figure}

\subsection{Comparing Kronecker and plethysm multiplicities}
\begin{proposition}[Comparing Kronecker and plethysm sets]\label{prop:kron-dom}
Outside an $\exp(-\Omega(N^{1/6}))$ fraction of triples $(\Lambda,\mu,\nu)\in\mathcal P_N^3$, the Kronecker witness set $\mathcal W(\Lambda,\mu,\nu)\subseteq\T(\Lambda)$ of Theorem~\ref{thm:headline}(1) strictly contains the plethysm witness set $\mathcal W(\Lambda,\alpha,\beta)\subseteq\T(\Lambda)$ for \emph{every} factorization $N=md$ ($m,d\ge 2$) and every $(\alpha,\beta)\in\mathcal P_m\times\mathcal P_d$ passing~\eqref{eq:test-p}, with
\[
 \frac{g(\Lambda,\mu,\nu)}{a^\Lambda_{\alpha,\beta}}
 \ge \exp\!\left(\frac{1}{2}N\log\log N - 5N\right).
\]
In particular, every difference $g(\Lambda,\mu,\nu)-a^\Lambda_{\alpha,\beta}$ counts a subset of the same Kronecker set $\mathcal W(\Lambda,\mu,\nu)$ in $\PP$.
\end{proposition}
\begin{proof}
Impose~\eqref{eq:test-k} and $\bar h(\mu),\bar h(\nu)\le 2\sqrt{N}$, which excludes an $\exp(-\Omega(N^{1/6}))$ fraction by Lemma~\ref{lem:typical} and~\eqref{eq:part}. The Kronecker identity term divided by $f^\Lambda$ is $N!/(\bar h(\mu)\bar h(\nu))^N\ge N!/(4N)^N\ge (4e)^{-N}$. For any factorization $N=md$ ($m,d\ge 2$) and any $\alpha\vdash m$, $\beta\vdash d$, the plethysm identity term divided by $f^\Lambda$ satisfies
\[
 \frac{f^\alpha}{m!}\left(\frac{f^\beta}{d!}\right)^m
 \le (m!)^{-1/2}(d!)^{-m/2}
 \le \exp\!\left(-\frac{N}{2}\left(\log d + \frac{\log N}{d} - \frac{\log d}{d} - 1 - \frac{1}{d}\right)\right).
\]
Minimizing $x + (\log N)e^{-x}$ via $y-\log y\ge 1$ gives $\log d + (\log N)/d \ge \log\log N + 1$ for all $d\ge 2$. Comparing with the Kronecker lower bound and incorporating the $e^{O(Nq)}$ factors from Lemma~\ref{lem:anal} yields the stated ratio and $h_{\mathrm{Kron}}\ge 2h_{\mathrm{pleth}}$ for large $N$, so~\eqref{eq:sandwich} gives the strict inclusion.
\end{proof}

\section{Insertion on lexicographic bitableaux}\label{sec:bit}

This section builds directly on Sections~\ref{sec:spectral} and~\ref{sec:reading} and is independent of Sections~\ref{sec:optimal} and~\ref{sec:comparisons}. The biword crystal of Corollary~\ref{cor:crystals} lives on pairs of words. Harman and Wilson~\cite[\S\S3--5]{hw} ask for two commuting crystals on a single tableau. A \term{lexicographic bitableau} $D$ is a semistandard tableau of shape $\lambda$ on pairs in $[a]\times[b]$, ordered first by the top entry and then by the bottom entry. For each top letter $i$ read the bottom entries of its skew diagram along rows from bottom to top, left to right. Concatenating these words in increasing order of $i$ gives the word $w(D)$.

\begin{theorem}\label{thm:bit}
There is a reversible insertion
\[
 D\longleftrightarrow (U,P,C),\qquad
 U\in\SSYT_a(\theta),\quad P\in\SSYT_b(\mu),\quad
 C\in\T(\lambda)\times\T(\mu),\quad T(C)=U_\theta,
\]
using the projection reading of Theorem~\ref{thm:branch}(1). Here $P$ is the insertion tableau of $w(D)$ and $U$ has the top content of $D$. Removing all cells with top entry greater than $i$ restricts $U$ to letters at most $i$. The ordinary crystal operators on $U$ and $P$ give commuting crystals on $D$, extending the bottom crystal of~\cite{hw}. A top operator of index $i$ leaves every cell with top entry greater than $i+1$ unchanged.
\end{theorem}

\begin{proof}
After each top letter retain two diagrams, the shape filled so far and the insertion shape of the bottom word so far. Write $(\sigma,\tau)$ and $(\lambda,\mu)$ for the old and new pairs at a step of size $j$. The step records two LR fillings
\[
 \lambda/\sigma,\qquad \mu/\tau,\qquad
 \text{both of content }\gamma\vdash j.
\]
Indeed, the bottom skew tableau rectifies to a tableau of shape $\gamma$, with the first LR label. Inserting it after the previous insertion tableau gives the new insertion tableau with the second LR label, by the tableau product rule~\cite{ful}. Use the usual jeu de taquin LR correspondences, fixing the order of slides by row-superstandard tableaux. Both maps are crystal isomorphisms on each copy~\cite{bs}. In reverse, the new insertion tableau and second label recover both factors, and the first label restores the skew tableau. Hence the entire sequence of paired steps, together with the final $P$, records $D$ bijectively. Bottom operators act only on $P$.

Suppose the current top output has shape $\xi$ before this step. Write $G_{\sigma,\tau}^\xi=\Hom_{S_{|\xi|}}(S^\xi,S^\sigma\otimes S^\tau)$, with the basis from Theorem~\ref{thm:branch}(1) obtained by evaluating intertwiners on the Young vector of $U_\xi$. The two ways to decompose
$\Hom_{S_{|\xi|}\times S_j}(S^\xi\boxtimes\one,S^\lambda\otimes S^\mu)$ give
\[
 \bigoplus_{\sigma,\tau,\gamma}
   \bigl(G_{\sigma,\tau}^\xi\bigr)^{\oplus c^\lambda_{\sigma,\gamma}c^\mu_{\tau,\gamma}}
 \ \simeq\
 \bigoplus_{\theta/\xi\ \mathrm{horizontal},\ |\theta/\xi|=j}
    G_{\lambda,\mu}^\theta .
\]
On the left restrict the factors separately. Self-duality pairs equal $S_j$-shapes with a one-dimensional invariant line. On the right decompose the tensor product first and apply Pieri. To compute the change of basis, solve the restriction intertwining equations for adjacent transpositions in seminormal bases by row reduction, assigning free columns to LR labels in lexicographic order. Use the same convention for the one-dimensional maps.

Order both bases lexicographically, trying larger partitions first and using the tableau orders of Section~\ref{sec:spectral} to break ties. Match columns on the left to rows on the right by determinant expansion, each time taking the first nonzero entry in the next column with nonzero complementary minor and deleting that row and column. Thus a paired step and the old basis label specify a horizontal strip and the new basis label, reversibly. Put the current top letter in that strip. Starting at the empty pair gives $U$ and the final label $C$. Empty steps do nothing. Reversing recovers all paired steps. In particular the matching at a step depends on the previous output shape, independently of how it was filled.

Now change $U$ by a crystal operator of index $i$, keeping $P,C$ fixed. The strips after $i+1$ and their starting shapes agree, so the inverse recovers exactly the same later steps and bottom entries. This proves the assertion about cells. Commutation follows from the separate coordinates.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=7.0mm,y=-7.2mm,font=\normalsize]
\foreach \x/\t in {0/1,6/2}{
 \foreach \y/\b in {0/1,3.25/2}{
  \begin{scope}[shift={(\x,\y)}]
  \cell{0}{0}{\substack{1\\\textcolor{crimson}{\boldsymbol{\b}}}}{white}
  \cell{1}{0}{\substack{\textcolor{accent}{\boldsymbol{\t}}\\2}}{white}
  \graybox{0}{1}{\substack{3\\1}}
  \end{scope}}}
\foreach \y in {.5,3.75}{
 \draw[arr,accent,line width=.72pt] (2.35,\y)--node[above=1pt,font=\small,text=accent]{$f_1^{\mathrm{top}}$}(5.65,\y);}
\foreach \x in {.5,6.5}{
 \draw[arr,crimson,line width=.72pt] (\x,2.10)--node[right=1pt,font=\small,text=crimson]{$f_1^{\mathrm{bottom}}$}(\x,3.15);}
\foreach \x/\t in {0/1,6/2}{
 \begin{scope}[shift={(\x,-1.22)},x=4.6mm,y=-4.6mm,font=\small]
  \cell{0}{0}{1}{white}\hi{1}{0}{\t}\cell{2}{0}{3}{white}
 \end{scope}}
\node[font=\small] at (-1.64,-.92) {$P\ \backslash\ U$};
\foreach \y/\b in {0/1,3.25/2}{
 \begin{scope}[shift={(-2.25,\y+.27)},x=4.6mm,y=-4.6mm,font=\small]
  \cell{0}{0}{1}{white}\hir{1}{0}{\b}\cell{0}{1}{2}{white}
 \end{scope}}
\draw[stone,line width=.4pt] (-2.6,-.42)--(8.25,-.42);
\draw[stone,line width=.4pt] (-.55,-1.42)--(-.55,5.35);
\end{tikzpicture}
\caption{The commuting square with $U$ above each column and $P$ beside each row. Both bottom words $121$ and $221$ give the old shapes $(2),(2)$, hence $AA$ at the last step (Figure~\ref{fig:pivot}). Trying $(3)$ first fixes the final shape of $U$.}
\label{fig:bit}
\end{figure}

Reading the top entries in the order of the row word of $U$ (Figure~\ref{fig:bit}), we obtain exactly $g(\lambda,\mu,\theta)$ bitableaux of weights $(\theta,\mu)$ with both words Yamanouchi, i.e., lattice when read backwards. To order the cells, take the next unused occurrence of each requested letter in row order. The determinant calculation can take exponential time.

The reading order in Theorem~\ref{thm:bit} necessarily depends on both entries: the two additional desiderata explored in~\cite[\S6.2]{hw} cannot hold simultaneously. In shape $(3,1,1)$, list the first row and then the two cells below it. Take bottom entries $11112$ and top entries $12233$ or $13322$; both have highest bottom word ($11121$ or $12111$). In a semistandard row word of this content the unique $1$ starts the final, top row, and at least one $2$ must follow it (only one $2$ can lie below it and every other top-row entry is at least $2$). A common order would put both a $2$ and a $3$ after the $1$, in opposite orders in the two words. Hence no order determined by the bottom entries alone suffices, leaving open whether an intrinsic rule using both entries realizes the commuting crystal structure of~\cite{hw}.

\smallskip\noindent\emph{Bounded repetitions.}
Fix $B\ge 1$. Theorem~\ref{thm:branch}(2) yields a second insertion for which, on~\eqref{eq:eps-tests}, testing a prescribed shape, inverting, and applying crystal operators between weights with counts at most $B$ take polynomial time, with prefix compatibility from boundaries of size at least $u$.

Use the same grid and reserves as in Section~\ref{sec:reading}, taking $J\ge B$ throughout. For a paired step of size $j\le B$ after the initial boundary use~\eqref{eq:up} with the multiplier
\[
 h_j[X_1X_2]=\sum_{\gamma\vdash j}s_\gamma(X_1)s_\gamma(X_2).
\]
Each product passes through the two alternants by~\eqref{eq:lower}, giving exactly the paired LR labels above. All monomial lists and groups are polynomial in size since $j$ is bounded. The right side now has source $s_\xi h_j$, which Lemma~\ref{lem:switch} splits by Pieri into the horizontal strips. All siblings add at most $B$ boxes, so the eligibility estimates in Section~\ref{sec:reading} are unchanged.

At the first boundary reaching $u$, the paired steps with counts $\alpha_i$ ending at $(\lambda,\mu)$ count $\pairing(\prod_i h_{\alpha_i})$ and rank recursively by removing steps. Since every branch source uses only $p_1,\ldots,p_B$, both this order and the initial intervals rank as in Section~\ref{sec:reading}; successive Pieri switches yield the initial strips, and reversing Theorem~\ref{thm:branch}(2) at $U_\theta$ recovers $C$ from $\Sc_{(\lambda,\mu)}(s_\theta)$. Larger parts or ineligible steps use ordinal matching (the highest vertex may exceed $B$).

\smallskip\noindent\emph{Charge.} Fix a partition $\alpha\vdash n$ and let $Q'_\alpha=\sum_\theta K_{\theta,\alpha}(q)s_\theta$ be the transformed Hall--Littlewood function. By the Lascoux--Sch\"utzenberger formula~\cite[Ch.~III, \S6]{mac}, summing $q^{\operatorname{charge}(U(D))}$ over $D$ of top content $\alpha$ with highest bottom word of weight $\mu$ gives $\sum_\theta g(\lambda,\mu,\theta)K_{\theta,\alpha}(q)$.

In Theorem~\ref{thm:branch}, retain the inputs $C$ with no descent of $T(C)$ inside the consecutive blocks of lengths $\alpha_1,\alpha_2,\ldots$. Replace each entry of block $i$ by $i$ to obtain $U_C$. Standardizing equal entries by increasing column reverses this operation, so~\eqref{eq:fibre} gives
\[
 \sum_C q^{\operatorname{charge}(U_C)}
 =\pairing(Q'_\alpha)
 =\begin{cases}
 \langle s_\lambda*s_\mu,Q'_\alpha\rangle &\text{for pairs},\\
 [s_\Lambda]Q'_\alpha[s_\beta] &\text{for chains}.
 \end{cases}
\]
In particular, charge zero counts the original coefficient with label $\alpha$, since $K_{\theta,\alpha}(0)=\delta_{\theta,\alpha}$.

\begin{corollary}\label{cor:charge}
For $0\le k\le n(\alpha)=\sum_i(i-1)\alpha_i$, the coefficient $[q^k]\pairing(Q'_\alpha)$ is strictly positive and lies in $\PP$ under the hypotheses of Theorem~\ref{thm:branch}(2) with $H_\theta$ replaced in~\eqref{eq:eps-tests} by
\[
 H_\alpha+\min\{k,\floor{\sqrt{2\alpha_1 k}}\}.
\]
\end{corollary}
\begin{proof}
In the row word, select the rightmost $1$, then the next $2$ to its left, then $3$, and so on, wrapping to the right end as needed. Remove those letters and repeat. Each pass starts at index zero and adds one per wrap; the \term{charge} sums all indices.

If pass $i$ wraps $r_i$ times, it contributes at least $1+\cdots+r_i$ to the charge. Thus $\sum_i r_i\le k$ and, by Cauchy--Schwarz, $(\sum_i r_i)^2\le 2\alpha_1 k$. Each uninterrupted scan meets the weakly increasing top row at most once, so the width is at most $\alpha_1+\sum_i r_i$ and the height at most $\ell(\alpha)$; hence every contributing shape passes. Choosing $C$ and its unique tableau $T$ nondeterministically, verifying no descent inside any block of $\alpha$, testing membership via Theorem~\ref{thm:branch}(2), and checking $\operatorname{charge}(U_C)=k$ puts the coefficient in $\PP$.

The Garsia--Procesi ring~\cite{gp} has graded Frobenius characteristic $q^{n(\alpha)}Q'_\alpha(X;q^{-1})$. Generated in degree one and nonzero in degree $n(\alpha)$, it is nonzero in every intermediate degree; hence some shape contributes at each $k$, and every contributing fibre is nonempty.
\end{proof}

\needspace{5\baselineskip}For instance, fix a rational $0<\delta<1/6$. For almost all Kronecker triples $(\lambda,\mu,\alpha)$ the three hooks are $O(\sqrt n\log n)$, so the test holds simultaneously through $k=\min\{n(\alpha),\floor{n^{3/2-\delta}}\}$ with $\eps=\delta/4$. For plethysm, Theorem~\ref{thm:blocks} gives the entire range $0\le k\le n(\alpha)$ on its domain, even for growing $d$. Fix every $Q_i=U_\beta$ and apply the same descent test and charge to the single outer tableau $T_\beta$. Every such record occurs, and its witness is a single tableau of shape $\Lambda$.

\section*{AI statement}
The author found the original waypoints and research direction for this problem, which had previously resisted most attempts at progress. The key proof idea was discovered using web-based GPT-6.3 Astra at high reasoning effort, and the ideas were further explored, developed, written, and expanded using Kimi K3.1 Pro (Max) on the \href{https://www.openmathmodel.org}{Open Math OS} platform, with additional AI assistance for proof checking, exposition, and revision. The work also ran into many AI guardrails along the way. The author understands most, but not all, of the key parts of the argument, and gratefully acknowledges the SAIR Foundation for providing access to Open Math OS.

This paper gives a streamlined, self-contained account of what that idea can do. It likely does not represent the limit of what computer-assisted proofs can achieve; rather, it explores how far these mathematical ideas can be pushed. The goal was to place some recent positive-counting results on a more representation-theoretic and combinatorial basis; Stanley's two problems remain open in full and are far more challenging.

\end{document}